\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[hcentering,width=152mm,height=231mm,headheight=14pt,headsep=15pt,footskip=27pt]{geometry}
\usepackage{amssymb,mathtools,microtype}
\usepackage[unicode,hidelinks,bookmarksnumbered,pdfdisplaydoctitle]{hyperref}
\hypersetup{pdftitle={Almgren's Convexity Problem and Sharp Stability for Euclidean Drops},
 pdfauthor={Bangzhu Li},pdfsubject={Prescribed volume, Euclidean perimeter and convex potentials}}
\allowdisplaybreaks[1]
\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1}\enspace\ignorespaces}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Sn}{\mathbb S^{n-1}}
\newcommand{\HH}{\mathcal H^{n-1}}
\newcommand{\F}{\mathcal F}
\newcommand{\B}{\mathcal B}
\newcommand{\T}{\mathcal T}
\newcommand{\A}{\mathcal A}
\newcommand{\D}{\mathcal D}

\newcommand{\Id}{\mathrm{Id}}

\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\sym}{\mathbin{\triangle}}

\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\conv}{conv}

\DeclareMathOperator{\inter}{int}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\diam}{diam}

\newcommand{\ds}{\mathrm dS}

\title[Almgren's problem and stability of Euclidean drops]{Almgren's Convexity Problem and\\ Sharp Stability for Euclidean Drops}
\author{Bangzhu Li}
\date{28 December 2026 \quad (version 5.2, reading copy)}
\begin{document}
\begin{abstract}
Almgren's convexity problem asks whether a convex potential forces
a drop of prescribed volume to be convex. We give an affirmative
answer for Euclidean perimeter in every dimension $n\ge2$ and at
every positive volume, for any finite convex coercive potential.
All minimizers agree up to translation and null sets. We determine
the admissible translations and prove that the minimizing body has
positive principal curvatures and $C^{2,\beta}$ boundary for every
$0<\beta<1$. The energy excess controls the sum of the optimal
Bregman transport cost and a quadratic penalty for the change of
shape. The exponent is sharp for each fixed problem. For $m$-strongly
convex potentials the sharp uniform coefficient in the quadratic
transport bound is $m/2$. We characterize equality at finite energy.
For a smooth positively curved convex body stationary in a convex
$C^2$ potential, we prove the linear comparison using a measure-preserving
map invertible modulo null sets. Here coercivity is unnecessary.
\end{abstract}
\maketitle
\tableofcontents
\section{Almgren's convexity problem}\label{sec:intro}

If the potential is convex, must every drop minimizing the sum of
surface and potential energies at prescribed volume be convex?
This question, attributed to Almgren \cite{crystal,dg}, allows
competitors with holes or several components. We answer it for
Euclidean perimeter and finite convex coercive potentials in every
dimension $n\ge2$ and at every positive volume.

A translation preserves perimeter but can change potential energy.
Theorem~\ref{thm:drops} identifies a transport cost that accounts for
the entire energy increase under translation. Theorem~\ref{thm:shape}
bounds the energy remaining after that cost is subtracted, in terms
of distance to the translation family. Theorem~\ref{thm:modulus}
gives the sharp uniform quadratic transport coefficient.
Theorem~\ref{thm:stationary} starts from a pressure equation and
realizes the comparison by a single map invertible modulo null sets.

\subsection{Sets, potentials and costs}
We work in $\R^n$ with $n\ge2$, Euclidean surface tension and no
wall. Sets are Lebesgue measurable, identified up to null sets.
We use Borel representatives for maps. A convex body is a compact
convex set with nonempty interior. Let $P$ denote the full
perimeter, given by the supremum of $\int_E\Div Z$ over compactly
supported $C^1$ fields with $|Z|\le1$. For $0<v<\infty$ put
\[
 \F_g(E)=P(E)+\int_E g(x)\dd x,\qquad
 I_g(v)=\inf_{|E|=v}\F_g(E).
\]
In the first three theorems $g:\R^n\to\R$ is finite, convex and
coercive, meaning $g(x)\to+\infty$ as $|x|\to\infty$.
With $c_0=\inf g$, the integral on a set of volume $v$ means
$\int_E(g-c_0)+c_0v$ in the extended order.
A finite convex function is locally Lipschitz, so coercivity gives
$c_0>-\infty$ and a ball of the prescribed volume has finite energy.
No infinite-perimeter set can decrease the infimum.
Replacing a set by a Borel representative preserves all perimeter
test integrals and its potential integral. Hence the same infimum is
obtained using finite-perimeter Borel sets.

Write $\mu_E=\mathbf 1_E\dd x$ and let $\Pi(K,E)$ be the couplings of
$\mu_K,\mu_E$, both of mass $v$. The product measure divided by $v$ is one such coupling. No cost is
divided by $v$. Write $E\sym F$ for symmetric difference. Define
\begin{align}
 D_g(y,x)&=g(y)-g(x)-\nabla g(x)\cdot(y-x),\label{eq:breg}\\
 \B_g(K,E)&=\inf_{\pi\in\Pi(K,E)}\int D_g(y,x)\dd\pi(x,y),\notag\\
 \alpha_K(E)&=\inf_{a\in\R^n}|E\sym(K+a)|.\label{eq:alpha}
\end{align}
Take a measurable gradient, set to zero at nondifferentiability points.
Such a version is obtained by taking limits of difference quotients on
the differentiability set. By Rademacher's theorem the exceptional
set has zero Lebesgue measure. Every coupling has the prescribed first
marginal, so the choice there is immaterial even for plans singular
with respect to product measure. At differentiability points the
supporting-plane inequality gives $D_g(y,x)\ge0$ for every $y$. We
may thus use its positive part in the nonnegative integral.

\subsection{Three results at a prescribed volume}

\begin{theorem}[Drops at prescribed volume]\label{thm:drops}
Fix $n\ge2$, $0<v<\infty$ and a finite convex coercive potential
$g$ on $\R^n$. There is a convex body $K$ of volume $v$ with
$\F_g(K)=I_g(v)$. Every set of volume $v$ satisfies
\begin{equation}\label{eq:qual}
 \F_g(E)\ \ge\ \F_g(K)+\B_g(K,E).
\end{equation}
If $\F_g(E)<\infty$, equality holds if and only if $E=K+a$ for
some $a\in\R^n$.
The full set of minimizers consists of $K+a$ with
\begin{equation}\label{eq:flat}
 a\in\A_0=\{a:g(x+ta)=g(x)\text{ for every }x\in K,\ 0\le t\le1\}.
\end{equation}
This parameter set is compact and convex. In particular a strictly
convex potential has a unique minimizing set modulo null sets.
The body $K$ has $C^{2,\beta}$ boundary for every $0<\beta<1$ and
all principal curvatures are positive. For smooth $g$ its boundary is
smooth.
\end{theorem}

The equality criterion in the comparison is different from the
criterion for minimizing the energy. The former permits every
translation, while the latter singles out those with zero cost.
For finite perimeter and finite first absolute moment put
\begin{equation}\label{eq:gamma}
 \Gamma_{K,g}(E)=\sup_{\pi\in\Pi(K,E)}
 \left\{P(E)-P(K)+\int\nabla g(x)\cdot(y-x)\dd\pi(x,y)\right\}.
\end{equation}
For a convex body $K$, an equal-volume target of finite perimeter
and finite first moment, and convex $g$, this maximum is attained even when
the potential integral on $E$ is infinite. Indeed the gradient is bounded on the compact source and the first
absolute moment bounds the integral for every plan. Attainment is
proved in Lemma~\ref{lem:maxlinear}. We often write $\Gamma(E)$.

\begin{theorem}[Sharp shape exponent]\label{thm:shape}
For every minimizing body $K$ in Theorem~\ref{thm:drops}
there is $c=c(K,g)>0$ such that
\begin{equation}\label{eq:shape}
 \Gamma(E)\ge c\,\alpha_K(E)^2
\end{equation}
for every equal-volume set of finite perimeter and finite first moment.
In particular, for every set of volume $v$,
\begin{equation}\label{eq:sum}
 \F_g(E)\ge \F_g(K)+\B_g(K,E)+c\,\alpha_K(E)^2 .
\end{equation}
For each fixed problem, $0<p<2$ and $b,\varepsilon>0$, some
convex body of volume $v$ and finite energy satisfies
\[
 0<\alpha_K(E)\le |E\sym K|<\varepsilon,\qquad
 \Gamma(E)<b\,\alpha_K(E)^p .
\]
Thus the power two is sharp.
\end{theorem}

The two estimates use the same constant. At finite energy the exact
identity behind them will be
$\F_g(E)=\F_g(K)+\B_g(K,E)+\Gamma(E)$.
At infinite energy we keep the additive form \eqref{eq:sum}.

Write $\bar x_K=v^{-1}\int_K x\dd x$. The numerical coefficient
in the transport bound has a different sharpness statement from the
power of the shape term.

\begin{theorem}[Quadratic cost]\label{thm:modulus}
For any minimizing body $K$ in Theorem~\ref{thm:drops}, suppose $m>0$ and
$h_m(x)=g(x)-\frac m2|x-\bar x_K|^2$ is convex.
Then for every measurable set $E$ of volume $v$,
\begin{equation}\label{eq:m}
 \F_g(E)-I_g(v)\ge\frac m2\T_2(K,E),\qquad
 \T_2(K,E)=\inf_{\pi\in\Pi(K,E)}\int|y-x|^2\dd\pi.
\end{equation}
At finite energy equality holds precisely for $K+a$ satisfying
\eqref{eq:flat} with $h_m$ in place of $g$. The coefficient $m/2$ is
optimal for each fixed $n,v,m$ uniformly over smooth potentials
with $D^2g\succeq mI$.
\end{theorem}

\subsection{Comparison with a stationary body}
Write $\nu$ for the outward unit normal, $A=D_{\partial K}\nu$ for
its tangential derivative and $H=\tr A$ for the sum of the principal
curvatures. A smooth boundary is expressed locally by
$K=\{\varphi\le0\}$ with $\varphi$ smooth and $\nabla\varphi\ne0$.
In this convention $H$ is computed by the divergence of
$\nabla\varphi/|\nabla\varphi|$ on the boundary.

\begin{theorem}[Comparison from a stationary body]\label{thm:stationary}
Let $K$ be a smooth convex body with $A>0$ on $\Sigma=\partial K$.
Suppose $g$ is $C^2$ and convex on $\R^n$ and
\begin{equation}\label{eq:pressure}
 H+g=\lambda\quad\text{on }\Sigma .
\end{equation}
There exists $c=c(K,g)>0$ such that for every $E$ of volume $|K|$,
finite perimeter and finite first moment there is a measure-preserving
map $Y:K\to E$, invertible modulo null sets, satisfying
\begin{equation}\label{eq:linear}
 \begin{aligned}
 D(Y)&:=P(E)-P(K)+\int_K\nabla g(x)\cdot(Y(x)-x)\dd x,\\
 c\,\alpha_K(E)^2&\le D(Y)\le\Gamma_{K,g}(E).
 \end{aligned}
\end{equation}
In particular every bounded finite-perimeter target of that volume
admits a coupling with nonnegative linear remainder. No coercivity
or second variation hypothesis is imposed.
\end{theorem}

An inverse modulo null sets means that measurable maps $Y,S$ satisfy
$Y_\#\mu_K=\mu_E$, $S_\#\mu_E=\mu_K$, $S\circ Y=\Id$
$\mu_K$-almost everywhere and $Y\circ S=\Id$ $\mu_E$-almost
everywhere. Both bounds in \eqref{eq:linear} apply to this one $Y$.
The constant is chosen before the target. Our sign convention gives
$H=(n-1)/r$ on a sphere of radius $r$. Smooth means $C^\infty$.

For the passage to representatives take a Borel set $B$ equal to
$E$ almost everywhere. For a bounded target intersect $B$ with $\overline E$ to preserve
boundedness. The restricted measures coincide. Thus the
test integrals, the admissible couplings and both costs agree.
Symmetric differences with a fixed translate have the same volume,
and the equivalence persists under the infimum over translations.
This also preserves the energy, the linear remainder and the
classification modulo null sets. In Theorem~\ref{thm:stationary}
the pointwise map ranges refer to the Borel representatives. The
measure identities hold for the original Lebesgue classes.

\subsection{Convexity and quantitative comparison}

How far does connectedness take us towards convexity? In the plane, McCann's analysis of connected crystals
\cite{crystal} combines with the two-point function argument of
De Philippis and Goldman \cite{dg} to give convexity under their
hypotheses. See also Indrei \cite{indrei} for the planar problem.
In higher dimensions connectedness alone does not exclude an indentation.
Moreover, an argument for unconstrained minimizers of
$\F_g-\lambda|\cdot|$ gives information at the volumes selected by
$\lambda$. One must account for which volumes occur.

There are two useful regimes. At small mass, Figalli and Maggi
\cite{fm} estimate the distance to the Wulff shape and obtain
convexity under suitable regularity assumptions. At large mass,
Bagagiolo, De Philippis and Goldman \cite{bdg} obtain convexity and
uniqueness for coercive strictly convex $C^{1,\alpha}$ potentials
under their assumptions on the surface tension. Their threshold is
the volume of a minimizer of energy per unit volume. For results in
dimension three under additional hypotheses and for stability in
radial fields see Indrei and Karakhanyan \cite{ik3,ik}. We fix the
surface tension to be Euclidean. The comparison then works at the
prescribed volume itself, allowing corners and flat regions in $g$.

The exponent in \eqref{eq:shape} is familiar from sharp quantitative
isoperimetry \cite{fusco}. The transport proof of Figalli, Maggi and
Pratelli \cite{fmp} treats anisotropic perimeter, with a Wulff body
determined by the surface tension. Here even with the same surface
tension the reference body changes with both $g$ and $v$. Its
curvature is generally variable. The issue is to incorporate this
variation in a perimeter test while retaining enough information
to control shape after subtracting the full transport cost.
For the analytic and geometric tools see \cite{afp,sch,mcmap,dfma,lp}.

\subsection{How the comparison works}

\proofstep{What to estimate.}
At finite energy the marginals fix the integral of $g(y)-g(x)$.
Minimizing the Bregman cost therefore maximizes the integral of
$\nabla g(x)\cdot(y-x)$. The gain from this choice of sign is that
a \emph{single} good plan gives a lower bound for $\Gamma$. We can
choose the plan to fit the geometry of $K$ without solving the
optimal transport problem for $D_g$.

\proofstep{From the surface into the body.}
Start with a smooth stationary source and a bounded target in
Section~\ref{sec:positive-comparison}. How can one use the normal of
a general body in a test on the target? Take the convex envelope $F$
of $-|x|^2/2$ on $K$. Each supporting plane gives an enclosing ball
by completing the square in \eqref{eq:geo-sphere}. The point of
support in the interior is a convex combination of points of contact
on the surface. At those points we know $H=\lambda-g$. Concavity of
$\lambda-g$ lets us carry a weighted curvature bound back to the
interior point. Moving the contacts gives the derivative estimate
needed to use that bound.

For $\delta>0$ introduce the slope and its normalization
\[
 s=\sqrt{-2F-|x|^2+\delta^2},\qquad
 p=-\nabla s=\frac{x+\nabla F}{s},\qquad V=\frac{p}{\sqrt{1+|p|^2}} .
\]
The same construction supplies a positive definite metric $G=Dp$
almost everywhere and a field of length at most one. On the boundary
$V=R\nu/\sqrt{R^2+\delta^2}$, with $R$ the enclosing radius.
The normal flux lost in this normalization is of order $\delta^2$.

\proofstep{Why there are two traces.}
Transport the distribution of $p$ to $\mu_E$ by a convex gradient,
so $Y=\nabla\Phi\circ p$. The inverse gradient on $E$ returns the
slope, which we can normalize to test $P(E)$. In the forward
direction we test the displacement against the pressure equation
using the matrix $\mathbf{S}=L+\gamma I$ of \eqref{eq:geo-B}, where
$L=DV$. At paired points write $M=D^2_{\rm A}\Phi(p)G$ using the Alexandrov Hessian and
$N=M^{-1}$. The two tests combine to give
\[
 \begin{aligned}
 J&=\tr\big(L(N-I)\big)+\tr\big(\mathbf{S}(M-I)\big),\\
 0&\le \mathcal D:=D_{\rm inv}+\int_K J\dd x
     \le D(Y)+C_{\rm reg}\delta^2 .
 \end{aligned}
\]
Here $D_{\rm inv}$ is the unused part of the target perimeter.
The signs of the separate traces need not be estimated. Conjugation
by $G^{1/2}$ puts the two matrices $M,N$ in a common orthonormal
eigenbasis. Their eigenvalues are reciprocal and $\det M=1$.
The contact bound gives the nonnegative weights in
\eqref{eq:geo-excess}, so that $J$ controls distortion.

\proofstep{Where convexity enters.}
Section~\ref{sec:convexclass} minimizes first among convex bodies.
One-sided variations yield a pressure inequality. A quadratic
support estimate and local averaging with frozen coefficients
give the classical boundary equation on this body. In
Section~\ref{sec:globaldrops} the smooth comparison is transferred
to it by volume-preserving approximation. The error in the pressure
law is controlled separately from $\delta$ in \eqref{eq:global-d}.
This proves comparison against arbitrary targets. At finite energy,
equality in \eqref{eq:qual} allows comparison graphs with losses
tending to zero. Inverse displacement estimates force a translation.
Section~\ref{sec:transportcoefficient} then separates the quadratic
part of the potential and determines equality in \eqref{eq:m}.

\proofstep{Why the first moment matters.}
Section~\ref{sec:shapeproof} retains both losses at positive scale.
After choosing a translation, the first estimate controls a truncated
squared displacement. This alone is too weak near the boundary.
Think of mass of order $t$ moved out by distance $t$. Its squared
displacement costs order $t^3$, whereas the desired bound has order
$t^2$. Its \emph{first} moment has just that size. We extend a signed
height to slope space. Differentiating the perimeter test
\eqref{eq:sh-test} lets us compare the two height derivatives on the
transport graph. The exterior first moment then gives the required power through the shell
estimate \eqref{eq:sh-shell}. A volume-preserving shear tests
sharpness.

Finally Section~\ref{sec:stationary-map} makes the potential coercive
by changing it only away from the source, leaving the linear
objective unchanged. A small
perturbation of the maximizing correlation produces a graph in both
directions with enough of the original lower bound. This last
choice of map comes after the estimate for the supremum.

\subsection{Classical tools and conventions}

Balls are open unless a closure is displayed. A matrix derivative
acts on column vectors. For a positive definite symmetric matrix
$G$ we use $G^{1/2}$ for its positive square root. Matrix inequalities
between symmetric matrices are quadratic-form inequalities.
A constant called $C$ may increase from line to line. In a sequence
a uniform bound is independent of its index. We record the versions
of the background results that matter to the argument.

\proofstep{Sets and surface area.}
We use compactness in $L^1_{\rm loc}$ for locally bounded families in
$BV$, lower semicontinuity of the variation, coarea, the area formula
and Gauss--Green with Euclidean surface measure \cite{afp}.
Restricting the support of the perimeter tests to an open set $O$
gives $P(E;O)$. For a set of finite perimeter, cutting at radius $r$
costs at most $\HH(E\cap\partial B_r)$ in addition to its original
perimeter, for almost every $r$. Indeed approximate the ball indicator
by a linear radial ramp of width $h$. The product rule bounds the
extra term by $|E\cap(B_{r+h}\setminus B_r)|/h$. Differentiate the
shell volume using polar coordinates. The zero test shows that
taking the positive part of each perimeter test integral does not
change the supremum.

We use compactness of convex bodies inside a fixed ball for the
Hausdorff metric, allowing a degenerate convex limit, the
support-function description of this metric and the projection
formula for surface area \cite{sch}. In particular perimeter is
monotone for convex bodies. A convex body has null boundary. One
proof contracts the body towards an interior point by factors
increasing to one. The contractions lie in its interior and their
volumes tend to its volume.

\proofstep{Convex gradients.}
We use Alexandrov's second differentiability theorem for finite
convex functions and the convex-gradient description of bounded
quadratic transport \cite{mcmap,dfma}. At an Alexandrov point $x$
of $\psi$, write $U$ for its Alexandrov Hessian. For any subgradient
$z_h$ at $x+h$,
\[
 z_h=\nabla\psi(x)+Uh+o(|h|).
\]
Indeed, evaluate the supporting plane at $x+h\pm\theta |h|e$ for
unit $e$. Insert the quadratic expansion about $x$ at all three
points. After division by $\theta |h|$, the directional error is at
most $O(\theta |h|)+o_\theta(|h|)$. Let $h$ tend to zero first and
then let $\theta$ tend to zero. Thus the derivative of the gradient
relative to the differentiability set is $U$. A smooth compactly
supported unit mollifier gives convergence of the smoothed gradients
and Hessians at such points. In the second derivative formula the
quadratic part is exact and the remainder is $o(r^2)$ against a
kernel of $L^1$ norm $O(r^{-2})$. We never infer that a distributional
Hessian has no singular part from this convergence.

\proofstep{Plans.}
We use weak compactness of tight families of finite measures of fixed
mass and disintegration over a coordinate in Euclidean space.
Couplings of two fixed measures form a tight family, since the
complement of a product of compact sets is contained in the union of
the marginal tails. Weak limits preserve the marginals by testing
against functions of one coordinate. These assertions use the
original masses, or equivalently follow by dividing all measures
by their common mass before taking a limit and multiplying back.

\subsection{Notation across the proofs}\label{sec:notation}
References point to definitions or key estimates.
\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}p{0.225\linewidth}p{0.591\linewidth}r@{}}
\hline
\textbf{Symbols} & \textbf{Meaning} & \textbf{See}\\
\hline
$\B_g(K,E),\ \alpha_K(E)$ & Bregman cost and asymmetry up to translation & \eqref{eq:breg}--\eqref{eq:alpha}\\
$\Gamma_{K,g}(E),\ D(Y)$ & Supremum over plans and remainder at a map & \eqref{eq:gamma}, \eqref{eq:linear}\\
$\nu,\ A,\ H$ & Outer normal, its tangential derivative and trace & \eqref{eq:pressure}\\
$F,\ u,\ R$ & Convex envelope, gradient and enclosing radius & \eqref{eq:geo-sphere}\\
$\delta,\ s,\ p,\ V$ & Scale, height, slope and normalized slope $Z(p)$ & \eqref{eq:geo-coords}\\
$G,\ L,\ b$ & $Dp$, $DV$ and the lower weight $1/(sW(p))$ & \eqref{eq:geo-lower}\\
$\mathbf S,\ \gamma$ & Forward stress $L+\gamma I$ and scalar correction & \eqref{eq:geo-B}\\
$\Phi,\ \psi,\ q$ & Transport potentials in slope space and $q=\nabla\psi$ & \eqref{eq:geo-push}\\
$M,\ N,\ \mathbf Q$ & Forward and inverse matrices and $G^{1/2}NG^{-1/2}$ & \eqref{eq:geo-J}\\
$D_{\rm inv},\ J,\ \mathcal D$ & Perimeter loss, distortion density and total loss & \eqref{eq:geo-defect}\\
$d,\ d_K$ & Tangent dimension and signed support offset & Section~\ref{sec:convexclass}\\
$\mathcal V,\ \mathcal X$ & Truncation and mixed Poincar\'e fields & Section~\ref{sec:shapeproof}\\
$\tau,\ \sigma$ & Signed height and its extension to slope space & \eqref{eq:sh-sigma}\\
$p_\epsilon,\ q_\epsilon$ & Perturbed gradient and its inverse & Section~\ref{sec:stationary-map}\\
\hline
\end{tabular}
\end{center}
The letters $K$ and $E$ denote source and target. A smooth
approximating source is often denoted by $S$, in ordinary type.
The positive coefficient $c(K,g)$ in \eqref{eq:shape} is fixed before
choosing the target. Upper bounds denoted by $C$ are local to each
estimate. In \eqref{eq:geo-residual}, $C_{\rm reg}$ may depend on
the smooth source but is fixed before choosing $\delta$.

\subsection{Origin of the problem}\label{sec:origin}

The question that led me to drops concerned crossing paths on a
circle \cite{paths}. Fix $2\le k\le r$. Start with an edge
$v_1,\ldots,v_r$ in clockwise order. For $i=1,\ldots,k-1$ in turn,
replace $v_i$ by a new vertex on the open clockwise arc from $v_i$
to $v_{i+1}$. The $k$ successive edges, including the initial one,
form $P_k^r$. Let $\operatorname{ex}_\circ(N,P_k^r)$ be the largest
size of an $r$-uniform family on $N$ cyclically ordered vertices
containing no such path. Copies need not be induced. For fixed
$k$ write, whenever the limits exist,
\[
 C_k=\lim_{r\to\infty}(\log r)
       \lim_{N\to\infty}
       \frac{\operatorname{ex}_\circ(N,P_k^r)}{\binom{N}{r-1}},
\]
where $\log$ is natural. Each replacement leaves an $(r-1)$-set
common to two consecutive edges. This suggested counting deletions
in ordered tuples. Let $\Omega_{n,T}$ be the strictly increasing
$n$-tuples in $\{1,\ldots,T\}$ and let $\pi_i$ delete entry $i$. Put
\[
 D_n=\inf_{\substack{T\ge n\\\varnothing\ne A\subseteq\Omega_{n,T}}}
            \frac{T\sum_{i=1}^n|\pi_i A|}{|A|}.
\]
\emph{Crossing-path conjecture.} For every $n\ge1$, set $k=n+1$.
The inner limit exists for each $r\ge k$, and the outer limit
exists with $C_{n+1}=D_n$.
I do not know how important this question is, but even after many
rounds of work with Astra I have been unable to settle it.
I would be delighted to see a proof, even for $C_5=D_4$, and would
also welcome a counterexample.

Represent each tuple by a grid cell of side $1/T$ in
$\{0\le x_1\le\cdots\le x_n\le1\}$. The ratio above divides the sum
of projected cell areas by the occupied volume. In direction $i$
a nonempty column contributes once to $|\pi_i A|$. It has at least
two exposed faces, one at each end, even for a single cell.
If every column in every direction is an interval, the total number
of exposed faces is exactly $2\sum_i|\pi_i A|$.
Projection records occupancy, while perimeter also detects gaps.
Convexity closes gaps in every direction. This led to the question
of when confinement selects a convex body among unrestricted
competitors. The drop problem replaces the hard constraint by a
finite potential and uses Euclidean perimeter. Its proofs are
independent of the conjecture.

\section{The comparison on a bounded target}\label{sec:positive-comparison}

Let $K,g,\lambda$ be as in Theorem~\ref{thm:stationary}.
Write $\Sigma=\partial K$, $f=\lambda-g$ and $H=\Div_{\Sigma}\nu$.
Thus $f$ is concave on $K$ and $f=H$ on $\Sigma$.
Here $E$ is a bounded Borel set of finite perimeter with $|E|=|K|$.
For a bounded Lebesgue measurable target $E_0$ one takes a Borel
representative and intersects it with $\overline{E_0}$, preserving
boundedness and equality almost everywhere to $E_0$.

\begin{proposition}[Comparison at a positive scale]\label{prop:geo-aim}
There exists a finite constant $C$ depending on $K,g$ and an upper
bound for $|y|$ on $E$ such that for each $\delta>0$ there is
a coupling $\pi_\delta\in\Pi(K,E)$ satisfying
\begin{equation}\label{eq:sa-aim}
 P(E)-P(K)+\int\nabla g(x)\cdot(y-x)\dd\pi_\delta(x,y)
 \ \geq\ -C\delta^2 .
\end{equation}
The coupling can be taken to be carried by the graph of a map.
\end{proposition}

The construction will give a lower bound for the left side plus
$C\delta^2$ by two nonnegative quantities. One measures the loss in
a perimeter test on $E$. The other measures the distortion of a
transport on $K$. We will need both quantities before taking limits.
To obtain them we first construct a field on $K$ pointing along the
outer normal at the boundary. Its derivative will supply the weights
for a matrix comparison between the forward and inverse transports.
The parameter $\delta$ keeps the coordinates used in that comparison
bounded. We will send $\delta$ to zero with the target fixed.

\subsection{The convex envelope and its supporting field}

\proofstep{Uniform tangent graphs.}
In a defining chart $K=\{\varphi\le0\}$ we have
$\nu=\nabla\varphi/|\nabla\varphi|$ on $\Sigma$. The derivative of
this unit field in any direction has zero normal component, so its
ambient divergence on the boundary is $H$. A finite cover, a partition
of unity and a cutoff equal to one near $\Sigma$ give a $C^2$ extension
of $\nu$. Its tangential derivative on $\Sigma$ is the shape operator,
which we extend as a matrix $A_z$ by setting $A_z\nu(z)=0$.
For $P_z=I-\nu(z)\otimes\nu(z)$, the graph at $z$ has the form
\[
 X_z(h)=z+h-\omega_z(h)\nu(z),\qquad h\in\nu(z)^\perp,
 \qquad \omega_z(0)=0,\quad D\omega_z(0)=0 .
\]
Differentiation of the normal
$(\nu(z)+\nabla\omega_z)/\sqrt{1+|\nabla\omega_z|^2}$ at the origin
gives $D^2\omega_z(0)=A_z$ on the tangent plane. The radii of the
graphs can be bounded below and their derivatives through order four
bounded above, uniformly in $z$. Indeed, near each fixed base point
choose a smoothly varying orthonormal tangent frame and apply the
implicit function theorem to
$\varphi(z+h-\omega\nu(z))=0$ with $z$ as a parameter. At $h=0$,
$\omega=0$ the derivative in $\omega$ is $-|\nabla\varphi(z)|$.
Shrink the base patches and graph cylinders to have compact closure
in the domains furnished by the theorem, then take a finite cover.

In particular, there is $\kappa>0$ such that
\begin{equation}\label{eq:geo-support}
 \nu(z)\cdot(z-y)\ge\kappa |z-y|^2
 \qquad (z\in\Sigma,\ y\in K).
\end{equation}
In fact compactness of the unit tangent bundle and positivity of the
principal curvatures give $D^2\omega_z(0)\succeq cI$ for a common
$c>0$. In a smaller cylinder $\omega_z(h)\ge c|h|^2/4$.
For $y=z+h-t\nu(z)$ in this cylinder and in $K$ we have
$t\ge\omega_z(h)$ and, on shrinking again, $t\le1$.
Hence $|y-z|^2=|h|^2+t^2\le (4/c+1)t$. If a different point of $K$
were on the supporting plane at $z$, the segment to it would violate
this local bound. The ratio in \eqref{eq:geo-support} therefore has
a positive minimum on the compact set of pairs separated by at least
the common local radius, whenever this set is nonempty. In particular,
$K$ is strictly convex.

\proofstep{Contact spheres.}
Set $o(y)=-|y|^2/2$. Take the lower boundary of the convex hull of its
graph over $K$, that is,
\[
 F(x)=\min\left\{\sum_i\theta_i o(z_i):
  z_i\in K,\ \theta_i\ge0,\ \sum_i\theta_i=1,\
                   \sum_i\theta_i z_i=x\right\}.
\]
The hull is compact by the finite-dimensional Carath\'eodory theorem.
Its vertical sections give the asserted minimum and lower semicontinuity
of $F$. Convex combinations of minimizers show that $F$ is convex.
Jensen's inequality for any convex minorant of $o$ now identifies $F$
as the greatest such minorant. Since all boundary points are extreme,
$F=o$ on $\Sigma$. At an interior point a short segment $[x-h,x+h]\subset K$
gives $F(x)\le o(x)-|h|^2/2$ for $h\ne0$.

Fix $x\in\inter K$. There is a supporting slope $u$ at $x$, by the
supporting hyperplane theorem for a finite convex function at an
interior point. Set $\ell_x(y)=F(x)+u\cdot(y-x)$. Completing a square
in $\ell_x\le F\le o$ gives
\begin{equation}\label{eq:geo-sphere}
 o(y)-\ell_x(y)=\tfrac12(R^2-|y+u|^2)\ge0,\qquad
 R^2=|x+u|^2-2F(x)-|x|^2 .
\end{equation}
In a minimizing representation the average of the left side is zero.
Every positive-weight point is therefore a contact of the sphere
with $K$, and lies on $\Sigma$. Carath\'eodory's theorem applied
to these contacts in $\R^n$ lets us write
\[
 x=\sum_{i=1}^{k}\theta_i z_i,\qquad
 z_i=-u+R\nu_i,\quad \nu_i=\nu(z_i),\qquad
 \theta_i>0,\quad\sum_i\theta_i=1,\quad 2\le k\le n+1 .
\]
Here we combined identical points and used that $x$ is interior.
The sphere normal is the outer normal because the ball encloses $K$.
For distinct contacts put $\Delta z=z_j-z_i$. Equality of the squared radii
and \eqref{eq:geo-support} give
\begin{equation}\label{eq:geo-chord}
 2R\nu_i\cdot \Delta z=-|\Delta z|^2,\qquad
 m:=\tfrac12\diam K\le R\le R_*:=(2\kappa)^{-1}.
\end{equation}
The lower bound uses enclosure alone. The upper bound uses two contacts.
At a boundary point we will use the extension of the interior field,
since arbitrary supporting slopes there need not obey this upper
bound.

\begin{lemma}[Fourth-order estimate at two contacts]\label{lem:geo-4}
Write $P_i=P_{z_i}$, $A_i=A_{z_i}$ and, for $v\perp\nu_i$, put
$Q_i(v)=v\cdot(RA_i-I)v$. There are constants $C_2,C_4$ depending
only on $K$ such that
\[
 0\le Q_i(v)\le C_2|v|^2,\qquad
 Q_i(P_i \Delta z)\le C_4|\Delta z|^4 .
\]
\end{lemma}

\begin{proof}
Let $X(t)$ be a boundary arc with $X(0)=z_i$, $X'(0)=v$. From
$\nu(X(t))\cdot X'(t)=0$ we get
$\nu_i\cdot X''(0)=-v\cdot A_i v$. Its gap from the containing sphere
\[
 h(t)=\tfrac12(R^2-|X(t)+u|^2)
\]
has a minimum of zero at $0$ and
$h''(0)=-(X(0)+u)\cdot X''(0)-|v|^2=Q_i(v)$.
Every tangent vector is realized by such an arc. This proves
nonnegativity, and $C_2=R_*\max_\Sigma\|A_z\|$ works for the upper
bound.

Choose $\rho>0$ so small that if $|\Delta z|\le\rho$, both contacts lie
in the tangent graph at $z_i$, with the projected segment in the
interior of its domain. Use
$X(t)=X_{z_i}(tP_i \Delta z)$ for $t$ near $[0,1]$. Now $X(1)=z_j$,
$X'(0)=P_i \Delta z$ and $|X^{(r)}|\le C|\Delta z|^r$ for $1\le r\le4$.
The gap has double zeros at $0,1$, and
\[
 h^{(4)}=-(X+u)\cdot X^{(4)}
        -4X'\cdot X'''-3|X''|^2
 \le (R_*C+4C^2)|\Delta z|^4 .
\]
To see why this controls the \emph{second} derivative, subtract
$h''(0)t^2(1-t)^2/2$ from $h(t)$. The difference still has double
zeros at the endpoints, and its second derivative also vanishes at
$0$. Its first derivative thus has zeros at $0,1$ and between them,
its second derivative has at least three zeros including $0$, and
its fourth derivative vanishes at an interior point. Consequently
$12h''(0)=h^{(4)}(t_*)$ there. For $|\Delta z|\ge\rho$ the first bound
gives $Q_i(P_i \Delta z)\le C_2\rho^{-2}|\Delta z|^4$.
Taking the larger of the two constants proves the claim.
\end{proof}

\begin{lemma}[A global supporting field]\label{lem:geo-support}
The function $F$ is differentiable on $\inter K$. Its gradient has a
Lipschitz extension $u$ to $K$ and
\[
 F(y)\ge F(x)+u(x)\cdot(y-x)\qquad(x,y\in K).
\]
\end{lemma}

\begin{proof}
\proofstep{A competitor with exactly prescribed barycentre.}
At an interior $x$, fix any supporting slope and the above representation.
Select $i$ with $\theta_i\ge1/(n+1)$ and any $j\ne i$.
We can move the barycentre from $x$ to $x+tw$ for small $|t|$
by changing just $z_i$ and the two weights $\theta_i,\theta_j$.
Indeed, solve for $X(t)\in\Sigma$ and $r(t)\in\R$ in
\[
 r(t)(X(t)-z_j)=\theta_i(z_i-z_j)+tw,\qquad
 X(0)=z_i,\quad r(0)=\theta_i .
\]
The differential in the unknowns at $t=0$ is
$(v,\ell)\mapsto\theta_i v-\ell \Delta z$, $v\in\nu_i^\perp$.
This is invertible since $\nu_i\cdot \Delta z\ne0$ by
\eqref{eq:geo-chord}. The implicit function theorem gives a smooth
local solution, with both $r(t)$ and $\theta_i+\theta_j-r(t)$ positive
after restricting the interval. Adding the contributions of the
unchanged points yields the required barycentre.

Write $v=X'(0)$ and $\ell=r'(0)$. Differentiation and normal
projection give
\[
 \theta_i v=w+\ell \Delta z,\qquad
 \ell |\Delta z|^2=2R\nu_i\cdot w.
\]
For the gap $h$ along $X$ used in Lemma~\ref{lem:geo-4}, all other
points have zero gap. The new representation thus gives the smooth
upper test
\[
 F(x+tw)\le \ell_x(x+tw)+r(t)h(t)=:\varphi_{x,w}(t).
\]
There is equality at $0$. Since $h(0)=h'(0)=0$ the second derivative
of this test at $0$ is $\theta_i Q_i(v)$. Project the velocity
equation onto $\nu_i^\perp$ and apply
$Q_i(a+b)\le 2Q_i(a)+2Q_i(b)$, which follows from $Q_i(a-b)\ge0$.
Lemma~\ref{lem:geo-4} gives
\begin{align*}
 \theta_i Q_i(v)
 &\le \frac{2}{\theta_i}
       \left(Q_i(P_i w)+\ell^2 Q_i(P_i \Delta z)\right)\\
 &\le 2(n+1)\big(C_2+4R_*^2 C_4\big)|w|^2=:2C_*|w|^2 .
\end{align*}
The factor $|\Delta z|^4$ pays exactly for the possible $|\Delta z|^{-4}$
in $\ell^2$. There is no lower bound required for the distance
between the two contacts or for the interval of the upper test.

\proofstep{From tests to an estimate along an entire segment.}
For any $x,y\in\inter K$ and supporting slope $v$ at $x$ we claim
\begin{equation}\label{eq:geo-upper}
 0\le F(y)-F(x)-v\cdot(y-x)\le C_*|y-x|^2 .
\end{equation}
Set $w=y-x$, $a_*=C_*|w|^2$. If the upper bound fails, choose
$\epsilon>0$ such that
\[
 Q(t)=F(x)+(v\cdot w+\epsilon)t+(a_*+\epsilon)t^2
 \quad\text{satisfies}\quad Q(1)<F(y).
\]
The support inequality gives $Q(t)<F(x+tw)$ for a sufficiently
small negative $t=t_0$ with $x+t_0w\in\inter K$.
Thus $Q(t)-F(x+tw)$, continuous on $[t_0,1]$ and zero at $0$, has
a maximum at an interior $t_1$. Replacing $F$ near $t_1$ by the
upper test constructed at $x+t_1w$ preserves that maximum.
Consequently $2(a_*+\epsilon)\le \varphi_{x+t_1w,w}''(0)\le2a_*$, a
contradiction. This proves \eqref{eq:geo-upper}. In particular
the support slope is the derivative at each interior point.

\proofstep{The Lipschitz constant up to the boundary.}
Suppose $B(x,r),B(y,r)\subset\inter K$ and $\ell_0=|x-y|<r$.
Write $v=\nabla F(x)$, $w=\nabla F(y)$, and assume $w\ne v$.
Choose $\ell_0<\tau<r$ and set $a=\tau(w-v)/|w-v|$.
Compare the lower plane at $y$ with the upper bound at $x$,
evaluated at $x+a$. Make the opposite comparison at $y-a$.
Adding gives
\[
 2\tau|w-v|\le (w-v)\cdot(y-x)+2C_*\tau^2
            \le \tau|w-v|+2C_*\tau^2 .
\]
Divide by $\tau$ and let $\tau\downarrow \ell_0$. For arbitrary interior $x,y$,
choose $r>0$ so that both endpoint balls lie in the interior. The
same holds for all balls of radius $r$ centered on the segment by
convexity. Subdivision into lengths less than $r$ and summation yield
$|\nabla F(x)-\nabla F(y)|\le2C_*|x-y|$ on the full interior.

The gradient therefore extends continuously with the same bound to
$K$. For $x_j\in\inter K$ tending to $x\in\Sigma$, pass to the lower
limit in $F(x_j)+u(x_j)\cdot(y-x_j)\le F(y)$ and use lower
semicontinuity of $F$. This proves support at $x$ for every $y\in K$.
Using support in both directions gives, even for boundary points,
\[
 0\le F(y)-F(x)-u(x)\cdot(y-x)
       \le |u(y)-u(x)|\,|y-x|.
\]
In particular $F$ is Lipschitz on $K$ and $u$ is its gradient
relative to $K$.
\end{proof}

\subsection{A trace bound from the motion of the contacts}

Let $u$ denote the field of Lemma~\ref{lem:geo-support} from now on.
Use \eqref{eq:geo-sphere} with $u=u(x)$ to define $R$ throughout
$K$. The bounds in \eqref{eq:geo-chord} pass to this extension by
continuity. At the boundary $R=|x+u(x)|$ and $x+u(x)=R\nu(x)$.
For almost every interior $x$, $T=Du(x)$ exists and is symmetric
positive semidefinite with $\|T\|\le\Lip_K(u)$. Indeed the field is
a Lipschitz gradient, so the weak derivatives agree with the pointwise
ones almost everywhere and mixed derivatives commute. Positivity
follows by differentiating monotonicity along lines. Fix such an $x$
and put
\[
 z=\frac{x+u(x)}{R}=\sum_i\theta_i\nu_i,\qquad |z|\le1.
\]

\proofstep{Moving all the contacts.}
In the previous construction the barycentre was prescribed.
Now choose arbitrary tangent velocities $v_i\perp\nu_i$ and smooth
arcs $X_i(t)\in\Sigma$ with $X_i(0)=z_i$, $X_i'(0)=v_i$. Keep the
weights fixed and let
\[
 x(t)=\sum_i\theta_i X_i(t),\qquad \bar v=x'(0)=\sum_i\theta_i v_i .
\]
Subtracting the affine supporting function at $x$ gives
\[
 F(x(t))-\ell_x(x(t))
 \le\sum_i\theta_i \tfrac12(R^2-|X_i(t)+u(x)|^2).
\]
Since $u$ is differentiable at $x$, integration along the segment
from $x$ to $x(t)$ gives the expansion
$\tfrac12t^2\bar v\cdot T\bar v+o(t^2)$ for the left side. The gap
on each arc again has second derivative $Q_i(v_i)$ at zero. Thus
\begin{equation}\label{eq:geo-motion}
 \bar v\cdot T\bar v\le\sum_i\theta_i Q_i(v_i).
\end{equation}
There is also a constraint on the null space of $T$.
For a fixed contact $z_i$, the function
$F(y)+u(y)\cdot(z_i-y)$ has a maximum at $y=x$, since it is bounded
by $F(z_i)$ and equality holds there. Differentiating in direction
$w$ gives $(Tw)\cdot(z_i-x)=0$. Subtraction and symmetry show
that $T$ kills every contact chord, hence every $\nu_i-\nu_j$.
This argument does not require a differentiable choice of contacts
as $x$ varies.

\begin{lemma}[Contact trace]\label{lem:geo-trace}
At the points under consideration,
\begin{equation}\label{eq:geo-trace}
 n-1+\tr T-z\cdot Tz
 \le R\sum_i\theta_i H(z_i)\le R f(x).
\end{equation}
\end{lemma}

\begin{proof}
Fix $j$. For $\nu_i\ne\nu_j$ let $O_i$ be reflection across the
hyperplane perpendicular to $\nu_i-\nu_j$, explicitly
\[
 O_i e=e-2\,\frac{e\cdot(\nu_i-\nu_j)}{|\nu_i-\nu_j|^2}
                     (\nu_i-\nu_j).
\]
Set $O_i=I$ if the normals coincide. Then $O_i\nu_j=\nu_i$.
Use $v_i=P_iO_i e=O_iP_j e$ in \eqref{eq:geo-motion}.
The differences $v_i-P_j e$ lie in the kernel of $T$ by the
reflection formula. Consequently
$\bar v\cdot T\bar v=(P_j e)\cdot T(P_j e)$.

Sum over an orthonormal basis of choices for $e$. The left side
becomes $\tr(P_j T P_j)=\tr T-\nu_j\cdot T\nu_j=\tr T-z\cdot Tz$,
since $T(z-\nu_j)=0$. For each $i$ the corresponding sum on the right
is
\[
 \tr\big(O_i^{\top}P_i(RA_i-I)P_i O_i\big)
 =R\tr A_i-(n-1).
\]
The first inequality follows since $\tr A_i=H(z_i)$. Finally
$H(z_i)=f(z_i)$ and concavity gives
$\sum_i\theta_i f(z_i)\le f(x)$.
\end{proof}

Only the upper bound $H\le f$ on $\Sigma$ was used in the last
inequality. In particular, if $|H+g-\lambda|\le\eta$ on $\Sigma$
and $g$ is convex on $K$, the trace estimate holds with
$f=\lambda+\eta-g$. In either case $f(x)\ge0$ on $K$ by concavity
and positivity at the boundary.

\subsection{A field for both sides of the transport}

We keep track of a possible error in the pressure equation from this
point on. For the exact equation set $\eta=0$. More generally suppose
that $K$ has the same smooth, positively curved boundary, $g\in C^2(\R^n)$
is convex on $K$ and
\[
 |H+g-\lambda|\le\eta\quad\text{on }\Sigma,\qquad
 f=\lambda+\eta-g .
\]
Then $0\le f-H\le2\eta$ on $\Sigma$. The contact argument reads
$\sum_i\theta_i H(z_i)\le\sum_i\theta_i f(z_i)\le f(x)$.
Equivalently, one can lower $f$ on $\Sigma$ to $H$ and keep it
unchanged in the interior. Every open chord between distinct points
of $K$ lies in the interior, so this lowering preserves concavity.
It can produce a discontinuous function. In all differentiations,
volume integrals and boundary flux calculations below we use the
$C^2$ majorant $f=\lambda+\eta-g$. This distinction accounts for
the error proportional to $\eta$.

\proofstep{The choice of coordinates.}
For each $\delta>0$ define
\begin{equation}\label{eq:geo-coords}
 \begin{aligned}
 s(x)&=\sqrt{-2F(x)-|x|^2+\delta^2},&
 p(x)&=\frac{x+u(x)}{s(x)},\\
 W(t)&=\sqrt{1+|t|^2},&
 Z(t)&=\frac{t}{W(t)},\qquad V=Z\circ p .
 \end{aligned}
\end{equation}
Since $F\le o$, $s\ge\delta$ and all three fields $s,p,V$ are
Lipschitz on $K$ for each fixed $\delta$. In the interior,
$p=\nabla(-s)$. The quantity $sW(p)=\sqrt{R^2+\delta^2}$, in contrast
to $s$ alone, is bounded below by $m$ independently of $\delta$.
We abbreviate
\[
 G=Dp,\qquad L=DV,\qquad b=(sW(p))^{-1},\qquad
 L_u=\Lip_K(u).
\]
Derivative identities on $K$ are understood almost everywhere.
Differentiating $sp=x+u$ yields $sG=I+T+p\otimes p$.
Thus $G$ is symmetric positive definite. Direct differentiation gives
\[
 DZ(p)=W(p)^{-1}(I-V\otimes V),\qquad
 DZ(p)^{-1}=W(p)(I+p\otimes p).
\]
In particular $L=DZ(p)G$ and
\[
 L=b\{I+(I-V\otimes V)T\}.
\]
For later use, $G\succeq b\,DZ(p)^{-1}$ since $T\succeq0$.
Inverting this order and conjugating gives
\begin{equation}\label{eq:geo-lower}
 G^{1/2} L G^{-1/2}=G^{1/2} DZ(p) G^{1/2}\succeq bI .
\end{equation}
The matrices $L$ and $T$ need not commute.

The trace estimate has a particularly simple error. Put $r=1/b$.
Using $V=(R/r)z$, we obtain
\begin{align*}
 \tr L-b
 &=\frac{n-1+\tr T-z\cdot Tz}{r}
     +\frac{\delta^2}{r^3}z\cdot Tz\\
 &\le \frac{R}{r}f+\frac{L_u}{m^3}\delta^2
 \le f+A\delta^2,\qquad A:=L_u/m^3.
\end{align*}
The last step uses $f\ge0$. The purpose of the extra scalar in the
following matrix is to preserve nonnegativity after changing the
metric. Put
\begin{equation}\label{eq:geo-B}
 \gamma=f-\tr L+A\delta^2,\qquad \mathbf{S}=L+\gamma I .
\end{equation}
We have $\gamma\ge-b$ and therefore
$G^{1/2} \mathbf{S} G^{-1/2}\succeq0$ by \eqref{eq:geo-lower}.

\proofstep{Trace on the actual boundary.}
On $\Sigma$ we have $V=\beta\nu$, where
$\beta=R/\sqrt{R^2+\delta^2}$. Since there $R=|x+u(x)|$,
its Lipschitz constant is at most $1+L_u$. Rationalizing $1-\beta$
and differentiating the scalar function of $R$ give
\[
 0\le1-\beta\le C_0\delta^2,\qquad
 \Lip_{\Sigma}(\beta)\le D_0\delta^2,\qquad
 C_0=m^{-2},\quad D_0=(1+L_u)m^{-3}.
\]
Indeed the scalar derivative is $\delta^2/(R^2+\delta^2)^{3/2}$.
The divergence theorem gives
\begin{equation}\label{eq:geo-mass}
 \int_K\tr L\dd x=\int_\Sigma\beta\dd S,\qquad
 0\le P(K)-\int_K\tr L\dd x\le P(K)C_0\delta^2 .
\end{equation}
Here $\dd S$ denotes surface area. The identity $P(K)=\int_\Sigma\dd S$
for the variational perimeter follows by testing with a smooth unit
normal extension in a tubular neighbourhood, cut off inside that
neighbourhood. The opposite bound is immediate from Gauss' theorem.

\begin{lemma}[Stress estimate]\label{lem:geo-stress}
For every Lipschitz vector field $\xi$ on $K$,
\begin{equation}\label{eq:sa-stress}
 \begin{split}
 \left|\int_K\tr(\mathbf{S}D\xi)\dd x-\int_K\nabla g\cdot\xi\dd x\right|
 &\le P(K)\big(C_{\rm st}\delta^2+2\eta\big)\|\xi\|_{\infty,K},\\
 C_{\rm st}&=D_0+C_0\|H\|_{\infty,\Sigma}+A .
 \end{split}
\end{equation}
In particular the bound is independent of $\Lip_K(\xi)$.
\end{lemma}

\begin{proof}
Take $\xi$ smooth on a neighbourhood of $K$, and use
$(D\xi)_{ij}=\partial_j\xi_i$. Form the Lipschitz field
\[
 \mathcal R=(D\xi-(\Div\xi)I)V+(f+A\delta^2)\xi .
\]
In the divergence of $D\xi\,V$ the second derivative term is
$\sum_{i,j}(\partial_i\partial_j\xi_i)V_j=\nabla(\Div\xi)\cdot V$.
It cancels against the corresponding term in $\Div((\Div\xi)V)$.
The remaining expression is
\[
 \Div\mathcal R
 =\tr(LD\xi)+(f-\tr L+A\delta^2)\Div\xi-\nabla g\cdot\xi
 =\tr(\mathbf{S}D\xi)-\nabla g\cdot\xi .
\]
This step takes no derivative of $L$. The divergence theorem for
Lipschitz fields identifies the signed expression on the left of
\eqref{eq:sa-stress} with the integral of
\[
 \mathcal R\cdot\nu
 =-\beta\Div_\Sigma\xi+(f+A\delta^2)\xi\cdot\nu ,
 \qquad \Div_\Sigma\xi=\Div\xi-\nu\cdot D\xi\,\nu.
\]
Writing $\xi_\top=\xi-(\xi\cdot\nu)\nu$, we have
$\Div_\Sigma\xi=\Div_\Sigma\xi_\top+H(\xi\cdot\nu)$.
Thus integration by parts on the closed surface gives the flux
\begin{equation}\label{eq:geo-flux}
 \int_\Sigma\left[
   \nabla_\Sigma\beta\cdot\xi_\top
    +\big((f-H)+(1-\beta)H+A\delta^2\big)\xi\cdot\nu
   \right]\dd S .
\end{equation}
For clarity, this formula needs only tangential regularity of $\beta$.
One can extend the scalar $\beta$ from $\Sigma$ with its Lipschitz
constant $D_0\delta^2$ by the infimum of cones, and mollify.
For every resulting smooth $\beta_j$ use
$\int_\Sigma\Div_\Sigma(\beta_j\xi_\top)\dd S=0$. Then
$|\nabla_\Sigma\beta_j|\le D_0\delta^2$, and $\beta_j\to\beta$
uniformly on $\Sigma$. Passing to the limit on the side containing
$\beta_j\Div_\Sigma\xi_\top$ proves the required bound without
requiring pointwise convergence of the tangential derivatives.

To verify the same boundary expression directly by ambient
differentiation, multiply a $C^2$ extension of $\nu$ by the smooth
factor $\beta_j$, obtaining a field $\widetilde V_j$. In the flux of
$\mathcal R$ this amounts to replacing $\beta$ by $\beta_j$.
In the volume integral the cancellation of second derivatives
works in either order, since
$\tr(D\widetilde V_jD\xi)=\tr(D\xi D\widetilde V_j)$. Thus this flux is also the flux of
\[
 (D\widetilde V_j-(\Div \widetilde V_j)I)\xi+(f+A\delta^2)\xi .
\]
In its normal component the two occurrences of
$(\nu\cdot D\widetilde V_j\,\nu)(\xi\cdot\nu)$ cancel. In tangential directions
$v$ one has $\nu\cdot D\widetilde V_j\,v=D_v\beta_j$ and
$\tr(D\widetilde V_j P_z)=\beta_j H$. This gives precisely
\eqref{eq:geo-flux} with $\beta_j$ and exhibits the independence of
the chosen extension.

The term $f-H$ contributes at most $2\eta P(K)\|\xi\|_{\infty,K}$.
The other three coefficients are bounded by $D_0\delta^2$,
$C_0\|H\|_{\infty,\Sigma}\delta^2$ and $A\delta^2$, respectively.

Finally, extend each component of a Lipschitz $\xi$ from $K$ by a
Lipschitz extension and mollify. The approximations converge uniformly
on $K$, their derivatives are uniformly bounded for this fixed $\xi$,
and those derivatives converge almost everywhere in the interior.
For fixed $\delta$ the matrix $\mathbf{S}$ is essentially bounded. Dominated
convergence in the two volume integrals proves
\eqref{eq:sa-stress}, with no dependence of its constant on the
derivatives of the approximations.
\end{proof}

\subsection{The two transport potentials and their Jacobians}

\proofstep{Absolute continuity in slope coordinates.}
To use a forward and an inverse transport with the same graph we need
absolute continuity on both sides. Write $\mu=p_\#\mu_K$.
The identity defining $s$ and the supporting inequality for $F$ give
\[
 s(y)^2-s(x)^2
 \le -2s(x)p(x)\cdot(y-x)-|y-x|^2 .
\]
Subtracting $(s(y)-s(x))^2$ from the left and dividing by $2s(x)$
shows that, for $\alpha=1/\max_K s>0$,
\begin{equation}\label{eq:geo-roof}
 -s(y)\ge -s(x)+p(x)\cdot(y-x)+\tfrac{\alpha}{2}|y-x|^2
 \qquad(x,y\in K).
\end{equation}
Addition with the reversed inequality yields
$(p(y)-p(x))\cdot(y-x)\ge\alpha|y-x|^2$. Thus $p$ is injective
and its inverse on $p(K)$ is Lipschitz with constant $\alpha^{-1}$.
A null set in slope space intersects $p(K)$ in a null set, which
the inverse maps to a null set. This proves $\mu\ll\dd x$.
The other measure $\mu_E$ is absolutely continuous by definition.

\proofstep{One optimal plan in both directions.}
Choose bounds $R_K,R_E,R_p$ for $|x|$ on $K$, $|y|$ on $E$ and
$|p|$ on $K$, respectively. The last can depend on $\delta$.
Among the couplings of $\mu$ and $\mu_E$ choose one maximizing
$\int t\cdot y\dd\pi(t,y)$. A coupling exists by taking the product
divided by the common mass. The couplings form a weakly compact set
of measures on $p(K)\times\overline E$ and the integrand is continuous
there. Its maximizers also minimize the squared distance because the
two marginal square integrals are fixed.

We spell out why we get globally Lipschitz convex potentials.
The support $\mathcal C$ of a maximizing plan is cyclically monotone,
in the sense that for any $(t_i,y_i)\in\mathcal C$,
$0\le i\le k$, with $t_{k+1}=t_0$,
\[
 \sum_{i=0}^k y_i\cdot(t_{i+1}-t_i)\le0 .
\]
If this sum were positive, it would remain positive for all choices in
small product neighbourhoods of the pairs. For each neighbourhood,
normalize the restriction of the plan to a probability. Take the
product of these probabilities and, in each tuple, replace the pairs
$(t_i,y_i)$ by $(t_{i+1},y_i)$. Subtract a small common multiple
of the sum of the old pair distributions from the plan, and add the
same multiple of the sum of the new ones. A multiple no larger than
the smallest neighbourhood mass divided by $k+1$ suffices for
nonnegativity even with overlaps. Both marginals are unchanged and
the score increases, a contradiction.

Fix a pair $(t_0,y_0)\in\mathcal C$. For $t\in\R^n$ define
\[
 \Phi(t)=\sup\left\{
 \sum_{i=0}^{k-1}y_i\cdot(t_{i+1}-t_i)+y_k\cdot(t-t_k)
 : k\ge0,\ (t_i,y_i)\in\mathcal C\ (1\le i\le k)\right\}.
\]
At $t_0$ the supremum is zero by the cycle inequality and the choice
$k=0$. The functions in the supremum are affine with slopes bounded
by $R_E$. Thus $\Phi$ is finite, convex and $R_E$-Lipschitz.
Appending $(t,y)\in\mathcal C$ to paths ending at $t$ gives
$y\in\partial\Phi(t)$, where $\partial$ denotes the convex
subdifferential. Reversing the order of each cycle gives the cycle
inequality for the transposed support. The same construction gives
a convex $R_p$-Lipschitz function $\psi$ with
$t\in\partial\psi(y)$ for $(t,y)\in\mathcal C$.

At differentiability points these subgradients are unique.
By absolute continuity and Rademacher's theorem the chosen plan
is therefore carried simultaneously by $y=\nabla\Phi(t)$ and
$t=q(y):=\nabla\psi(y)$. Choose Borel versions of the gradients,
for example by taking limits of coordinate difference quotients
on the differentiability sets and setting the values to zero elsewhere.
For $Y(x)=\nabla\Phi(p(x))$, this proves
\begin{equation}\label{eq:geo-push}
 Y_\#\mu_K=\mu_E,\qquad q_\#\mu_E=\mu,\qquad
 q(Y(x))=p(x)\quad\text{for }\mu_K\text{-a.e. } x .
\end{equation}
Also $\nabla\Phi(q(y))=y$ for $\mu_E$-almost every $y$.
For a Borel target we can reset $Y(x)$ to a fixed $y_*\in E$
wherever $Y(x)\notin E$. The pushforward identity shows that this
changes $Y$ on a null set only. All statements refer to this single
choice of plan.

\proofstep{The derivatives used below.}
For a finite convex function $h$ we use Alexandrov's second
differentiability theorem. At almost every $t$ there is a symmetric
positive semidefinite matrix $D^2_{\rm A} h(t)=Q$ such that
\begin{equation}\label{eq:geo-jet}
 h(t+v)=h(t)+\nabla h(t)\cdot v+\tfrac12 v\cdot Qv+o(|v|^2).
\end{equation}
Positivity also follows by adding the expansions at $v$ and $-v$.
This expansion implies the derivative of $\nabla h$ \emph{relative
to the differentiability set} of $h$. To check it, take $t+v$ in
that set, a unit vector $e$ and a fixed $0<\tau<1$. Bound
$\nabla h(t+v)\cdot e$ between the two one-sided difference quotients
at $t+v$ with step $\tau|v|$ in direction $e$. Inserting
\eqref{eq:geo-jet} at all three points gives
\[
 \big|(\nabla h(t+v)-\nabla h(t)-Qv)\cdot e\big|
 \le \tfrac12\tau|v|\|Q\|+o_\tau(|v|).
\]
Divide by $|v|$, take the upper limit for a fixed orthonormal basis
of directions and then send $\tau$ to zero. This argument does not
differentiate arbitrary values assigned on the exceptional set.
One can choose Borel versions of the matrices by taking limits of
second differences in basis directions and their pairwise sums,
then polarizing. We write $U_\Phi=D^2_{\rm A}\Phi$ and
$U=D^2_{\rm A}\psi$ for the forward and inverse potentials,
respectively.

\begin{lemma}[Paired Jacobians]\label{lem:geo-jac}
For almost every $x\in K$ put $M=U_\Phi(p(x))G(x)$. Then
\begin{equation}\label{eq:geo-jac}
 \det M=1,\qquad U(Y(x))M=G(x).
\end{equation}
Consequently, with $N=M^{-1}$, we have
$GN=U(Y)$ and $DZ(p)U(Y)=LN$.
\end{lemma}

\begin{proof}
Take a common Borel set $S\subset\inter K$ of full $\mu_K$ measure
on which $Y(x)\in E$, $q(Y(x))=p(x)$, the derivative $G$ exists
and is positive definite, and both Alexandrov expansions hold
at the paired points $p(x)$ and $Y(x)$. Such a set exists by
\eqref{eq:geo-push} and absolute continuity. The inverse identity
and injectivity of $p$ make $Y$ injective on $S$.

Relative to $S$ the derivative of $Y$ is $M$ by the chain rule.
For $x'\to x$ in $S$, write $y'=Y(x')$, $y=Y(x)$. Then
$y'-y=M(x'-x)+o(|x'-x|)$, and
\[
 p(x')-p(x)=q(y')-q(y)
   =U(y)(y'-y)+o(|y'-y|).
\]
At density points of $S$ the relative derivative is unique, since all
directions are limits of directions of chords from the point into
$S$. This proves $U(Y)M=G$ almost everywhere.

For any Borel $D\subset S$, the image $Y(D)$ is Borel by the Borel
injection theorem. Since $Y(D)\subset E$, pushforward and injectivity
on $S$ imply $|Y(D)|=|D|$. On the other hand the area formula gives
\[
 |Y(D)|=\int_D|\det M(x)|\dd x .
\]
Here is the reduction to its usual Lipschitz version. Relative
differentiability makes $Y$ continuous on $S$. Cover $S$ by the sets
of $x$ where $|Y(z)-Y(x)|\le j|z-x|$ for all $z\in S$ with
$|z-x|<1/j$, for integers $j\ge1$. These sets are Borel, since a
countable dense subset of $S$ suffices to test the inequalities.
Intersect each with cubes of diameter less than $1/j$, and disjointify
the resulting countable cover. On each piece $Y$ has a Lipschitz
extension to $\R^n$ by componentwise extension. At almost every point
of the piece the derivative of that extension agrees with $M$ by
density and differentiability. The area formula for the extension on
the piece counts each image point once. The images of disjoint pieces
are disjoint by injectivity, proving the formula by summation.

Varying $D$ gives $|\det M|=1$ almost everywhere. Since
$U_\Phi\succeq0$ and $G\succ0$, the determinant of their product
is nonnegative. This fixes the sign and proves \eqref{eq:geo-jac}.
Multiplication by $N$ on the right and then by $DZ(p)$ on the left
gives the two remaining identities.
\end{proof}

\subsection{The comparison of the two traces}

\proofstep{A pointwise nonnegative quantity.}
The target perimeter will control $\tr(DZ(q)U)$, hence the integral
of $\tr(LN)$ against $\mu_K$. The source estimate controls
$\tr(\mathbf{S}(M-I))$. The following computation explains the use of exactly
these two expressions. At paired points of Lemma~\ref{lem:geo-jac} set
\begin{equation}\label{eq:geo-J}
 J=\tr\big(L(N-I)\big)+\tr\big(\mathbf{S}(M-I)\big).
\end{equation}
We may set this Borel function to zero on the exceptional set.
For a matrix $B$ write $\widehat B=G^{1/2}B G^{-1/2}$. Then
\[
 \widehat M=G^{1/2}U_\Phi(p)G^{1/2},\qquad
 \mathbf{Q}:=\widehat N=\widehat M^{-1},\qquad
 \widehat{\mathbf{S}}=\widehat L+\gamma I .
\]
The first matrix is positive definite by semidefiniteness and
$\det M=1$. By \eqref{eq:geo-lower}, $\widehat L\succeq bI$.
Choose an orthonormal eigenbasis $e_i$ of $\widehat M$, and put
\[
 w_i=e_i\cdot\widehat M e_i>0,\qquad
 \chi_i=e_i\cdot\widehat L e_i-b\ge0 .
\]
Since the matrices multiplying $\widehat L$ and $\widehat{\mathbf{S}}$ in
the traces are diagonal in this basis, only their diagonal entries
are needed. Invariance of the trace under conjugation gives
\begin{align}
 J
 &=\sum_i\left[(b+\chi_i)(w_i^{-1}-1)
              +(b+\gamma+\chi_i)(w_i-1)\right]\notag\\
 &=b(\tr N-n)+(b+\gamma)(\tr M-n)
              +\sum_i \chi_i\frac{(w_i-1)^2}{w_i}\notag\\
 &\ge b(\tr N-n)\ge0 .\label{eq:geo-excess}
\end{align}
Indeed $\prod_i w_i=1$, so both $\sum_iw_i$ and $\sum_i w_i^{-1}$
are at least $n$, and $b+\gamma\ge0$. We will also use
\begin{equation}\label{eq:geo-positive}
 \tr(\mathbf{S}BG)=\tr\big(\widehat{\mathbf{S}}\,G^{1/2}BG^{1/2}\big)\ge0
 \qquad(B=B^{\top}\succeq0).
\end{equation}
Both factors in the last trace are positive semidefinite. The assertion
follows by evaluating in an orthonormal eigenbasis of either
factor.

\proofstep{Smooth approximation at second differentiability points.}
Let $h_j=h*\rho_{\epsilon_j}$ for a globally Lipschitz convex function
$h$, where $\rho_\epsilon(v)=\epsilon^{-n}\rho(v/\epsilon)$,
$\rho$ is smooth, nonnegative, of mass one and supported in the unit
ball, and $\epsilon_j\downarrow0$. Convolution preserves convexity
and the Lipschitz bound. At a point $t$ satisfying \eqref{eq:geo-jet}
let $P_t$ be the quadratic Taylor polynomial there. For $k=1,2$,
\[
 \big\|D^k((h-P_t)*\rho_\epsilon)(t)\big\|
 \le \epsilon^{-k}\|D^k\rho\|_{L^1}
         \sup_{|z-t|\le\epsilon}|h(z)-P_t(z)|
 =o(\epsilon^{2-k}).
\]
Convolution of the polynomial preserves its Hessian and gives gradient
converging to $\nabla h(t)$ at $t$. Thus
$\nabla h_j(t)\to\nabla h(t)$ and $D^2h_j(t)\to D^2_{\rm A}h(t)$.
We use this convergence only at almost every point. No assumption
of absolute continuity of the distributional Hessian is needed.

\proofstep{The inverse test on the target.}
Apply this approximation to $\psi$ and put $q_j=\nabla\psi_j$.
The field $Z(q_j)$ has norm at most one. Multiply it by a smooth
compactly supported cutoff with values in $[0,1]$ equal to one in a
neighbourhood of $\overline E$. This is an admissible perimeter test.
On $E$ its divergence is
\[
 I_j(y)=\tr\big(DZ(q_j(y))D^2\psi_j(y)\big)\ge0
\]
because both factors are positive semidefinite. The derivative of the
cutoff vanishes on $E$, which is the only region where we use this sign.
Hence $\int_E I_j\dd y\le P(E)$, and Fatou's lemma shows that
\[
 I_\psi(y):=\tr\big(DZ(q(y))U(y)\big)\ge0,\qquad
 \int_E I_\psi\dd y\le P(E)
\]
with the pointwise inequality understood almost everywhere.
By \eqref{eq:geo-push} and Lemma~\ref{lem:geo-jac},
\begin{equation}\label{eq:geo-inv}
 \int_K\tr(LN)\dd x=\int_E I_\psi\dd y,\qquad
 D_{\rm inv}:=P(E)-\int_E I_\psi\dd y\ge0 .
\end{equation}
The inverse loss is
computed on the original target, even if that target has no
interior.

\proofstep{The forward test on the source.}
Mollify $\Phi$ in the same way and put
$\xi_j(x)=\nabla\Phi_j(p(x))-x$. This is Lipschitz on $K$ since $p$
is Lipschitz and $p(K)$ is compact. Also
$\|\xi_j\|_{\infty,K}\le R_E+R_K$, by the Lipschitz bound on $\Phi$.
The derivative of $\xi_j$ is $D^2\Phi_j(p)G-I$ almost everywhere.
The stress estimate therefore gives
\begin{align*}
 \int_K\tr\big(\mathbf{S}D^2\Phi_j(p)G\big)\dd x
 &\le \int_K\tr \mathbf{S}\dd x+\int_K\nabla g\cdot\xi_j\dd x\\
 &\quad+P(K)(C_{\rm st}\delta^2+2\eta)(R_E+R_K).
\end{align*}
By \eqref{eq:geo-positive} the integrand on the left is nonnegative.
The absolute continuity of $p_\#\mu_K$ implies convergence of the
smoothed gradients and Hessians at $p(x)$ for almost every $x\in K$.
Use Fatou's lemma on the left and dominated convergence for the
linear term on the right. The integral of $\tr \mathbf{S}$ is finite for
this fixed $\delta$. Subtracting it \emph{after} taking the limit gives
\begin{equation}\label{eq:geo-forward}
 \begin{split}
 \int_K\tr\big(\mathbf{S}(M-I)\big)\dd x
 &\le \int_K\nabla g(x)\cdot(Y(x)-x)\dd x\\
 &\quad+P(K)(C_{\rm st}\delta^2+2\eta)(R_E+R_K).
 \end{split}
\end{equation}
This proves integrability of the forward term, since the unsubtracted
term has a nonnegative integrand and finite integral.

\proofstep{Accounting for both losses.}
All the terms of \eqref{eq:geo-J} are now integrable. Add the inverse
loss to its integral. By \eqref{eq:geo-inv} the entire integral of
$\tr(LN)$ cancels, leaving the exact equality
\begin{equation}\label{eq:geo-defect}
 D_{\rm inv}+\int_K J\dd x
 =P(E)-\int_K\tr L\dd x+\int_K\tr\big(\mathbf{S}(M-I)\big)\dd x .
\end{equation}
Recall that $D(Y)=P(E)-P(K)+\int_K\nabla g(x)\cdot(Y(x)-x)\dd x$.
Equations \eqref{eq:geo-mass}, \eqref{eq:geo-excess} and
\eqref{eq:geo-forward} yield
\begin{equation}\label{eq:geo-residual}
 \begin{aligned}
 0\le D_{\rm inv}+\int_K J\dd x
 &\le D(Y)+C_{\rm reg}\delta^2+2\eta P(K)(R_E+R_K),\\
 C_{\rm reg}&=P(K)\big(C_0+C_{\rm st}(R_E+R_K)\big),\\
 0\le\frac{\tr N-n}{sW(p)}&\le J\qquad\text{a.e. on }K .
 \end{aligned}
\end{equation}
In particular the coefficient of $\eta$ uses only perimeter and size.
The possibly large Lipschitz bound for the supporting field enters
$C_{\rm reg}$, which is fixed before $\delta$ is chosen. All the quantities
in \eqref{eq:geo-residual} are obtained from the same map $Y$.
By pushforward the plan $\pi_\delta=(\Id,Y)_\#\mu_K$ is a coupling
of the desired marginals and its linear remainder equals $D(Y)$.
Taking $\eta=0$ proves Proposition~\ref{prop:geo-aim}.

\proofstep{Eliminating the scale at the level of the cost.}
Maximize $\int\nabla g(x)\cdot(y-x)\dd\pi$ over
$\pi\in\Pi(K,E)$. Such a plan exists since the marginals have
compact support and the integrand is continuous there. Its linear
remainder dominates $D(Y)$ for every positive scale. Thus one and
the same plan has remainder at least
$-C_{\rm reg}\delta^2-2\eta P(K)(R_E+R_K)$ for all $\delta>0$. Sending
$\delta$ to zero proves a lower bound of $-2\eta P(K)(R_E+R_K)$
for this plan. In the stationary case we obtain
\begin{equation}\label{eq:sa-qual}
 P(E)-P(K)+\int\nabla g(x)\cdot(y-x)\dd\pi(x,y)\ge0 .
\end{equation}
No convergence of the maps as $\delta\downarrow0$ is required.
When a later argument needs the two separate losses, we will keep
the graph at a suitably chosen positive scale and apply
\eqref{eq:geo-residual} before maximizing.

\section{The convex minimization problem}\label{sec:convexclass}

In this section $g$ is finite, convex and coercive, and $v>0$.
We first use variations that stay in the convex class. These give,
successively, an inner ball, an equation on the boundary, and a quadratic
lower bound on the separation from each supporting plane. The inner
ball controls the curvature from above. The lower bound on separation
will control it from below. Neither estimate requires a differentiable
potential. The notation in this section is local. In particular,
$r$ will be the radius of an interior rolling ball, and $U$ and $W$
will denote a tangent graph height and its gradient.

\subsection{A compact family and an interior ball}

\begin{lemma}[Compactness at bounded energy]\label{lem:regcompact}
The energy attains its minimum among convex bodies of volume $v$.
Each energy sublevel in this class is contained in a fixed ball.
\end{lemma}
\begin{proof}
A ball of the prescribed volume has finite energy. Fix an energy bound
$M$ at least this large. With $c_0=\inf g$, any body $J$ in the
sublevel satisfies
\[
 \int_J(g-c_0)\dd x\le M-c_0v .
\]
Choose $R_M>0$ so that $g-c_0>4^n(M-c_0v+1)/v$ outside $\overline B_{R_M}$.
Then $|J\setminus\overline B_{R_M}|<4^{-n}v$. Choose $p\in J$ maximizing
$|p|$. Every $y\in J$ satisfies
$|(3p+y)/4|\ge(3|p|-|y|)/4\ge |p|/2$.
If $|p|>2R_M$, the set $(3p+J)/4$, of volume $4^{-n}v$, lies in
$J\setminus\overline B_{R_M}$ by convexity, a contradiction.

Take a minimizing sequence in this ball of radius $2R_M$ and use
Blaschke selection for nonempty compact convex sets. Write $K$ for
a Hausdorff limit along a subsequence. Every fixed outer neighbourhood
of $K$ contains the late members, so $|K|\ge v$ by continuity of
volume from above. Thus $K$ has nonempty interior. Every compact subset
of its interior lies in all sufficiently late members. Indeed, an inner
ball of radius $\eta$ about a point gives a margin at least $\eta$ in
every support inequality, while the support functions on the unit
sphere differ by at most the Hausdorff distance. The boundary of a
convex body has zero volume, so the indicators converge almost
everywhere and in $L^1$. In particular $|K|=v$. The potential integral
converges since $g$ is bounded on the common ball. Each perimeter
test integral converges as well, and taking their supremum gives
lower semicontinuity of perimeter.
\end{proof}

Fix \emph{any} minimizing body $K$ in this class. In what follows
we use that a finite convex function is Lipschitz on every compact
ball. For instance, the oscillation on a ball enlarged by one bounds
the absolute values of directional secant slopes on the original ball,
by extending the corresponding line segment by one at both ends.

\begin{lemma}[Cost of an inward cut]\label{lem:regcut}
There is $C_{\rm cut}>0$ such that for every convex $J\subset K$,
\begin{equation}\label{eq:reginward}
 P(K)\le P(J)+C_{\rm cut}|K\setminus J|.
\end{equation}
\end{lemma}
\begin{proof}
Write $m=|K\setminus J|$. If $m\ge v/2$, one can use $2P(K)/v$
as coefficient. Otherwise the closure of $J$ is a body differing
from $J$ by a null set, so we may take $J$ closed. We may also
assume $P(J)\le P(K)$. Put $\lambda_0=(v/(v-m))^{1/n}$. Then
$1\le\lambda_0\le2$, $\lambda_0^n-1\le 2m/v$, and $\lambda_0 J$
is allowed in the convex minimization. Its perimeter is
$\lambda_0^{n-1}P(J)$ by a change of scale in the test fields.
Choose $T>0$ with $K\subset B_T$, and let $G_g,L_g$ bound $|g|$ and the
Lipschitz constant of $g$ on $\overline B_{2T}$. The potential error
is bounded by
\[
 \left|\lambda_0^n\int_J g(\lambda_0 x)\dd x-\int_Kg\dd x\right|
 \le (\lambda_0^n-1)vG_g+vL_g T(\lambda_0-1)+G_g m .
\]
Comparing energies proves \eqref{eq:reginward}.
\end{proof}

Write $h_K(u)=\max_{x\in K}u\cdot x$. A cap of depth $\tau>0$ and
direction $u\in\Sn$ is the part of $K$ above the plane
$u\cdot x=h_K(u)-\tau$. If this cap is narrow in a tangential direction,
a field pointing nearly along $u$ can still have a sizeable positive
divergence in that direction. We exploit this while keeping the cost
of joining it to an arbitrary test below the plane uniform in the test.

\begin{lemma}[Tangential width of a cap]\label{lem:regwidth}
For $0<\tau<1$, $u,e\in\Sn$, $u\cdot e=0$, the width in direction $e$
of the closed cap $\{x\in K:u\cdot x\ge h_K(u)-\tau\}$ is at least
$c_{\rm w}\sqrt{\tau}$, where, with $C_{\rm cut}$ as in \eqref{eq:reginward},
\[
 a=C_{\rm cut}+1,\qquad C_{\rm cap}=a+2n,\qquad c_{\rm w}=\frac{2}{a\sqrt{C_{\rm cap}}}.
\]
\end{lemma}
\begin{proof}
Put $l(x)=u\cdot x-h_K(u)+\tau$, $J=K\cap\{l\le0\}$,
$Q=K\cap\{l>0\}$. We have $|Q|>0$, since an interior point
can be moved towards a support point to give an interior point in $Q$.
Suppose the closed cap lies in $|e\cdot x-c_e|\le\ell$.
Define
\[
 D=1+\frac{a^2\ell^2}{2}+\frac{\tau}{4C_{\rm cap}},\qquad
 \Xi_0(x)=\frac{u+a(e\cdot x-c_e)e}{D}.
\]
The first correction uses $\sqrt{1+z}\le 1+z/2$ for $z\ge0$.
The second gives strict room to cut off the field and will use up only
$1/4$ in the final comparison. Indeed,
$|\Xi_0|^2\le(1+a^2\ell^2)/D^2<1$ on the closed cap. By compactness
a smooth cutoff in the open set $|\Xi_0|<1$, equal to one near the cap,
gives a compactly supported field $\Xi$ with $|\Xi|\le1$ and
\[
 u\cdot \Xi=1/D,\qquad \Div \Xi=a/D
 \quad\text{throughout the cap}.
\]

Let $\xi$ be any admissible perimeter test for $J$ and
$M_\xi=\sup_K|\Div \xi|$. For $0<\delta<\tau$ the strip
$S=Q\cap\{l<\delta\}$ satisfies
\[
 |S|\le\big[1-(1-\delta/\tau)^n\big]|Q|
          \le(n\delta/\tau)|Q|.
\]
Indeed, contraction towards a point with $l=\tau$ by the factor
$1-\delta/\tau$ carries $Q$ into $Q\cap\{l>\delta\}$.
Take a nondecreasing $C^1$ function $\chi$ equal to zero below $0$
and one above $\delta$, with $0\le\chi'\le2/\delta$. For example
integrate the tent function of base $[0,\delta]$ and height
$2/\delta$. The test
$\xi_*=(1-\chi(l))\xi+\chi(l)\Xi$ has norm at most one. On $S$,
\begin{align*}
 \Div \xi_*&=(1-\chi(l))\Div \xi+\chi(l)a/D+\chi'(l)u\cdot(\Xi-\xi)\\
 &\ge a/D-(M_\xi+a)-(2/\delta)(1-1/D).
\end{align*}
Outside the strip it has the original divergence on $J$ and
divergence $a/D$ on $Q\setminus S$. Choose
$\delta=\tau/(4n(M_\xi+a))$. Then $(M_\xi+a)|S|\le |Q|/4$, while the
term containing $\chi'$ costs at most $(2n/\tau)(1-1/D)|Q|$.
Consequently
\[
 P(K)\ge \int_J\Div \xi\dd x+
 |Q|\left(\frac aD-\frac14-\frac{2n}{\tau}(1-D^{-1})\right).
\]
Now take the supremum over $\xi$. The expression in parentheses is
independent of $M_\xi$ and by \eqref{eq:reginward} is at most $C_{\rm cut}$.
Multiplication by $D$ and $a-C_{\rm cut}=1$ give
\[
 \frac34\le (C_{\rm cut}+1/4+2n/\tau)(D-1)
 \le \frac{C_{\rm cap}}{\tau}(D-1)
 =\frac{C_{\rm cap}a^2\ell^2}{2\tau}+\frac14 .
\]
It follows that $\ell\ge\sqrt \tau/(a\sqrt{C_{\rm cap}})$. Take $c_e$ halfway
between the smallest and largest values of $e\cdot x$ on the closed
cap and $\ell$ equal to half their difference.
\end{proof}

\begin{lemma}[Rolling ball and signed support]\label{lem:regroll}
There exists $r>0$ such that for every $p\in\partial K$ and every
unit outer support normal $u$ at $p$,
$\overline B_r(p-ru)\subset K$. In particular the normal is unique
and satisfies $r|\nu(p)-\nu(q)|\le|p-q|$.
The signed support function
\[
 d_K(x)=\max_{u\in\Sn}\{x\cdot u-h_K(u)\}
\]
is convex and $1$-Lipschitz. It is negative in the interior, zero
on the boundary and positive outside. On $\{d_K>-r/2\}$ its gradient
$\mathcal{N}$ is a unit field of Lipschitz constant at most $2/r$, equal to
$\nu$ on the boundary.
\end{lemma}
\begin{proof}
For orthogonal unit vectors $u,e$ and $0<\xi<4/c_{\rm w}$, apply
Lemma~\ref{lem:regwidth} at depth $t^2$, where $t=c_{\rm w}\xi/4$.
Take the extreme points of the cap in direction $e$ as tests in
$h_K(u+\xi e)$ and $h_K(u-\xi e)$, respectively. Thus
\[
 h_K(u+\xi e)+h_K(u-\xi e)-2h_K(u)
 \ge c_{\rm w}\xi t-2t^2=(c_{\rm w}^2/8)\xi^2 .
\]
With $r_0$ the radius of an interior ball, take
$r=\min(c_{\rm w}^2/8,8r_0)/8$. Then $h_{K,r}=h_K-r|\cdot|$ has strictly positive symmetric
second difference at $u$ along each such tangential line, since
$2(\sqrt{1+\xi^2}-1)\le\xi^2$.

We give the passage to convexity of $h_{K,r}$. On a line through zero
it follows from $h_{K,r}(w)+h_{K,r}(-w)\ge0$, a consequence of the interior
ball. If convexity failed on a segment with line missing the origin,
subtract the affine interpolation at its endpoints. The positive
maximum of the difference would occur at an interior point $z$.
Adding that maximum to the interpolation gives an affine majorant
on the segment touching at $z$. In the plane spanned by the endpoints,
this affine function on the line extends to a linear functional
since the line misses zero. By positive homogeneity the functional
majorizes $h_{K,r}$ on the cone over the segment and touches at $u=z/|z|$.
This contradicts the strict second difference along a unit tangent
$e$ in that plane for small $\xi>0$.

If $p\cdot u=h_K(u)$ with $p\in K$ and $|u|=1$, use
$h_K(w)\ge p\cdot w$ for $w=(1-\theta)u+\theta v$ and convexity of
$h_{K,r}$. Subtract the value at $u$, divide by $\theta$, and let
$\theta\downarrow0$. Differentiability of the norm at $u$ gives
\[
 h_K(v)\ge (p-ru)\cdot v+r|v|\qquad(v\in\R^n).
\]
This is precisely containment of the asserted ball. For a second
support pair $(q,w)$, applying this inequality to $w$ and its
counterpart to $u$ gives
$(p-q)\cdot(u-w)\ge r|u-w|^2$. This proves the normal assertions.

The elementary properties of $d_K$ follow from the supporting
half-space description. For a maximizing $u$, the
point $p=x-d_K(x)u$ is a contact with normal $u$. For $d_K(x)\le0$ the ball
of radius $-d_K(x)$ about $x$ is contained in $K$ by all the support
inequalities. For $d_K(x)>0$, project $x$ onto $K$. The direction from the
projection to $x$ attains the projection distance in the definition
of $d_K$, and equality in Cauchy--Schwarz forces $u$ to be this
direction. By the inner ball at $p$,
\begin{equation}\label{eq:regmaxgap}
 d_K(x)-(x\cdot w-h_K(w))\ge(r+d_K(x))(1-u\cdot w)
 =\tfrac12(r+d_K(x))|u-w|^2\qquad(w\in\Sn).
\end{equation}
For $d_K(x)>-r$ this implies uniqueness. Maximizing the right hand
side of $(w-u)\cdot h-(r+d_K(x))|w-u|^2/2$ over all $w$ gives
\begin{equation}\label{eq:regupper}
 0\le d_K(x+h)-d_K(x)-u\cdot h\le \frac{|h|^2}{2(r+d_K(x))} .
\end{equation}
Thus $\mathcal{N}(x)=u$. Adding \eqref{eq:regmaxgap} at two points with
each other's maximizing directions gives the claimed Lipschitz bound.
In particular, for $|s|<r/2$,
\[
 d_K(p+s\nu(p))=s,\qquad \mathcal{N}(p+s\nu(p))=\nu(p)
\]
by the same inner ball inequality. The map $(p,s)\mapsto p+s\nu(p)$
parametrizes this collar bijectively with Lipschitz inverse
$x\mapsto(x-d_K(x)\mathcal{N}(x),d_K(x))$.
\end{proof}

\subsection{Pressure from one-sided variations}

The hull of a displaced boundary can change the first variation if
the old boundary has flat pieces. We therefore use concave speeds.
They give an enclosure to second order, sufficient even for the
perimeter variation. A convexity property of the approximating
curvature will then turn the one-sided inequality into an equation.

\proofstep{Coordinates and curvature.}
Write $\Sigma=\partial K$ and
$\ds$ for Euclidean surface area, normalized by the area formula
so that $\int_\Sigma\ds=P(K)$. Fix $p\in\Sigma$ and $u=\nu(p)$.
For $z\in u^\perp$ with $|z|<r/4$ put
\[
 U(z)=\min\{a:p+z-au\in K\},\qquad X(z)=p+z-U(z)u .
\]
The support plane and the inner ball give
$0\le U(z)\le r-\sqrt{r^2-|z|^2}\le |z|^2/r$.
Convexity of $K$ gives convexity of $U$. The point $p+z-ru$
is interior, so the graph covers all of $\Sigma\cap B_{r/4}(p)$.
The bound on $U$ gives $|X(z)-p|<r/2$, so
$|\nu(X(z))-u|<1/2$ by Lemma~\ref{lem:regroll}.
In particular $\nu(X(z))\cdot u\ge1/2$.
Implicit differentiation of $d_K(X(z))=0$ is legitimate by the
$C^1$ implicit function theorem, and gives
\begin{equation}\label{eq:regnormal}
 W=\nabla U=\frac{P_{u^\perp}\nu(X)}{\nu(X)\cdot u},\qquad
 \nu(X)=\frac{u+W}{\sqrt{1+|W|^2}} .
\end{equation}
Here $P_{u^\perp}$ is orthogonal projection. Hence $|W|\le\sqrt3$,
$W(0)=0$ and $\Lip X\le2$. The quotient in \eqref{eq:regnormal}
has Lipschitz constant at most $2+4$ as a function of the unit
normal on the indicated range. In particular $\Lip W\le18/r$
is a common bound for all charts.

The normal is tangentially differentiable at surface-almost every
$p$ by Rademacher's theorem in these charts. At such a point the
ambient field $\mathcal{N}=\nabla d_K$ is differentiable at $p$. Indeed,
$x=q+s\nu(q)$ has $|q-p|+|s|=O(|x-p|)$ by the collar inverse.
Projecting $x-p$ onto the tangent space at $p$ gives
$P_{u^\perp}(q-p)=P_{u^\perp}(x-p)+O(|x-p|^2)$.
Since $\mathcal{N}(x)=\nu(q)$, the tangential differential of $\nu$ composed
with this projection gives $D\mathcal{N}(p)$. Write $A_p=D_\Sigma\nu(p)$
on the tangent space and $H(p)=\tr A_p=\Div \mathcal{N}(p)$. The symmetry can be seen at each
such surface point without transferring an ambient null-set assertion
to the boundary. The circulation of $\mathcal{N}=\nabla d_K$ around the
parallelogram based at $p$ with sides $ha,hb$ vanishes. Substitute
$\mathcal{N}(p+v)=\mathcal{N}(p)+D\mathcal{N}(p)v+o(|v|)$ along the sides. The constant term
cancels, the remainder integrates to $o(h^2)$, and the linear term
gives $h^2(b\cdot D\mathcal{N}(p)a-a\cdot D\mathcal{N}(p)b)$. Divide by $h^2$ and take
the limit. Monotonicity of the gradient of the convex function $d_K$
gives $a\cdot D\mathcal{N}(p)a\ge0$. Its norm is at most $1/r$ by the boundary normal
estimate. In particular the collar map of Lemma~\ref{lem:regroll}
has volume element
\begin{equation}\label{eq:regtube}
 \det(I+sA_p)\,\ds(p)\dd s=(1+O(|s|))\,\ds(p)\dd s
 \qquad (|s|<r/2).
\end{equation}
Indeed its tangent columns are $(I+sA_p)$ applied to tangent
vectors and its last column is $\nu(p)$. Apply the Lipschitz area
formula in charts, using injectivity and partitioning the boundary
into disjoint measurable chart pieces. The estimate is uniform.

For $\sigma\ne0$ and an ambient orthonormal basis $(e_i)$ set
\[
 T_\sigma(x)=\sigma^{-2}\sum_{i=1}^n\big(d_K(x+\sigma e_i)+d_K(x-\sigma e_i)\big).
\]
We did not subtract $2d_K(x)$ in each summand. This makes $T_\sigma$
convex on the whole space and has no effect at boundary points.
At any such point the supporting plane gives $T_\sigma\ge0$ and
\eqref{eq:regupper} gives $T_\sigma\le n/r$. At points of differentiability
of $\mathcal{N}$, integrate its first-order expansion on the lines $p+\theta e_i$.
It gives $d_K(p\pm \sigma e_i)=\pm \sigma\nu(p)\cdot e_i+
(\sigma^2/2)e_i\cdot D\mathcal{N}(p)e_i+o(\sigma^2)$, so $T_\sigma\to H$ surface-almost
everywhere.

\begin{lemma}[Variation of a displaced hull]\label{lem:reghull}
Let the normal speed $\psi$ be finite, continuous and concave on $\R^n$. Set
\[
 K_t=\conv\{p+t\psi(p)\nu(p):p\in\Sigma\},\qquad t>0 .
\]
For small positive $t$ this is a body. For every locally Lipschitz
weight $f$ we have
\begin{align}
 \lim_{t\downarrow0}\frac{\int_{K_t}f-\int_K f}{t}
 &=\int_\Sigma f\psi\,\ds,\label{eq:regweight}\\
 \lim_{t\downarrow0}\frac{P(K_t)-P(K)}{t}
 &=\int_\Sigma H\psi\,\ds .\label{eq:regper}
\end{align}
\end{lemma}
\begin{proof}
\proofstep{Enclosure.}
On the closed unit neighbourhood of $K$ let $M\ge1$ bound $|\psi|$
and $L\ge1$ bound $\Lip\psi$. Choose $t$ so that $Mt<\min(r/4,1/4)$.
The hull is compact. Its support in every unit direction $w$ is
at least $h_K(w)-Mt$, by taking a contact with normal $w$.
Every generator lies within $Mt$ of $K$, hence
\begin{equation}\label{eq:regcoarse}
 \{d_K\le-Mt\}\subset K_t\subset\{d_K\le Mt\}.
\end{equation}
The left set contains a ball of radius $r-Mt$. For $x$ in the unit
neighbourhood the more precise inclusions, with $A_{\rm hull}=LM$, are
\begin{equation}\label{eq:regfine}
 d_K(x)-t\psi(x)\le-A_{\rm hull}t^2\ \Longrightarrow\ x\in K_t
 \ \Longrightarrow\ d_K(x)-t\psi(x)\le A_{\rm hull}t^2 .
\end{equation}
For the right implication, the generator at $p$ has signed support
$t\psi(p)$ and is at distance at most $Mt$ from $p$. Use convexity of
$d_K-t\psi$ to pass to the hull. For the left implication it remains
by \eqref{eq:regcoarse} to consider $|d_K(x)|\le Mt$.
Write $x=p+s\nu(p)$, where $s=d_K(x)$. Then
$s\le t\psi(p)+tL|s|-A_{\rm hull}t^2\le t\psi(p)$. The point lies on the
segment from $p-Mt\nu(p)$ to the generator at $p$.

Along the normal line at $p$ the outer endpoint of $K_t$ in this
collar thus has coordinate $s_t(p)$ with
\[
 t\psi(p)\le s_t(p)\le t\psi(p)+2A_{\rm hull}t^2 .
\]
The lower bound is the generator itself and the upper bound follows
from \eqref{eq:regfine} and $|s_t|\le Mt$. This function is measurable,
for the intersections with each fixed level of the normal lines are
closed and the fibres are intervals containing $-Mt$.
Using \eqref{eq:regtube} and signed integrals when $s_t<0$ gives
\[
 \int_{K_t} f-\int_K f
 =\int_\Sigma\int_0^{s_t(p)}
 f(p+s\nu(p))\det(I+sA_p)\dd s\,\ds(p).
\]
The error in replacing the inner integral by $t\psi(p)f(p)$ is
$O(t^2)$ uniformly, proving \eqref{eq:regweight}.

\proofstep{Normal tilt.}
We need an estimate at every support of the new body, including
multiple supports. Take $x\in\partial K_t$ with unit support normal
$w$, and write $u=\mathcal{N}(x)$. If $u\ne w$, set $y=x+\rho(w-u)$ with
$0<\rho\le\min(r,1)/4$ fixed. Since $w\cdot(y-x)=\rho|w-u|^2/2>0$,
$y\notin K_t$. By \eqref{eq:regupper}, using $d_K(x)>-r/2$,
\[
 d_K(y)\le d_K(x)-\tfrac{\rho}{2}|w-u|^2+
                 \tfrac{\rho^2}{r}|w-u|^2
 \le d_K(x)-\tfrac{\rho}{4}|w-u|^2 .
\]
Both points are in the unit neighbourhood. Apply the lower barrier
of \eqref{eq:regfine} by contraposition at $y$ and its upper barrier
at $x$. This yields
\[
 (\rho/4)|w-u|^2\le 2A_{\rm hull}t^2+tL\rho|w-u|.
\]
Absorbing the linear term gives $|w-\mathcal{N}(x)|\le C t$, uniformly
over all boundary supports.

\proofstep{One field for the two fluxes.}
Multiply $\mathcal{N}$ by a Lipschitz cutoff supported in $|d_K|<r/2$, equal to
one on $|d_K|\le r/3$, and extend by zero. Smooth by a fixed smooth
unit mollifier of radius $h$ and denote the result by $\mathcal{N}_h$.
On $|d_K|\le r/4$, $|\mathcal{N}_h-\mathcal{N}|\le C h$, $|D\mathcal{N}_h|\le C$ and
$|D^2\mathcal{N}_h|\le C/h$. The derivative bounds follow by placing one
derivative on the Lipschitz field and at most one on the kernel.
On this band $|\mathcal{N}_h|\ge1/2$ for small $h$. Normalize to $\mathcal{N}_h/|\mathcal{N}_h|$
and multiply by a smooth spatial cutoff supported in the band and
equal to one near $\Sigma$. This gives a smooth compactly supported
field $Z_h$ of norm at most one which is unit on both boundaries
for sufficiently small $t,h$. On a fixed smaller band,
\[
 |Z_h-\mathcal{N}|\le C h,\qquad |\Div Z_h|\le C,\qquad
 |\nabla\Div Z_h|\le C/h .
\]
For surface-almost every $p$, $D\mathcal{N}_h(p)\to D\mathcal{N}(p)$. To see this, put
the derivative on the kernel and insert
$\mathcal{N}(p+\zeta)=\mathcal{N}(p)+D\mathcal{N}(p)\zeta+o(|\zeta|)$. The constant integrates
to zero, the linear part gives $D\mathcal{N}(p)$, and the remainder costs
$o(h)O(1/h)$. Normalization does not change the limiting derivative,
since $D\mathcal{N}(p)$ has image perpendicular to $\nu(p)$. Thus
$\Div Z_h(p)\to H(p)$.

For $D=K_t$ or $K$ set $I_h(D)=\int_D\Div Z_h$. The interior of
each body is a Lipschitz domain. Gauss--Green and
$1-w\cdot Z_h=|w-Z_h|^2/2$ on that boundary give
\[
 0\le P(D)-I_h(D)\le C(t+h)^2P(D).
\]
This is a relative error. To control it without assuming perimeter
convergence, put $\varepsilon_{t,h}=C(t+h)^2$ and $\Delta I=I_h(K_t)-I_h(K)$.
The preceding inequalities yield
\[
 \Delta I-\varepsilon_{t,h} P(K)\le P(K_t)-P(K)
 \le\frac{\Delta I+\varepsilon_{t,h} P(K)}{1-\varepsilon_{t,h}}.
\]
The collar integration above, now with $f=\Div Z_h$, gives
$\Delta I/t=\int_\Sigma\psi\Div Z_h\,\ds+O(t+t/h)$.
Take $h=t^{3/4}$ so $t/h\to0$ and $\varepsilon_{t,h}/t\to0$. Dominated
convergence on $\Sigma$ and the squeeze imply \eqref{eq:regper}.
\end{proof}

\proofstep{The Euler inequality.}
If $\int_\Sigma\psi\,\ds=0$, \eqref{eq:regweight} with $f=1$
gives $|K_t|=v+o(t)$. Consequently $(v/|K_t|)^{1/n}=1+o(t)$.
Dilation by this factor changes the perimeter by $o(t)$ by
\eqref{eq:regper}. The potential changes by $o(t)$ as well, by the
change of variables and the uniform Lipschitz bound on a common
larger ball. This restores the exact volume while retaining
convexity. Minimality, \eqref{eq:regweight} for $f=g$ and
\eqref{eq:regper} now give $\int_\Sigma(H+g)\psi\,\ds\ge0$.
Given any continuous concave $\phi$ on $\R^n$, subtract its boundary
average to obtain such a $\psi$. With
$\lambda=P(K)^{-1}\int_\Sigma(H+g)\,\ds$ we have proved
\begin{equation}\label{eq:regineq}
 \int_\Sigma(H+g-\lambda)\phi\,\ds\ge0 .
\end{equation}
Here the multiplier is independent of the test.

\begin{proposition}[Pressure in tangent coordinates]\label{prop:regpressure}
On $\Sigma$, $H+g=\lambda$ surface-almost everywhere.
In each chart \eqref{eq:regnormal}, with
$A_0(\xi)=\xi/\sqrt{1+|\xi|^2}$,
\begin{equation}\label{eq:reggraph}
 \Div(A_0(\nabla U))+g(X)=\lambda
 \quad\text{almost everywhere in }B_{r/4}\subset u^\perp .
\end{equation}
\end{proposition}
\begin{proof}
Use $\phi=\lambda-g-T_\sigma$ in \eqref{eq:regineq}. It is concave on
the whole ambient space. The bounds on $T_\sigma$ permit passage to the
limit and give $-\int_\Sigma(H+g-\lambda)^2\,\ds\ge0$.

At each point of differentiability of $\mathcal{N}$ on the surface, the
tangent projection of $\mathcal{N}(X)$ onto $u^\perp$ is $A_0(W)$.
For an orthonormal basis $e_i$ of $u^\perp$, write
$W_i=W\cdot e_i$. The trace of its derivative in chart coordinates is
\[
 \sum_i e_i\cdot D\mathcal{N}(X)(e_i-W_i u)
 =\Div \mathcal{N}(X)-(u+W)\cdot D\mathcal{N}(X)u
 =H(X),
\]
since $u+W$ is parallel to $\mathcal{N}(X)$. Orthogonal projection carries
surface-null exceptional sets to null sets on the tangent plane.
This proves \eqref{eq:reggraph}.
\end{proof}

\subsection{A uniform quadratic support inequality}

In this and the next subsection we use
$d=n-1$ for the dimension of a tangent chart. The aim is
a lower bound for $U$ quadratic in the distance from the origin.
Convexity gives a sign for every second difference of $U$.
We will control its average by its value at the origin, uniformly
in the step. This makes it possible to transfer a strict inequality
at a fixed distance to a quadratic inequality at every small distance.

\begin{lemma}[A differential inequality for second differences]\label{lem:regdiff}
For a tangent step $\zeta$ write $\Delta_\zeta f(z)=f(z+\zeta)+f(z-\zeta)-2f(z)$ and set
\[
 V_\zeta=\Delta_\zeta U,\qquad F_\zeta=\Delta_\zeta(A_0\circ W),\qquad A=DA_0(W).
\]
For $0<\varrho\le r/16$ and $|\zeta|<\varrho/4$ the following inequalities hold
on $B_\varrho$ almost everywhere with constants $L,C_{\rm flux},M\ge0$ independent
of $\varrho,\zeta$ and the chart.
\begin{align}
 V_\zeta&\ge0,\quad \Div F_\zeta\le LV_\zeta,\quad |F_\zeta-A\nabla V_\zeta|\le C_{\rm flux}V_\zeta,\label{eq:regdiff}\\
 \tfrac18 I&\preceq A\preceq I,\quad
 \|DA\|\le M,\quad \|A(z)-I\|\le M|z| .\label{eq:regell}
\end{align}
\end{lemma}
\begin{proof}
All three points lie in the chart. Convexity gives $V_\zeta\ge0$.
At the common full-measure set where the three pressure equations
hold, $\Div F_\zeta=-\Delta_\zeta(g\circ X)$. The midpoint of $X(z+\zeta)$ and
$X(z-\zeta)$ is $X(z)-V_\zeta(z)u/2$, a point of $K$. If $L$ is a Lipschitz
bound for $g$ on $K$, then
\[
 g(X(z+\zeta))+g(X(z-\zeta))
 \ge2g(X(z)-V_\zeta(z)u/2)\ge2g(X(z))-LV_\zeta(z).
\]

For the error in the flux put $L_1=18/r$ and subtract the tangent
plane, writing $f(y)=U(y)-U(z)-W(z)\cdot(y-z)\ge0$.
For $y=z\pm \zeta$ the step $h=-\nabla f(y)/L_1$ has length at most
$|\zeta|$, so the whole segment from $y$ to $y+h$ lies in the chart.
Integrating the Lipschitz estimate on $\nabla f$ along that segment
gives
\[
 0\le f(y+h)\le f(y)+\nabla f(y)\cdot h+L_1|h|^2/2
 =f(y)-|\nabla f(y)|^2/(2L_1).
\]
Summing the two estimates bounds
$\sum_{\pm}|W(z\pm \zeta)-W(z)|^2$ by $2L_1V_\zeta(z)$.
Expansion of $A_0$ at $W(z)$ to first order now gives
\eqref{eq:regdiff}, with $C_{\rm flux}=L_1\sup_{|\xi|\le\sqrt3}\|D^2 A_0(\xi)\|$.
Finally
\[
 DA_0(\xi)=\frac{1}{\sqrt{1+|\xi|^2}}
 \left(I-\frac{\xi\otimes\xi}{1+|\xi|^2}\right).
\]
Its eigenvalues lie between $(1+|\xi|^2)^{-3/2}$ and $1$. Use
\eqref{eq:regnormal} and $W(0)=0$ to obtain \eqref{eq:regell},
with $M=L_1\sup_{|\xi|\le\sqrt3}\|D^2 A_0(\xi)\|$.
The factor $1/2$ in each Taylor remainder cancels the factor
$2$ in the increment bound. We may enlarge the error constant to
$C_{\rm flux}=4M$ in all subsequent estimates.
\end{proof}

\begin{lemma}[Mean estimate uniform in the step]\label{lem:regmean}
Fix $\varrho>0$ with $\varrho\le\min(1,r/16)$ and
$\varrho(2dM+C_{\rm flux}+L)\le1/16$. Then for every chart and $|\zeta|<\varrho/4$,
\begin{equation}\label{eq:regmean}
 \int_{B_\varrho}\Delta_\zeta U(z)\dd z
 \le C_{\rm mean}|B_{\varrho/2}|\Delta_\zeta U(0),
\end{equation}
where $C_{\rm mean}$ is independent of the chart and $\zeta$.
\end{lemma}
\begin{proof}
For $0<\varepsilon<\varrho$ use the radial weights
\[
 q(t)=\frac{(\varrho-t)_+}{\max(t,\varepsilon)^d},\qquad
 \phi(t)=\int_t^\varrho s q(s)\dd s,\qquad
 Z_\varepsilon(z)=\phi(|z|)F_\zeta(z)+V_\zeta(z)q(|z|)A(z)z .
\]
The power $d$ cancels the leading dimensional part of
$\Div(qz)$, and $\phi'(t)=-tq(t)$ cancels the term involving
$\nabla V_\zeta$ up to the error in \eqref{eq:regdiff}. More precisely, put
$t=|z|$ and $e=z\cdot A(z)z/t^2$ for $t>0$. Off the two exceptional
radii $0,\varepsilon$ and at differentiability points in $B_\varrho$,
\begin{align*}
 \Div Z_\varepsilon&=\phi\Div F_\zeta-qz\cdot(F_\zeta-A\nabla V_\zeta)
      +V_\zeta\{q\Div(Az)+tq'e\}\\
 &\le \big[L\phi+C_{\rm flux}tq+d(1+Mt)q+tq'e\big]V_\zeta .
\end{align*}
Here $\Div(Az)=\tr A+\sum_i e_i\cdot(\partial_i A)z\le d+dMt$,
and $e\ge\max(1/8,1-Mt)$ by \eqref{eq:regell}.

For $\varepsilon<t<\varrho$ we have
\[
 S=-tq'-dq=t^{1-d}\ge1,\qquad
 \phi(t)\le tq(t)=(\varrho-t)S\le \varrho S.
\]
In fact $s q(s)=(\varrho-s)s^{1-d}$ is decreasing on $[t,\varrho]$ and
$\varrho-t\le1$. Substitute $tq'=-S-dq$ and use the two lower bounds
for $e$ separately. The last two terms in the square brackets are
bounded above by $2dMtq-S/8$. Hence
\[
 \Div Z_\varepsilon\le[(L+C_{\rm flux}+2dM)tq-S/8]V_\zeta\le -SV_\zeta/16\le -V_\zeta/16 .
\]
For $0<t<\varepsilon$, $q'\le0$ and $q,\phi\le\varepsilon^{-d}$.
Consequently, with $C_1=16(L+C_{\rm flux}+d(1+M))+1$,
\begin{equation}\label{eq:regbarrier}
 16\Div Z_\varepsilon+V_\zeta\le C_1\varepsilon^{-d}\ind_{B_\varepsilon}V_\zeta
 \quad\text{almost everywhere in }B_\varrho .
\end{equation}
Both weights vanish at $\varrho$. For fixed $\varepsilon$ the zero
extension of $Z_\varepsilon$ is Lipschitz and compactly supported, so its
divergence has zero integral. Integrating \eqref{eq:regbarrier}
on $B_\varrho$ and using continuity of $V_\zeta$ at zero gives
$\int_{B_\varrho}V_\zeta\le C_1|B_1|V_\zeta(0)$ as $\varepsilon\downarrow0$.
Take $C_{\rm mean}=C_1(2/\varrho)^d$.
\end{proof}

\begin{proposition}[Uniform separation from the tangent plane]\label{prop:regsupport}
There exists $c_*>0$ depending on $K$ and $g$ such that
\begin{equation}\label{eq:regsupport}
 \nu(p)\cdot(p-y)\ge c_*|p-y|^2
 \qquad(p\in\partial K,\ y\in K).
\end{equation}
\end{proposition}
\begin{proof}
\proofstep{Excluding a flat contact.}
If a supporting face contains a segment of positive length, intersect
the face with the line through that segment and choose an endpoint
$q$ of the resulting maximal segment. Choose a vector $\zeta$ along the
line, pointing towards $q$, with $0<|\zeta|<\varrho/4$ so small that $q-2\zeta$
is still on the segment. In the chart at $p=q-\zeta$, the height vanishes
at $-\zeta,0,\zeta$, since the segment lies in the tangent plane. Thus
$\Delta_\zeta U(0)=0$. By \eqref{eq:regmean}, continuity and nonnegativity,
$\Delta_\zeta U$ vanishes on $B_\varrho$. Evaluating at $\zeta$ gives $U(2\zeta)=0$,
putting $q+\zeta$ on the face, a contradiction. By compactness and
continuity of $\nu$, for each fixed distance $\ell>0$ there is
$\gamma_\ell>0$ with
\[
 \nu(p)\cdot(p-y)\ge\gamma_\ell\quad
 (p\in\Sigma,\ y\in K,\ |p-y|\ge\ell).
\]
If the pair set is empty any positive bound will do.

\proofstep{Doubling the step.}
Given $0<|\zeta|\le \varrho/8$, choose the least $j\ge0$ with
$|2^j\zeta|\ge \varrho/16$. Then $h=2^j\zeta$ satisfies $|h|\le \varrho/8$. For
$z\in B_{\varrho/2}$ each of $X(z+h),X(z-h)$ has distance at least
$\varrho/16$ from $X(z)$. Adding the two supporting inequalities at $X(z)$
yields
\[
 2\gamma_{\varrho/16}\le (\nu(X(z))\cdot u)\Delta_h U(z)
 \le \Delta_h U(z).
\]
For any step $a$ the identity
\[
 \Delta_{2a}U(z)=\Delta_aU(z+a)+2\Delta_aU(z)+\Delta_aU(z-a)
\]
expresses the larger difference as a positive sum. Iterating gives
a sum of translates of $\Delta_\zeta U$ with total coefficient $4^j$,
all translations of length at most $(2^j-1)|\zeta|<\varrho/4$. Each translated
ball lies in $B_\varrho$. Thus
\[
 2\gamma_{\varrho/16}|B_{\varrho/2}|
 \le\int_{B_{\varrho/2}}\Delta_hU
 \le4^j\int_{B_\varrho}\Delta_\zeta U
 \le4^j C_{\rm mean} |B_{\varrho/2}|\Delta_\zeta U(0).
\]
As $4^{-j}=|\zeta|^2/|h|^2\ge64|\zeta|^2/\varrho^2$, this gives
$\Delta_\zeta U(0)\ge k|\zeta|^2$ with $k=128\gamma_{\varrho/16}/(C_{\rm mean}\varrho^2)$,
also true for $\zeta=0$.

\proofstep{Changing the centre of the chart.}
For $p\in\Sigma$, $y\in K$ let $\gamma=\nu(p)\cdot(p-y)$
and $m=(p+y)/2$. Suppose $|p-y|\le \varrho/4$. Choose a unit maximizer
$w$ for $d_K(m)$ and take $q=m-d_K(m)w$, the corresponding contact.
Resolving the endpoints into tangential and normal components gives
\[
 p=q+\zeta-sw,\qquad y=q-\zeta-tw,\qquad \zeta\perp w,\qquad s,t\ge0.
\]
Evaluating the signed support of $m$ at $\nu(p)$ gives
$s+t=-2d_K(m)\le\gamma$. Since $|\zeta|\le|p-y|/2\le \varrho/8$, in the
chart at $q$ the bounds $U(\zeta)\le s$, $U(-\zeta)\le t$ give
$k|\zeta|^2\le\gamma$. With $D_K=\diam K$ we obtain
\[
 |p-y|^2=4|\zeta|^2+(s-t)^2\le(4/k+D_K)\gamma .
\]
For longer chords, $|p-y|^2\le D_K^2\gamma/\gamma_{\varrho/4}$.
The reciprocal of the larger coefficient works in
\eqref{eq:regsupport}.
\end{proof}

\subsection{Classical regularity on the original body}

We give the interior argument for the regularity of \eqref{eq:reggraph}.
It is useful to separate two points. A frozen equation controls a
\emph{mean} of the gradient with quadratic accuracy even though the
gradient is initially only Lipschitz. To turn this into a derivative
estimate we need the same frozen matrix at several nearby centres.
Once differentiability is available we can subtract a linear term
before smoothing, and the improved error can be used repeatedly.

\proofstep{The normalized equation.}
Identify $u^\perp$ isometrically with $\R^d$ and write $D=B_{r/4}$.
For matrices use $A:B=\tr(A^T B)$. With $W=\nabla U$, write $f$ for the right-hand side of the normalized equation
\begin{equation}\label{eq:regpde}
 \mathcal A(z):DW(z)=f(z),\qquad
 \mathcal A=I-\frac{W\otimes W}{1+|W|^2},\qquad
 f=\sqrt{1+|W|^2}\,(\lambda-g(X)).
\end{equation}
This follows from the formula for $DA_0$. Both coefficients
$\mathcal A,f$ are Lipschitz, $\frac14I\preceq\mathcal A\preceq I$,
and $DW$ is symmetric almost everywhere. For the last assertion
the weak second derivatives of $U$ commute, and its Lipschitz
gradient has weak derivatives equal to the pointwise ones almost
everywhere. At every point $z$ in a single full-measure set,
for \emph{every} $x\in D$,
\begin{equation}\label{eq:regfreeze}
 |\mathcal A(x):DW(z)-f(x)|\le C_{\rm fr}|z-x| .
\end{equation}
Indeed subtract the equation at $z$ and bound the two differences by
$\Lip f$ and $d\Lip\mathcal A\Lip W$ times $|z-x|$. These bounds
are uniform in the tangent chart.

\begin{lemma}[Radial average in a fixed frame]\label{lem:regfrozen}
Choose a smooth, nonnegative radial function $\rho$ compactly
supported in $B_1\subset\R^d$ and of integral one. Let $\mathbf{L}$ be symmetric,
$\frac12 I\preceq \mathbf{L}\preceq I$, and write
\[
 \mathcal M_{a,\mathbf{L}}\mathbf{v}(y)=\int\rho(z)\mathbf{v}(y+a\mathbf{L}z)\dd z .
\]
If $\mathbf{v}$ is Lipschitz near $\overline B_a(y)$, $D\mathbf{v}$ is symmetric
almost everywhere there and $|\mathbf{L}^2:D\mathbf{v}-c|\le E$ almost everywhere
on the ball for a constant $c$, then
\begin{equation}\label{eq:regfrozencost}
 |\mathcal M_{a,\mathbf{L}}\mathbf{v}(y)-\mathbf{v}(y)|\le 2aE .
\end{equation}
\end{lemma}
\begin{proof}
Set $\widetilde{\mathbf{v}}(\zeta)=\mathbf{L} \mathbf{v}(y+\mathbf{L}\zeta)$. Since $\mathbf{L}$ is invertible,
$D\widetilde{\mathbf{v}}=\mathbf{L}\,D\mathbf{v}(y+\mathbf{L}\zeta)\mathbf{L}$ is symmetric and $|\Div \widetilde{\mathbf{v}}-c|\le E$
almost everywhere in $B_a$. Let $m(s)=\int\rho(z)\widetilde{\mathbf{v}}(sz)\dd z$.
For each $s\in(0,a)$ differentiability of $\widetilde{\mathbf{v}}$ holds at $sz$
for almost every $z$, and the difference quotients in $s$ are
bounded by $\Lip \widetilde{\mathbf{v}}\,|z|$. Thus
\[
 m'_i(s)=\sum_j\int \rho(z)z_j\,\partial_j \widetilde{\mathbf{v}}_i(sz)\dd z
        =\int\rho(z)z_i\,\Div \widetilde{\mathbf{v}}(sz)\dd z .
\]
For the second equality, replace $\partial_j \widetilde{\mathbf{v}}_i$ by
$\partial_i \widetilde{\mathbf{v}}_j$ and integrate by parts in $z_i$. The result is
\[
 -s^{-1}\sum_j\int \widetilde{\mathbf{v}}_j(sz)
   \big(\delta_{ij}\rho(z)+z_j\partial_i\rho(z)\big)\dd z .
\]
Radial symmetry gives $z_j\partial_i\rho=z_i\partial_j\rho$.
Integrating back in $z_j$ gives the stated identity. Both integrations
by parts are valid for Lipschitz functions with compactly supported
smooth tests. Since $\int z\rho(z)\dd z=0$ we may subtract $c$
from the divergence, hence $|m'(s)|\le E$. The Lipschitz function
$m$ therefore satisfies $|m(a)-m(0)|\le aE$. Apply $\mathbf{L}^{-1}$.
\end{proof}

Let $\mathbf{L}_x=\mathcal A(x)^{1/2}$ be the positive symmetric square
root. By \eqref{eq:regfreeze} and Lemma~\ref{lem:regfrozen}, for any
$x,y\in D$ and $\overline B_a(y)\subset D$,
\begin{equation}\label{eq:regtwocentre}
 |\mathcal M_{a,\mathbf{L}_x} W(y)-W(y)|\le 2C_{\rm fr}a(|y-x|+a).
\end{equation}
This is the only information about the differential equation needed
for the first regularity gain.

\proofstep{Taylor estimate after averaging.}
For a field $\mathbf{v}$ of Lipschitz constant $J$ on $B_{2a}(x)$,
keep the frame $\mathbf{L}$ fixed and put $M(y)=\mathcal M_{a,\mathbf{L}}\mathbf{v}(y)$.
Then on $B_a(x)$
\begin{equation}\label{eq:regtaylor}
 \|D^2 M\|\le C_\rho J/a,\qquad
 |M(x+w)-M(x)-DM(x)w|\le C_\rho J|w|^2/a\quad(|w|<a).
\end{equation}
In fact the convolution kernel has density
$a^{-d}(\det \mathbf{L})^{-1}\rho(\mathbf{L}^{-1}\zeta/a)$. Its first derivative
has $L^1$ norm at most $2\|\nabla\rho\|_1/a$. Put one derivative
on the field and the other on this kernel and integrate the bound
on the resulting Hessian along the segment. All kernels involved
are supported inside the domain of the field, so no boundary
derivative appears. One may take $C_\rho=2\|\nabla\rho\|_1$.
By cancellation of first moments these same estimates apply if $J$
bounds the Lipschitz constant after subtracting any affine map,
since averaging fixes every affine map.

In particular, on any smaller concentric ball, take $a=t^2$ and
$|w|\le t^3$ for $t>0$ sufficiently small. The two errors from
\eqref{eq:regtwocentre} at $x,x+w$ are each $O(t^4)$, and the
Taylor error in \eqref{eq:regtaylor} with $J=\Lip W$ is
$O(t^6/t^2)=O(t^4)$. Thus at each $x$ there is a linear map
$P_{x,t^3}=D(\mathcal M_{t^2,\mathbf{L}_x}W)(x)$ satisfying
\begin{equation}\label{eq:regfirstfit}
 \sup_{|w|\le t^3}|W(x+w)-W(x)-P_{x,t^3}w|\le C t^4 .
\end{equation}
In taking this derivative we hold $\mathbf{L}_x$ fixed.

\begin{lemma}[Comparison of affine approximations]\label{lem:regfit}
Suppose that on each compactly contained ball the field $\mathbf{v}$
admits, at every centre $x$ and all sufficiently small radii $s$,
linear maps $P_{x,s}$ with
\[
 \sup_{|w|\le s}|\mathbf{v}(x+w)-\mathbf{v}(x)-P_{x,s}w|\le C_{\rm fit}s^{1+\theta}
\]
with $C_{\rm fit}$ and the range of small radii uniform on the ball.
We use the exponents $\theta=1/6$ and $\theta=(k+1)/(k+3)$,
$k=0,1,\ldots$. For $\theta=1/6$ we need only that $\mathbf{v}$ is $C^1$.
For the other exponents we use also local $\theta$-H\"older
continuity of $D\mathbf{v}$. Both conclusions follow from these fits.
\end{lemma}
\begin{proof}
Evaluate both approximations at $x+(s/2)e$ for unit $e$. Subtraction
and division by $s/2$ give
$\|P_{x,s}-P_{x,s/2}\|\le4C_{\rm fit}s^\theta$. Thus the sequence at radii
$2^{-j}s$ converges to a linear map $P_x$, with distance to its
first term at most $4C_{\rm fit}s^\theta/(1-2^{-\theta})$. For small $w\ne0$
take a dyadic radius between $|w|$ and $2|w|$ and substitute $P_x$
in the corresponding fit. The resulting error is $O(C_{\rm fit}|w|^{1+\theta})$,
which proves differentiability and independence of the initial
radius. For distinct nearby centres $x,y$ take $s=2|x-y|$.
The points $y,y+(s/2)e$ lie in both closed balls of radius $s$. Comparing the increments
between them using the two fits gives
$\|(P_{x,s}-P_{y,s})e\|\le8C_{\rm fit}s^\theta$.
The estimates just proved transfer this to $D\mathbf{v}(x)-D\mathbf{v}(y)$.
\end{proof}

\begin{proposition}[All interior exponents below one]\label{prop:regholder}
The field $W$ is $C^{1,\beta}_{\rm loc}$ for every $0<\beta<1$.
The argument uses only local Lipschitz bounds and
\eqref{eq:regtwocentre} on interior balls with uniformly controlled
frames and constants there.
\end{proposition}
\begin{proof}
Taking $s=t^3$ in \eqref{eq:regfirstfit} gives the lemma with
$\theta=1/3$. We now induct on integers $k\ge1$. The inductive
bound on each smaller ball is
\begin{equation}\label{eq:regmod}
 \|DW(y)-DW(x)\|\le C_k t^k
 \qquad (|y-x|\le t^{k+2},\ 0<t<t_k).
\end{equation}
The case $k=1$ was just proved. Use \eqref{eq:regmod} on a slightly
larger interior ball, and take $a=t^{k+2}$. For $z\in B_{2a}(x)$
we may apply the bound at parameter $2t$ for all sufficiently small
$t$. The residual $z\mapsto W(z)-DW(x)z$ has Lipschitz constant
$J\le 2^k C_k t^k$ on this convex ball. On $|w|\le at$, the
errors in \eqref{eq:regtwocentre} are $O(a^2)$, while the Taylor
remainder after subtracting the linear map is at most
\[
 C_\rho\,2^k C_k\,t^k(at)^2/a
   =C_\rho\,2^k C_k\,a^2 .
\]
We therefore have a fit with radius $s=at=t^{k+3}$ and error
$O_k(a^2)=O_k(s^{1+(k+1)/(k+3)})$. Lemma~\ref{lem:regfit} gives
\eqref{eq:regmod} with $k+1$ since $a^2/(at)=t^{k+1}$.
All choices of intermediate balls can be made for any fixed finite
number of steps. As $k/(k+2)\uparrow1$, we get the claimed exponents.
\end{proof}

\proofstep{Pointwise equation and curvature.}
Thus $U\in C^{2,\beta}_{\rm loc}(D)$ for each $0<\beta<1$.
The continuous residual in \eqref{eq:reggraph} vanishes almost
everywhere and hence everywhere. In a graph centred at $p$, apply
\eqref{eq:regsupport} to $X(z)$ to obtain
\[
 U(z)\ge c_*(|z|^2+U(z)^2).
\]
Since $U(0)=0$ and $W(0)=0$, Taylor expansion gives
$D^2U(0)\succeq2c_*I$. At the centre the tangential derivative
of the outer normal equals $D^2U(0)$ by \eqref{eq:regnormal}.
The centre was arbitrary, so every principal curvature is at least
$2c_*$. For later use, the local defining function on $B_{r/4}(p)$
can be taken to be
\[
 \varphi(y)=u\cdot(y-p)+U(P_{u^\perp}(y-p)).
\]
It has derivative one along $u$, and $K$ is given locally by
$\varphi\le0$ because the fibre below the graph extends down to
depth $r$. Its normalized gradient equals the outer normal on the
surface. The divergence of this unit extension is the tangential
trace on the surface, since the normal component of its derivative
in the normal direction vanishes.

\proofstep{A further derivative for a smoother equation.}
We supply the bootstrap to all orders. The obstacle in directly
differentiating \eqref{eq:regpde} is that $DW$ need not yet be
differentiable. A difference quotient allows us to apply the radial
mean argument with a controlled error in place of this derivative.

\begin{lemma}[Gaining one derivative]\label{lem:reggain}
On an open ball suppose $\mathbf{v}$ is a vector field with $D\mathbf{v}$ symmetric,
$\mathcal C$ is a symmetric matrix field with
$\frac14 I\preceq\mathcal C\preceq I$, and
$\mathcal C:D\mathbf{v}=F_0$. If $\mathbf{v},\mathcal C,F_0$ are all
$C^{1,7/8}_{\rm loc}$, then $\mathbf{v}$ is $C^2$.
\end{lemma}
\begin{proof}
Work on a fixed smaller ball and use bounds on a slightly larger
one. For a unit vector $e$, $0<t<1$ and $h=t^8$ write
$\delta_h G(z)=(G(z+he)-G(z))/h$ and $\mathbf{v}_h=\delta_h \mathbf{v}$.
The choice of $h$ makes the two estimates
\begin{equation}\label{eq:regdq}
 |\mathbf{v}_h(z)-D\mathbf{v}(z)e|\le Ct^7,\qquad
 \|D\mathbf{v}_h(z)\|\le Ct^{-1}
\end{equation}
simultaneous. The first follows by integrating the variation of
$D\mathbf{v}$ over a segment of length $h$. The second follows by dividing that
variation by $h$. Also $D\mathbf{v}_h$ is symmetric. Fix $x$ and assume
$|z-x|\le2t^4$, so $|z+he-x|\le3t^4$. Take $t$ small enough for
all these points to remain inside the larger ball. The exact equation is
\begin{align*}
 \mathcal C(x):D\mathbf{v}_h(z)
 &=\delta_h F_0(z)-\delta_h\mathcal C(z):D\mathbf{v}(z+he)\\
 &\quad+(\mathcal C(x)-\mathcal C(z)):D\mathbf{v}_h(z).
\end{align*}
It differs from the constant
$c_x=DF_0(x)e-(D\mathcal C(x)e):D\mathbf{v}(x)$ by at most $Ct^3$.
Indeed the first two terms have error $O(t^7+(3t^4)^{7/8})$
by the difference quotient estimate applied to $F_0,\mathcal C$
and the H\"older bound on $D\mathbf{v}$. The last term costs
$O(t^4t^{-1})$ by \eqref{eq:regdq}.

Take $\mathbf{L}=\mathcal C(x)^{1/2}$. For all $|y-x|\le t^6$,
$B_{t^4}(y)\subset B_{2t^4}(x)$. Thus
Lemma~\ref{lem:regfrozen} at scale $a=t^4$ gives
\[
 |\mathcal M_{t^4,\mathbf{L}} \mathbf{v}_h(y)-D\mathbf{v}(y)e|
 \le 2t^4(Ct^3)+Ct^7 .
\]
Using the very same frame at $x$ and $x+w$, $|w|\le t^6$, the
Taylor error of the average in \eqref{eq:regtaylor} is at most
$Ct^{-1}t^{12}/t^4=Ct^7$. Hence $D\mathbf{v}(\cdot)e$ admits fits of
radius $s=t^6$ and error $O(s^{7/6})$. Apply
Lemma~\ref{lem:regfit} to each coordinate direction to conclude
that $D\mathbf{v}$ is $C^1$.
\end{proof}

\begin{proposition}[Smooth potentials]\label{prop:regsmooth}
If $g$ is smooth on $\R^n$, then $\Sigma$ is smooth.
\end{proposition}
\begin{proof}
Suppose $W\in C^m_{\rm loc}$ for an integer $m\ge1$. This is
known for $m=1$. By \eqref{eq:regpde}, $\mathcal A,f$ are also
$C^m_{\rm loc}$, since $U$ is $C^{m+1}_{\rm loc}$. For any
multi-index $\alpha$ of length $m-1$ set $\mathbf{v}=\partial^\alpha W$.
Commutation of derivatives gives $D\mathbf{v}$ symmetric since $W=\nabla U$.
The differentiated equation is
\[
 \mathcal A:D\mathbf{v}=F_\alpha,\qquad
 F_\alpha=\partial^\alpha f-
 \sum_{0<\gamma\le\alpha}\binom{\alpha}{\gamma}
 (\partial^\gamma\mathcal A):D\partial^{\alpha-\gamma}W .
\]
Every derivative on the right has order at most $m-1$ in
$f,\mathcal A,W$, so $F_\alpha$ is $C^1_{\rm loc}$. Freeze this
equation on an interior ball. The estimate \eqref{eq:regfreeze}
holds for $\mathbf{v}$ there, since $\mathcal A,F_\alpha$ are Lipschitz
and $D\mathbf{v}$ bounded on the closed ball. Lemma~\ref{lem:regfrozen}
and Proposition~\ref{prop:regholder} give
$\mathbf{v}\in C^{1,7/8}_{\rm loc}$. Doing this for all $\alpha$ gives
$W\in C^{m,7/8}_{\rm loc}$. The explicit composition formulas in
\eqref{eq:regpde} now give the same regularity for $\mathcal A,f$,
and the displayed product formula gives
$F_\alpha\in C^{1,7/8}_{\rm loc}$. By Lemma~\ref{lem:reggain},
each $\mathbf{v}$ is $C^2$, proving $W\in C^{m+1}_{\rm loc}$. Induction
gives smoothness of $W$ and $U$. Together with the chart coverage
and the pointwise curvature estimate, this proves the boundary
assertions of Theorem~\ref{thm:drops} for every convex-class
minimizer.
\end{proof}

\section{Comparison and equality for the minimizing body}\label{sec:globaldrops}

Let $K$ be any minimizer in the convex class at volume $v$.
The previous section gives its pressure $\lambda_K$, its two-sided
curvature bounds and its classical boundary regularity. The comparison
of Section~\ref{sec:positive-comparison} uses higher derivatives of
the boundary and a differentiable potential. We first pass from these
smooth data to $K,g$. Later, to characterize equality, we will need
to know what happens \emph{before} this passage to the limit.

\subsection{Preserving the volume and the boundary equation}

\begin{lemma}[Smooth levels]\label{lem:levels}
For arbitrarily small $\zeta>0$ there are smooth bodies $S$ of volume
$v$ with
\begin{equation}\label{eq:level-band}
 \{d_K\le-\zeta\}\subset S\subset\{d_K\le\zeta\},\qquad
 \sup_{\partial S}|H_S+g-\lambda_K|\le\zeta .
\end{equation}
These bodies have a common inner rolling radius and there is a
$\kappa>0$, independent of $S$, such that
\[
 \nu_S(z)\cdot(z-y)\ge\kappa |z-y|^2
 \qquad(z\in\partial S,\ y\in S).
\]
They contain a common ball of positive radius, lie in a fixed ball
and have uniformly bounded perimeter.
\end{lemma}

\begin{proof}
The signed support function $d_K$ is convex and 1-Lipschitz.
In a tube $|d_K|<r_1$ it is the $C^2$ signed distance. Indeed in
the coordinates $x=z+l\nu(z)$ of Section~\ref{sec:convexclass}
the tangential differential of the normal map $z\mapsto z+l\nu(z)$
is $I+lA_z$. Its eigenvalues stay away from zero for small $|l|$.
The inverse function theorem and uniqueness of the nearest surface
point give a $C^1$ footpoint $z=z(x)$. Differentiating $d_K(x)=l$
gives $\nabla d_K(x)=\nu(z)$. In the principal directions the
eigenvalues of $D^2d_K(x)$ are
$\kappa_i(z)/(1+l\kappa_i(z))$ and its normal eigenvalue is zero.
Thus on a smaller closed tube the tangential eigenvalues lie between
two strictly positive constants. Moreover
\[
 |\Delta d_K(x)+g(x)-\lambda_K|\le C|d_K(x)|.
\]
This follows by subtracting the curvature sum at $z$, using the
denominator bound and the Lipschitz constant of $g$ on the tube.

Let $\rho$ be a nonnegative, even, smooth unit kernel supported in
$B_1$, $\rho_h(z)=h^{-n}\rho(z/h)$, and put
\[
 f_h=d_K*\rho_h+\tfrac h2 |x|^2 .
\]
This is a smooth function on all of $\R^n$, with $D^2f_h\ge hI$.
By Jensen, $f_h\ge d_K$. On a fixed ball containing $\{d_K\le1\}$ we
have $f_h\le d_K+C_0h$. For $h$ sufficiently small the volume of
$\{f_h\le t\}$ is at most $v$ at $t=0$ and at least $v$ at $t=C_0h$.
All intervening sublevels contain a common ball, since a closed ball
in $\inter K$ has $\max d_K<0$. Their boundaries have measure zero and
$\nabla f_h\ne0$ on them, as the unique critical point is the strict
minimum below level zero. Continuity of volume follows by dominated
convergence on the enclosing ball. Take $t_h$ with volume $v$.
Then $S_h=\{f_h\le t_h\}$ lies between the two levels $\pm C_0h$
of $d_K$.

For $x$ in a smaller tube, $\nabla f_h(x)=\nabla d_K(x)+O(h)$
uniformly. Put $n_h=\nabla f_h/|\nabla f_h|$ there. The identities
$D^2d_K(z)\nabla d_K(z)=0$ and $|\nabla d_K(z)-n_h(x)|\le Ch$ for
$|z-x|\le h$ imply
\[
 |n_h(x)\cdot D^2 f_h(x)n_h(x)|\le Ch^2+h .
\]
Convolving the bound on $\Delta d_K+g-\lambda_K$ and using
$|\nabla f_h|=1+O(h)$ now gives
\[
 \left|\frac{\Delta f_h-n_h\cdot D^2f_h n_h}{|\nabla f_h|}
             +g-\lambda_K\right|\le C(|d_K|+h).
\]
On the selected level the quotient is $H_{S_h}$. This proves
\eqref{eq:level-band}, with a sufficiently large multiple of $h$
for $\zeta$. For an assigned tolerance use a smaller $h$ if necessary.

Here are details of uniformity for the last two geometric assertions.
On the tube $\|D^2f_h\|\le M$ and $|\nabla f_h|\ge1/2$. For any
$z\in\partial S_h$ the ball of sufficiently small fixed radius $r_*>0$
tangent from the inside stays in the tube. A point $z+w$ in that ball
has $n_h(z)\cdot w\le-|w|^2/(2r_*)$. Taylor's inequality puts it
in the sublevel if $1/(4r_*)\ge M/2$.

For short chords, let $w=y-z$, $\xi=w/|w|$ and $a=-n_h(z)\cdot\xi$.
If $a\ge1/2$ the result follows from the diameter bound. Otherwise
$|\nabla d_K(z+tw-b)\cdot\xi|\le3/4$ for $0\le t\le1$, $|b|\le h$,
provided $|w|$ and $h$ are small enough, uniformly in $z$.
The tangential lower bound for $D^2 d_K$ therefore gives
$\xi\cdot D^2 f_h(z+tw)\xi\ge c>0$. Taylor's lower bound and
$f_h(y)\le f_h(z)$ imply
$-n_h(z)\cdot w\ge c|w|^2/(2\sup_{\partial S_h}|\nabla f_h|)$.
The denominator stays bounded by the uniform gradient estimate in the tube.
For chords bounded away from zero an offending sequence with $h\to0$
would converge along a subsequence to two distinct points of $K$
on one supporting plane. This contradicts the quadratic support
inequality for $K$. Finally the enclosing ball bounds the perimeters
by convex monotonicity.
\end{proof}

\subsection{Taking the limit without differentiating the potential}

Fix for now a bounded target $E$ of volume $v$ and finite perimeter.
Write $S_j$ for levels from Lemma~\ref{lem:levels} with
$\zeta_j\downarrow0$, and choose $R$ so that $K,S_j,E\subset B_R$.
Let $P_*$ bound the perimeters of the sources. Convolution gives
smooth convex $g_j$ with $\|g_j-g\|_{L^\infty(B_R)}\le\zeta_j$.

The way an error in pressure enters the argument matters. With a
residual $|H_S+g_\star-\lambda|\le\eta$ use $\lambda+\eta-g_\star$ in
$\inter S$ and $H_S$ on $\partial S$ as the values of the concave
function in the contact argument. This lowers boundary values. For
distinct points the open segment is interior, so concavity is preserved.
The integration by parts uses the continuous majorant
$\lambda+\eta-g_\star$ up to the boundary. Thus the volume derivative is $-\nabla g_\star$. In the boundary
term the mismatch $\lambda+\eta-g_\star-H_S$ lies in $[0,2\eta]$.
The jump is accounted for by this latter term.

For a plan from $S$ to $E$ write
\[
 D_{S,g_\star}(\pi)=P(E)-P(S)+\int\nabla g_\star(x)\cdot(y-x)\dd\pi .
\]
For $S=S_j,g_\star=g_j$ the residual is at most $2\zeta_j$.
By \eqref{eq:geo-residual} we have at every scale $\delta>0$ a
graph plan $\pi_{j,\delta}$ and actual nonnegative losses with
\begin{equation}\label{eq:global-d}
 0\le \D_{j,\delta}=D_{\rm inv}+\int_{S_j}J\dd x
 \le D_{S_j,g_j}(\pi_{j,\delta})+
          C_{{\rm reg},j}\delta^2+8P_*R\zeta_j .
\end{equation}
Here $C_{{\rm reg},j}$ is finite before $\delta$ is selected. The term
$8P_*R\zeta_j$ is $2(2\zeta_j)P(S_j)(R+R)$ with the perimeter
replaced by its upper bound. Maximize $D_{S_j,g_j}$ among these
fixed marginals. Compactness and continuity give a maximizer $\pi_j$.
The resulting bound holds for the same maximizer at every scale.
Letting $\delta\downarrow0$ gives
$D_{S_j,g_j}(\pi_j)\ge-8P_*R\zeta_j$.

We isolate the semicontinuity step because it will also be used with
the original graph plans. If $\gamma_j\in\Pi(S_j,E)$ converge weakly
to $\gamma$, then $\gamma\in\Pi(K,E)$ since
$\ind_{S_j}\to\ind_K$ almost everywhere and in $L^1$ by
\eqref{eq:level-band}. For $0<t\le1$, convexity on the enclosing
ball gives
\[
 \nabla g_j(x)\cdot(y-x)
 \le \frac{g(x+t(y-x))-g(x)}t+\frac{2\zeta_j}{t}.
\]
The quotient is continuous on the compact product for fixed $t$.
The integrated error is at most $2v\zeta_j/t$. The sign of the source
perimeter is negative, so lower semicontinuity yields
\[
 \limsup_j D_{S_j,g_j}(\gamma_j)
 \le P(E)-P(K)+\int\frac{g(x+t(y-x))-g(x)}t\dd\gamma .
\]
The quotient is bounded by $2R\Lip(g|_{\overline B_R})$ and converges
at almost every source point. Sending $t\downarrow0$ yields
\begin{equation}\label{eq:upperwork}
 \limsup_j D_{S_j,g_j}(\gamma_j)\le D_{K,g}(\gamma).
\end{equation}
Take a weakly convergent subsequence of the maximizers. Its limit has
$D_{K,g}(\gamma)\ge0$. For every plan in the limiting problem,
\begin{equation}\label{eq:work-decomp}
 \F_g(E)-\F_g(K)=\int D_g(y,x)\dd\gamma+D_{K,g}(\gamma)
\end{equation}
by its marginals. Using the selected plan proves the Bregman
comparison for bounded competitors.

\begin{lemma}[Retaining an actual defect]\label{lem:realize}
For bounded $E$ as above, given $\eta>\Gamma_{K,g}(E)$ and
$0<\zeta_0\le1$, one can choose a source $S$ as in
Lemma~\ref{lem:levels}, with $\zeta\le\zeta_0$, and a graph of the
positive-scale comparison with
\[
 0<\delta\le\zeta_0,\qquad \Lip(u_S)\delta^2\le\zeta_0,\qquad
 0\le \D=D_{\rm inv}+\int_S J\dd x<\eta .
\]
Here $u_S$ is the supporting field of its convex envelope.
\end{lemma}
\begin{proof}
For each $j$ first fix the supporting field and $C_{{\rm reg},j}$, then choose
$\delta_j>0$ so small that $\delta_j\le\zeta_0$ and
$(1+\Lip(u_{S_j})+|C_{{\rm reg},j}|)\delta_j^2\le\zeta_j$.
Pass to a weakly convergent subsequence of the graph plans in
\eqref{eq:global-d}. By \eqref{eq:upperwork} their losses have upper
limit at most the linear remainder of the limiting plan, hence at most
$\Gamma_{K,g}(E)$. For a sufficiently late index all three conclusions
hold on that graph. We do not need its weak limit to be a graph.
\end{proof}

\subsection{Unbounded targets and a single replacement}

\begin{lemma}[Cutting and filling]\label{lem:tail}
Let $E$ have volume $v$ and finite perimeter. For every $\varepsilon>0$
we can take $R$ arbitrarily large and find $D$ in a fixed bounded ball,
disjoint from $E$, such that, with
\[
 T=E\setminus\overline B_R,\qquad
 F=(E\cap\overline B_R)\cup D,
\]
one has $|D|=|T|$ and $P(F)\le P(E)+\varepsilon$. If $g$ is
coercive we may also require $\sup_Dg\le\inf_Tg$ whenever $|T|>0$.
\end{lemma}

\begin{proof}
Choose $z$ in the support of $\ind_{E^c}\dd x$, which is nonzero
since $E$ has finite volume. For all small $b>0$,
$|B_b(z)\setminus E|>0$. Fix such a $b$ with
$P(B_b)<\varepsilon/2$ using $n\ge2$. By the radial cut estimate
of Section~\ref{sec:intro} there are arbitrarily large $R$ with
\[
 P(E\cap\overline B_R)\le P(E)+\varepsilon/2 .
\]
Indeed the surface integrals appearing in that estimate are
integrable in $R$, with integral $v$. Increase the lower threshold
on $R$ so that $B_b(z)\subset B_R$,
$|T|\le |B_b(z)\setminus E|$ and, if required,
$g\ge\sup_{\overline B_b(z)}g$ outside $B_R$. By continuity of
$s\mapsto|B_s(z)\setminus E|$ there is $0\le s\le b$ with
$D=B_s(z)\setminus E$ of the desired volume. The continuity follows
from the nullity of spheres, including the zero-radius case.
Now $F=(E\cap\overline B_R)\cup B_s(z)$, so subadditivity for
perimeter of unions gives the bound. It is important here to add
the perimeter of the ball, not the perimeter of the patch itself.
\end{proof}

Suppose $\F_g(E)<\infty$. A finite coercive convex function admits
a linear lower bound $g(y)\ge a|y|-b$ with $a>0$. In fact take
$R_1$ so large that $g(R_1 e)\ge g(0)+1$ in every unit direction.
Monotonicity of secant slopes along each ray gives the bound
outside the ball with $a=1/R_1$, and a larger $b$ covers the ball.
Thus $g$ is integrable on $E$ and $\int_E|y|\dd y<\infty$.
The boundedness of $g,\nabla g$ on $K$ gives
\[
 D_g(y,x)_+\le m(y):=|g(y)|+C(1+|y|),\qquad m\in L^1(E).
\]
We take the cut large enough that $\int_T m\dd y\le\varepsilon$.
Both this condition and the small perimeter error are imposed on the
same replacement.

For $\pi\in\Pi(K,F)$ let $\omega$ be the first marginal of its
restriction to $\R^n\times D$. It has mass $|T|$. Keep the plan on
the common part $E\cap\overline B_R$ and replace its other part by
$\omega\otimes\mu_T/|T|$, omitting this term for zero mass.
This keeps the first marginal and gives second marginal $\mu_E$.
Discarding a nonnegative cost and adding at most $\int_Tm$ yields
$\B_g(K,E)\le\int D_g\dd\pi+\varepsilon$. Taking the infimum and
using the ordering of the potentials on $D,T$ gives
\begin{equation}\label{eq:tworeplace}
 \B_g(K,E)\le\B_g(K,F)+\varepsilon,\qquad
 \F_g(F)\le\F_g(E)+\varepsilon.
\end{equation}
The bounded comparison therefore implies
$\F_g(K)+\B_g(K,E)\le\F_g(E)+2\varepsilon$. Let $\varepsilon\downarrow0$.
The comparison holds in the extended order also when $\F_g(E)=+\infty$.
In particular $K$ is a global minimizer and $I_g(v)=\F_g(K)$.

\subsection{What the inverse loss controls}

We prepare the equality proof. In the next three steps $S$ denotes a
smooth source from Lemma~\ref{lem:realize}, $F$ a bounded target of
finite perimeter, and $p,\psi,\Phi$ the positive-scale data of
Section~\ref{sec:positive-comparison}. The height is $s$, the scale
is $0<\delta\le1$, and
\[
 Y=\nabla\Phi\circ p,\qquad q=\nabla\psi,\qquad
 Z(z)=z/\sqrt{1+|z|^2},\qquad U=D^2_{\rm A}\psi .
\]
The Hessian $U$ is always understood in the Alexandrov sense.
Put $I(y)=\tr(DZ(q(y))U(y))$ and
$D_{\rm inv}=P(F)-\int_F I$. Sources may vary, but contain a ball
of fixed radius $r$ and are contained in $B_R$. Targets need not lie
in a common ball. Constants in the following local statements are
independent of the individual scale and of the Lipschitz constant of
the supporting field.

\proofstep{A uniform tail bound for $p$.}
Let $F_S$ denote the convex envelope of the negative quadratic
on $S$, and $u_S$ its selected supporting field. The constant
$-R^2/2$ lies under the obstacle, so
$0\le l(x)=-2F_S(x)-|x|^2\le R^2$. Comparing the plane at $x$ with
the obstacle at $y$ gives
\[
 2(x+u_S(x))\cdot(y-x)\le l(x)-|y-x|^2 .
\]
Since $s^2=l+\delta^2$, we have $2p(x)\cdot(y-x)\le R$.
If $B_r(c)\subset S$, the set $S_\theta=c+\theta(S-c)$,
$0<\theta<1$, has distance at least $(1-\theta)r$ from the complement.
Take $y$ in the direction of $p(x)$ for $x\in S_\theta$.
It follows that
\begin{equation}\label{eq:ptail}
 |\{x\in S:|p(x)|>R/(2(1-\theta)r)\}|
 \le (1-\theta^n)v .
\end{equation}

\begin{lemma}[A local bound independent of the cut]\label{lem:slopes}
Fix $y_0\in\inter\conv(\supp\mu_E)$. There exist a bounded portion
of $E$, a ball $O$ about $y_0$ and $L<\infty$ such that, whenever $F$
contains that portion modulo null sets, all subgradients of $\psi$ on
$O$ have norm at most $L$. On each ball $O'$ compactly contained in
$O$, every $C^1$ vector field $\Psi$ supported in $O'$ with $|\Psi|\le1$
satisfies
\begin{equation}\label{eq:local-loss}
 c\left|\int_F\Div \Psi\dd y\right|\le D_{\rm inv},
 \qquad c=1-L/\sqrt{1+L^2}>0 .
\end{equation}
\end{lemma}

\begin{proof}
Choose finitely many support points $z_i$ whose convex hull contains
a ball $B_{4a}(y_0)$. To obtain them, take a sufficiently small
cross-polytope about $y_0$ in the convex hull and collect the points
in finite convex representations of its vertices. Each
$E\cap B_a(z_i)$ has positive mass. Choose $\theta$ in
\eqref{eq:ptail} so that its right hand side is smaller than the least
of these masses, and retain all these patches. By
$q_\#\mu_F=p_\#\mu_S$, in each patch we can choose a point $b_i$
of differentiability of $\psi$ with $|q(b_i)|\le M$, where $M$ is the
threshold in \eqref{eq:ptail}. For $y\in B_a(y_0)$ and
$w\in\partial\psi(y)$ choose $i$ maximizing $w\cdot(z_i-y_0)$.
Then
\[
 2a|w|\le w\cdot(b_i-y)\le q(b_i)\cdot(b_i-y)
       \le M\max_i(|z_i-y_0|+2a).
\]
The middle inequality is monotonicity of the subgradient. This
gives a single $L$ on $O=B_a(y_0)$.

Let $q_i$ be gradients of smooth convex mollifications of $\psi$ at
radii decreasing to zero. On $O'$ the gradients have norm at most
$L$ for large $i$. The fields $Z(q_i)\pm c\Psi$ have norm at most one.
Cut them off on a neighbourhood of the bounded set $F$, keeping
the cutoff identically one there. The perimeter tests give
\[
 \int_F I_i\dd y\ \pm c\int_F\Div \Psi\dd y\le P(F),
 \qquad I_i=\tr(DZ(q_i)Dq_i)\ge0 .
\]
Only values on $F$ occur. At Alexandrov points $I_i\to I$.
Apply Fatou to both signs to obtain \eqref{eq:local-loss}.
\end{proof}

\subsection{Equality forces a convex representative}

Assume $\F_g(E)=\F_g(K)+\B_g(K,E)<\infty$. For a point $y_0$ in
$\Omega=\inter\conv(\supp\mu_E)$ retain the bounded portion in
Lemma~\ref{lem:slopes} when using \eqref{eq:tworeplace}. Then
\[
 \F_g(F)\le\F_g(K)+\B_g(K,F)+2\varepsilon .
\]
By \eqref{eq:work-decomp}, every plan to $F$ has linear remainder
at most $2\varepsilon$. Keep this particular $F$ fixed and apply
Lemma~\ref{lem:realize} with $\eta=3\varepsilon$. We obtain an
actual graph with $D_{\rm inv}\le \D<3\varepsilon$. The constants
of Lemma~\ref{lem:slopes} were fixed before $\varepsilon$.
Thus for every test in \eqref{eq:local-loss} we have
$c|\int_F\Div \Psi|\le3\varepsilon$. Along cuts tending to infinity,
$|F\sym E|=2|T|\to0$. Each fixed test therefore has zero integral
of its divergence on $E$.

It follows that $\ind_E$ has zero distributional gradient in
$\Omega$. Indeed this holds in a neighbourhood of every point and
one can use a partition of unity. On each smaller ball convolve with
a unit kernel. The convolutions have zero gradient and are constant,
so their local $L^1$ limit is constant there. Overlapping balls give
one constant on the convex open set $\Omega$. The support is not in
any affine hyperplane, since $v>0$. Its closed convex hull ${K_E}$ has
interior $\Omega$ and null boundary (apply the bounded-body argument
to intersections with successively larger balls). Since $\mu_E$ is
carried by ${K_E}$, the constant must be one. Hence $|{K_E}|=v$.
A convex set containing a ball and points arbitrarily far away
contains cones with that ball's central disk as base, perpendicular
to the direction of the far point, and unbounded volumes. Thus ${K_E}$
is bounded. It is a convex body equal to $E$ almost everywhere.
In particular equality passes to the \emph{fixed} target ${K_E}$.

\subsection{A weak estimate for inverse displacements}

We keep the notation preceding Lemma~\ref{lem:slopes}. The following
estimate is used twice. Equality only needs tests inside a fixed target.
For stability the tests must cross the boundary of a varying target.

\begin{lemma}[Testing across the boundary]\label{lem:weak-inverse}
Let $O$ be a ball on which all subgradients of $\psi$ have norm at
most $L$, and $O'\Subset O$. Extend the scalar defect $J$ by zero off $S$. Take a
bounded Lipschitz extension $T$ of $p^{-1}$ from $p(S)$ as below.
Write $X=T\circ q$ and $J_X=J\circ X$. Thus $X(Y(x))=x$ almost
everywhere and $\int_F J_X=\int_S J$. Let $a$ be a fixed vector with
$|y-a|\le R'$ on $O'$. For $f\in C^1_c(O')$ and $|v_1|,|w|\le1$,
\begin{align}
 \left|\int_F\partial_{v_1} f(y)\,(X(y)-y+a)\cdot w\dd y\right|
 &\le C\|f\|_\infty D_{\rm inv}\notag\\
 &\quad+C\int_F|f|(\sqrt{J_X}+\sqrt{J_X I})\dd y .\label{eq:weak-local}
\end{align}
The constant depends only on $n,R,R',L$. The first term in particular
does not involve a derivative of $f$.
\end{lemma}

\begin{proof}
\proofstep{A matrix estimate without an upper bound on $G$.}
At paired points $y=Y(x)$ write $G=Dp(x)$ and
$U=D^2_{\rm A}\psi(y)$, suppressing the argument $y$. Set
$N=G^{-1}U$ and $e=\tr N-n$. Then $G\ge s^{-1}I_n$,
$\det N=1$ and $0\le e\le sW(p)J(x)$, with
$W(z)=(1+|z|^2)^{1/2}$. In particular $s\le\sqrt{1+R^2}$.
The symmetric matrix $\mathbf{Q}=G^{-1/2}UG^{-1/2}$ has the eigenvalues
$\lambda_i$ of $N$. Arithmetic-geometric mean applied to their
square roots gives
\[
 \sum_i(\sqrt{\lambda_i}-1)^2\le e .
\]
Set $b=(1-\sqrt e)_+$. Then $1-b^2\le2\sqrt e$,
$0\le\sqrt{\lambda_i}-b\le2\sqrt e$ and
$\sqrt{\lambda_i}+b\le2\sqrt{\lambda_i}$. Hence
$(\mathbf{Q}-b^2I_n)^2\le16e\mathbf{Q}$. Since
$N-b^2I_n=G^{-1/2}(\mathbf{Q}-b^2I_n)G^{1/2}$, for all vectors $v_1$
\begin{equation}\label{eq:cut-root}
 |(N-I_n)v_1|\le4\sqrt{s e\, v_1\cdot Uv_1}+2\sqrt e\,|v_1|.
\end{equation}
The common cut $b$ prevents division by a possibly small eigenvalue.
On $O$ we have $DZ(q)\ge W(L)^{-3}I_n$. Thus
$\tr U\le W(L)^3 I(y)$ and $e\le C J_X(y)$ on paired points there.
This proves the pointwise bound needed for the second term of
\eqref{eq:weak-local}.

\proofstep{The inverse and its derivative.}
The support inequality for $-s$ gives
$(p(x)-p(x'))\cdot(x-x')\ge(1+R^2)^{-1/2}|x-x'|^2$.
Hence $p^{-1}$ is uniformly Lipschitz on its image.
Extend each scalar coordinate by the infimum of cones with this
Lipschitz constant and clip the values to $[-R,R]$. The resulting
$T$ is uniformly bounded and Lipschitz. Because $p_\#\mu_S\ll\dd x$,
$DT(p(x))$ exists for almost every $x$. Differentiating
$T(p(x))=x$ at those interior points yields $DT(p(x))=G^{-1}$.
The other inverse identity and the two pushforwards imply
$Y(X(y))=y$ almost everywhere on $F$. Thus $DT(q)U=N$ at the
corresponding points. This computation alone would miss any
singular part in the distributional derivative.

\proofstep{Paying for the singular part.}
Let $q_i$ be as in Lemma~\ref{lem:slopes} and smooth $T$ independently
to $T_k$. The functions $T_k$ and their derivatives have uniform bounds.
For large $i$ use the vector field
\[
 \Psi_{ik}(y)=f(y)\big((T_k(q_i(y))-y+a)\cdot w\big)v_1 .
\]
It is supported in $O'$ and has norm at most $C\|f\|_\infty$.
The proof of \eqref{eq:local-loss} uses only the slope bound and
therefore gives $|\int_F\Div \Psi_{ik}|\le C\|f\|_\infty D_{\rm inv}$.
For fixed $k$ the part containing $\partial_{v_1} f$ converges by
dominated convergence. In the other part the only delicate term is
\[
 R_{ik}= f\,w\cdot DT_k(q_i)Dq_i v_1 .
\]
On the support of $f$, $Dq_i\ge0$ and $\tr Dq_i\le W(L)^3 I_i$.
Consequently $|R_{ik}|\le C\|f\|_\infty I_i$ on $F$.
Let $R_k=f\,w\cdot DT_k(q)Uv_1$. Applying Fatou to
$C\|f\|_\infty I_i\pm R_{ik}$ and using $\int_F I_i\le P(F)$ gives
\[
 \limsup_i\left|\int_F R_{ik}-\int_F R_k\right|
 \le C\|f\|_\infty\left(P(F)-\int_F I\right).
\]
Indeed the two signs give the two one-sided limits, since
$R_{ik}\to R_k$ almost everywhere. Now $T_k\to T$ uniformly and
$DT_k\to DT$ at Lebesgue points of the derivative. The exceptional
set pulls back to a null set because $q_\#\mu_F\ll\dd x$.
The integrable bound $C\|f\|_\infty I$ permits passage to the limit.
After including the derivative of $-y$, the remaining volume term is
$\int_F f\,w\cdot(N-I_n)v_1$. Apply \eqref{eq:cut-root}.
\end{proof}

\subsection{From a convex target to a translate}

Return to the equality target ${K_E}$ constructed above. The identity
\eqref{eq:work-decomp} bounds every linear remainder by zero.
Lemma~\ref{lem:realize} therefore gives sources $S_i$ with errors
$\zeta_i\downarrow0$ (or bounded by a prescribed decreasing sequence)
and defects $\D_i\to0$, with this same target ${K_E}$. Write
$\mathbf d_i(y)=X_i(y)-y$. These displacements are uniformly essentially
bounded on ${K_E}$, since $X_i\in S_i$ almost everywhere there.
Also $d_K(y+\mathbf d_i(y))\le\zeta_i$. Every point of $\inter {K_E}$ has
a neighbourhood where Lemma~\ref{lem:slopes} supplies a uniform $L$.
Take a smaller ball in this neighbourhood. On it
Lemma~\ref{lem:weak-inverse} with $a=0$ and Cauchy--Schwarz give
\[
 \left|\int_{K_E}\partial_{v_1} f\,\mathbf d_i\cdot w\right|
 \le C\|f\|_\infty
 \left(\D_i+\sqrt{v \D_i}+\sqrt{P({K_E})\D_i}\right).
\]
We used $\int (J_X)_i\le \D_i$ and $\int I_i\le P({K_E})$. In particular the
estimate is uniform for translates of one fixed kernel.

Fix $x_0\in\inter {K_E}$ and a nonnegative smooth unit kernel $\chi_\rho$
supported in $B_\rho$. Put
$A_{i,\rho}(x)=\int_{K_E}\chi_\rho(y-x)\mathbf d_i(y)\dd y$.
For a fixed interior point $x$ cover the segment $[x_0,x]$ by finitely
many of the smaller balls above. For all sufficiently small \emph{fixed}
$\rho$, each translated kernel along the segment is supported in one
of the test balls, by compactness. Differentiation with respect to its
centre and the last estimate imply
\[
 \lim_{i\to\infty}|A_{i,\rho}(x)-A_{i,\rho}(x_0)|=0.
\]
The bound for $\|\chi_\rho\|_\infty$ is allowed to depend on $\rho$.
To choose one cluster value for all points, take a countable dense
family in $\inter {K_E}$ beginning with $x_0$. For each $k$ choose
$\rho_k<1/k$ sufficiently small for the first $k$ segments, with the
corresponding averaging balls inside ${K_E}$. Then choose $i_k$ increasing
so that all $k$ differences are at most $1/k$. The averages at $x_0$
are bounded. Pass to a subsequence converging there to $a$. All the
listed points now have the same limit. Equivalently, one can take a
common cluster limit with $i\to\infty$ inside $\rho\downarrow0$.

For every listed $x$, convexity and the 1-Lipschitz property of
$d_K$ give, as soon as $B_{\rho_k}(x)\subset {K_E}$,
\[
 d_K(x+A_{i_k,\rho_k}(x))
 \le \int_{K_E}\chi_{\rho_k}(y-x)\big(d_K(y+\mathbf d_{i_k}(y))+|x-y|\big)\dd y
 \le \zeta_{i_k}+\rho_k .
\]
Thus $x+a\in K$ on a dense subset, and ${K_E}+a\subset K$ by closure.
The two bodies have equal volume. A point of $K$ outside the closed
subset would yield a positive-volume difference by density of the
interior, so ${K_E}+a=K$. This proves necessity in the comparison
equality.

Conversely, for any coupling to $K+a$, the supporting inequality for
$g$ at $x$ evaluated at $y-a$ yields
\[
 \int\nabla g(x)\cdot(y-x)\dd\pi\le\int_K\nabla g(x)\cdot a\dd x .
\]
Bounded comparison on both $K+a$ and $K-a$ forces the right side
to vanish. More explicitly, the shift coupling attains the displayed
upper bound, while the bounded comparison produces a nonnegative
remainder. The sign reversed shift gives the opposite inequality for
the bound. Since $a$ was arbitrary, this gives
\begin{equation}\label{eq:balance5}
 \int_K \nabla g=0,\qquad \Gamma_{K,g}(K+a)=0.
\end{equation}
There is a plan attaining zero linear integral, and no
plan has a larger integral. Perimeter is translation invariant, so
the Bregman infimum equals $\F_g(K+a)-\F_g(K)$.

\subsection{Translations that preserve the minimum}

The following argument also applies to the residual potential below.
\begin{lemma}[Flat segments]\label{lem:flat}
For a finite convex function $f$ write $J_f(a)=\int_K f(x+a)\dd x$,
and suppose that $J_f(0)$ is its minimum. Then $J_f(a)=J_f(0)$ if and only if $f(x+ta)=f(x)$
for all $x\in K$ and $0\le t\le1$.
\end{lemma}
\begin{proof}
If $J_f(a)=J_f(0)$, for
every $0\le t\le1$ the nonnegative continuous function
\[
 (1-t)f(x)+tf(x+a)-f(x+ta)
\]
has integral zero over $K$. Hence it vanishes throughout $K$,
including the boundary. Write $h(x)=f(x+a)$. The identity at $t=1/2$
and convexity between $u+a$ and $w$ imply, for $m_0=(u+w)/2$,
\[
 f(m_0)+h(m_0)\le h(u)+f(w)\qquad(u,w\in K).
\]
The common point tested here is $m_0+a/2$, the midpoint of both $m_0,m_0+a$ and $u+a,w$.

On a subdivision $z_0=x,\ldots,z_N=y$ of a segment into equal
steps, apply this inequality with $u=z_{i-1},w=z_{i+1}$.
It reads $h(z_i)-h(z_{i-1})\le f(z_{i+1})-f(z_i)$.
Sum from $1$ to $N-1$.
Then $h(z_{N-1})+f(z_1)\le h(x)+f(y)$. Passing to the limit and
interchanging $x,y$ shows $h-f$ is constant. Its integral is zero,
so $f(x+ta)=f(x)$ for every $x\in K$ and $0\le t\le1$. The converse
follows by integration.
\end{proof}

For $f=g$ the hypothesis follows by comparing translates with $K$.
Every minimizing set has zero Bregman cost and is a translate by
the equality argument. Thus the minimizing shifts form exactly
\[
 \A_0=\bigcap_{x\in K}\{a:g(x+a)\le g(x)\}.
\]
Indeed all the endpoint inequalities force equality after integration.
These sets are closed and convex, and any one of them bounds the
intersection by coercivity.

For completeness the strict uniqueness argument can be made directly
at the level of the infimum. For strictly convex $g$ the continuous
quantity $g(x)+g(y)-2g((x+y)/2)$ is positive off the diagonal
and bounded above by $D_g(y,x)$ at source points $x$ of differentiability of $g$. A compact subset of $E\setminus K$ of positive
volume would give a uniform positive lower bound on the cost of
every coupling, contradicting vanishing of the infimum. Equal volumes
finish the proof of Theorem~\ref{thm:drops}.

\section{The quadratic transport coefficient}\label{sec:transportcoefficient}

Let $K$ be any minimizing body at volume $v$.
It minimizes among convex bodies, so every argument in
Section~\ref{sec:globaldrops}, including the two directions of
comparison equality, applies with this source.
The choice of centre in the quadratic part will simplify the
description of equality, although it has no effect on convexity.

\subsection{A comparison of costs before integration}

Set $b=\bar x_K$ and $Q_b(x)=m|x-b|^2/2$. Write $h_m=g-Q_b$.
Subtracting $Q_0$ instead changes $h_m$ by an affine function.
At any differentiability point $x$ of $g$,
$\nabla h_m(x)=\nabla g(x)-m(x-b)$, and expansion of the square gives
\begin{align*}
 D_g(y,x)
 &=D_{h_m}(y,x)+Q_b(y)-Q_b(x)-m(x-b)\cdot(y-x)\\
 &=D_{h_m}(y,x)+\tfrac m2|y-x|^2\ge \tfrac m2|y-x|^2 .
\end{align*}
The last inequality uses only convexity of $h_m$. It holds almost
everywhere under every coupling, regardless of the target's second
moment. Integration of nonnegative functions and infimization yield
\begin{equation}\label{eq:quadratic-chain}
 \F_g(E)\ge I_g(v)+\B_g(K,E)
           \ge I_g(v)+\tfrac m2\T_2(K,E).
\end{equation}
This argument needs no common minimizer for the two costs. The number
$I_g(v)$ is finite, so subtraction of this number is valid in the
extended order. At finite energy equality between the outer terms of
\eqref{eq:quadratic-chain} forces equality at the first step. Hence
$E=K+a$ modulo null sets by Theorem~\ref{thm:drops}.

\subsection{Identifying the equality directions}

For every plan from $K$ to $K+a$, the marginals imply
$\int(y-x)\dd\pi=va$. We can therefore complete the square once more,
\[
 \int|y-x|^2\dd\pi=v|a|^2+\int|y-x-a|^2\dd\pi.
\]
The deterministic shift gives zero in the last term. In particular
$\T_2(K,K+a)=v|a|^2$. The equality uses the original mass.
For the potential part we have
\[
 \int_K[Q_b(x+a)-Q_b(x)]\dd x
 =m a\cdot\int_K(x-b)\dd x+\tfrac m2v|a|^2
 =\tfrac m2v|a|^2 .
\]
Using translation invariance of perimeter with these two identities
gives
\begin{equation}\label{eq:quadratic-translate}
 \F_g(K+a)-I_g(v)-\tfrac m2\T_2(K,K+a)=J_{h_m}(a)-J_{h_m}(0),
 \qquad J_{h_m}(a)=\int_K h_m(x+a)\dd x .
\end{equation}
All integrals are finite on a translate. In particular
\eqref{eq:quadratic-chain} gives $J_{h_m}(a)\ge J_{h_m}(0)$ for every $a$,
even when $h_m$ is not coercive. Lemma~\ref{lem:flat} applies and says
that the right hand side of \eqref{eq:quadratic-translate} vanishes
exactly when $h_m(x+ta)=h_m(x)$ on $K\times[0,1]$. Combined with necessity
of translation this proves the full equality criterion.

\subsection{Sharpness with dimension, volume and modulus fixed}

Fix $n,v,m$ and any proposed coefficient $b'>m/2$.
The potential $f(x)=m|x|^2/2$ is smooth with $D^2 f=mI_n$.
It is finite convex coercive and has a minimizing body $A$ of
volume $v$ by Theorem~\ref{thm:drops}. For this potential
$D_f(y,x)=(m/2)|y-x|^2$, hence
$\B_f(A,F)=(m/2)\T_2(A,F)$ for every target. Choose a translate
$F=A+a$ with $|a|>\diam A+1$. It has finite energy and is separated
from $A$ by distance at least one, so
$0<v\le\T_2(A,F)=v|a|^2<\infty$. Comparison equality yields
\[
 \F_f(F)-I_f(v)=\tfrac m2\T_2(A,F)<b'\T_2(A,F).
\]
Finally, every smooth potential with Hessian bounded below by $mI_n$
has convex residual by restriction to lines, and is coercive by
integrating the Hessian lower bound twice along the segment from the
origin. The lower bound and the example are therefore in the same
class. This proves Theorem~\ref{thm:modulus}.

\section{A quadratic estimate for the linear remainder}\label{sec:shapeproof}

Fix a minimizing body $K$ of volume $v$. Our task is to prove
\begin{equation}\label{eq:sh-goal}
 \Gamma_{K,g}(E)\ge c\,\alpha_K(E)^2
\end{equation}
for one $c>0$. There are two reasons for working with the linear
remainder. First, it only samples the potential through the source
gradient, so large values of $g$ far out on the target do not enter.
Second, an upper bound on a supremum applies to every plan. This
lets us select a transport at a scale adapted to the competitor
while retaining the same bound.

Here is the main issue with a quantitative argument. If $S$ is the
smooth source used for comparison and $Y$ transports it to $E$, one
can try to estimate the displacement $Y(x)-x$ modulo constants.
In the interior the inverse transport has enough regularity in a weak
sense to do this. Near the boundary its natural coordinates become
singular. We shall use a vector field whose divergence has a fixed
positive sign in this region. Even after this step we have only a
truncated \emph{second} moment of the displacement. A shell of thickness
$h$ and mass comparable to $h$ can have second moment of order $h^3$.
To recover a bound of order $h^2$ we need a \emph{first} moment of
the height outside the comparison body. We obtain it by testing
the perimeter once more, with a field that vanishes quadratically
on that body. We give the details of both boundary estimates below.

The letter $C$ denotes a positive finite bound, possibly different
at each occurrence. In arguments with varying sources the constants
will be uniform along the chosen subsequence. In particular the final
bound cannot depend on the diameter of the target.

\subsection{Reduction to bounded competitors}

Write $R_g(K,E)$ for the supremum of $\int\nabla g(x)\cdot y\dd\pi$
over $\pi\in\Pi(K,E)$. The local Lipschitz bound on $g$ gives
$|\nabla g|\le L$ almost everywhere on $K$. Hence all such integrals
are absolutely bounded by $L\int_E|y|\dd y$ when the target has
finite first moment. The support inequality
$\nabla g(x)\cdot(y-x)\le g(y)-g(x)$ integrated against a self-coupling
of $K$ gives an upper bound of zero for its linear work. The diagonal
coupling attains zero. Thus
\[
 R_g(K,K)=\int_K\nabla g(x)\cdot x\dd x,\qquad
 \Gamma(E)=P(E)-P(K)+R_g(K,E)-R_g(K,K).
\]
At finite energy, the first moment is finite by the linear lower
bound on the potential. For each coupling, the integral of the
Bregman cost is the difference of the two potential integrals
minus the linear work. Taking the infimum over the same couplings gives
\begin{equation}\label{eq:sh-energy}
 \F_g(E)=\F_g(K)+\B_g(K,E)+\Gamma(E).
\end{equation}
All terms in this identity are finite. Neither the identity nor the
formula for $R_g(K,K)$ requires uniqueness of the optimizing
coupling.

\begin{lemma}\label{lem:sh-transfer}
Let $m:[0,2v]\to\R$ be continuous. If
$\Gamma(F)\ge m(\alpha_K(F))$ for every bounded target of finite
perimeter and volume $v$, the same inequality holds for every
target of that volume with finite perimeter and first moment.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:tail}, for any $\epsilon>0$ choose an
arbitrarily large radius $R$, let $T=E\setminus\overline B_R$,
and replace $T$ by a patch $D$ of the same volume, disjoint from
$E$ and contained in $\overline B_R$. The resulting set
$F=(E\cap\overline B_R)\cup D$ satisfies $P(F)\le P(E)+\epsilon$.
For this use of the construction no bound on $g$ on the discarded
tail is necessary. The radius is chosen by the perimeter estimate
and the small patch is supplied by volume continuity.

Given any plan to $F$, keep it on the part destined for
$E\cap\overline B_R$. If $\omega$ is the first marginal of the
remaining part, send it to $T$ by $\omega\otimes\mu_T/|T|$,
omitting this term when $|T|=0$. In the difference of linear works
the source-only term cancels. The absolute error is bounded by
\[
 L\left(\int_D|y|\dd y+\int_T|y|\dd y\right)
 \le 2L\int_T|y|\dd y .
\]
After taking the supremum to $F$ we have
\[
 m(\alpha_K(F))\le\Gamma(F)\le\Gamma(E)+\epsilon+2L\int_T |y|\dd y .
\]
The triangle inequality for symmetric differences, applied before
taking either infimum over shifts, gives
$|\alpha_K(F)-\alpha_K(E)|\le|F\sym E|=2|T|$. Send $\epsilon$ to
zero along cuts for which $R\to\infty$.
\end{proof}

In particular, the same coefficient works in \eqref{eq:sh-goal}
and in the energy inequality of Theorem~\ref{thm:shape}.
Indeed, \eqref{eq:sh-energy} gives both implications for bounded
finite-perimeter competitors. The lemma extends the gap bound,
and then \eqref{eq:sh-energy} applies at every finite energy.
At infinite energy the additive inequality is automatic in the
extended order. This argument also covers targets of finite first
moment whose potential integral is infinite.

\subsection{A comparison at a chosen scale}

For any body $D$ use the signed support function
\[
 d_D(x)=\sup_{|e|=1}(e\cdot x-h_D(e)),\qquad
 h_D(e)=\sup_{z\in D}e\cdot z.
\]
This agrees with our earlier convention for $K$. Recall the two distinct
radii in Lemma~\ref{lem:levels}. The smooth, equal-volume sources $S$
have a common inner rolling radius $r_*$ and satisfy
\begin{equation}\label{eq:sh-chord}
 \kappa|z-y|^2\le e\cdot(z-y)
 \qquad (y\in S,\ z\in\partial S,\ e=\nu_S(z))
\end{equation}
with a common $\kappa>0$. The second condition means that $S$ lies
inside the ball of radius $1/(2\kappa)$ tangent at $z$ with centre
$z-e/(2\kappa)$. For arbitrarily small $\zeta>0$ we have
\begin{equation}\label{eq:sh-collar}
 \{d_K\le-\zeta\}\subset S\subset\{d_K\le\zeta\},
 \qquad |H_S+g-\lambda_K|\le\zeta\quad\text{on }\partial S ,
\end{equation}
where $\lambda_K$ is the pressure of $K$. In particular the sources
contain a fixed ball $\overline B_{r_0}(x_0)$ of radius $r_0>0$ and lie in a fixed $B_{R_0}$.

On $S$ define $\widetilde g=g-\zeta$ in its interior and
$\widetilde g=\lambda_K-H_S$ on its boundary. Boundary values
have only been raised relative to $g-\zeta$. Every open segment
between distinct points of $S$ lies in its interior by
\eqref{eq:sh-chord}, so $\widetilde g$ is convex on $S$ and
$|\widetilde g-g|\le\zeta$. This device allows the contact trace
estimate with the exact boundary curvature. It does not change the
potential used in the energy comparison.

\proofstep{Data retained from the comparison.}
Fix a bounded finite-perimeter target $E$ of volume $v$. Given
$\eta>\Gamma(E)$ and $0<\zeta_0\le1$, Lemma~\ref{lem:realize} lets us
choose $S$ with $\zeta\le\zeta_0$, a Lipschitz support field $u_S$
for its convex envelope $F_S$, and a scale
\[
 0<\delta\le\zeta_0,\qquad \Lip(u_S)\delta^2\le\zeta_0 .
\]
For this choice put
\[
 \begin{gathered}
 s=\sqrt{-2F_S-|x|^2+\delta^2},\qquad p=(x+u_S)/s,\\
 W(z)=\sqrt{1+|z|^2},\qquad Z(z)=z/W(z),\qquad \ell(z)=1/W(z).
 \end{gathered}
\]
There are convex potentials $\Phi,\psi$ giving
$Y=\nabla\Phi\circ p$, $q=\nabla\psi$ with
$Y_\#\mu_S=\mu_E$, $q(Y(x))=p(x)$ almost everywhere.
In particular $q_\#\mu_E=p_\#\mu_S\ll\dd x$.
Write $G=Dp(x)$, $U=D^2_{\rm A}\psi(y)$ and
$N=(U_\Phi(p(x))G)^{-1}$ at paired points $y=Y(x)$. All Hessians of
transport potentials are Alexandrov Hessians, so $Dq$ below is the
derivative relative to the differentiability set of $\psi$.
One has $G,U>0$, $GN=U$, $\det N=1$ almost everywhere and there
is a nonnegative integrable $J$ on $S$ such that
\begin{align}
 I(y)&=\tr(DZ(q(y))U(y)),&
 D_{\rm inv}&=P(E)-\int_E I\dd y\ge0,\label{eq:sh-loss}\\
 0&\le \tr N-n\le sW(p)J,&
 \D&=D_{\rm inv}+\int_S J\dd x<\eta .\label{eq:sh-defect}
\end{align}
Here $J$ is precisely the two-trace excess of \eqref{eq:geo-J},
with the stress $\mathbf{S}$ from the smooth approximation $g_\zeta$ and the
residual $2\zeta$ used in \eqref{eq:global-d}. The boundary modification
above serves only for the trace estimate on the slope derivative.
It leaves $S$, $\delta$ and the slope coordinates unchanged.

The order of choices matters. If $S,E\subset B_R$, $P(S)\le P_*$
and the smooth convex potential $g_\zeta$ approximates $g$ within
$\zeta$ on that ball, its curvature residual is at most $2\zeta$.
In \eqref{eq:geo-residual} the coefficient of $\delta^2$ is known
before choosing $\delta$. Make that error at most $\zeta$, along with
both scale conditions above. Replacing the gradient by a secant of
$g$ with fixed step $0<t\le1$ then costs at most a total error
\[
 (1+8P_*R)\zeta+2v\zeta/t .
\]
This tends to zero with $\zeta$ for each fixed $E,t$. Only afterwards
does $t$ tend to zero. Thus the strict bound $\D<\eta$ is available
even when the targets have no common outer bound.

\subsection{Alignment and the choice of a contradicting sequence}

We first show that small losses force some alignment, without
estimating the rate. This will later confine the inverse slopes on a
fixed core. Throughout this subsection take sources and graphs as
above with $\zeta_0\to0$, $\D\to0$ and $P(E)$ uniformly bounded.
We omit indices until extracting subsequences.

\proofstep{Estimates in the slope coordinates.}
Let $R(x)$ be the enclosing sphere radius in
Section~\ref{sec:positive-comparison}. Containment of the inball
and the two-contact estimate at interior points give
\begin{equation}\label{eq:sh-height}
 r_0\le sW(p)=\sqrt{R(x)^2+\delta^2}
 \le M:=\sqrt{1+(2\kappa)^{-2}} .
\end{equation}
For any $x,x'\in S$ the support plane of $F_S$ at $x$ gives, on
substituting $-2F_S=s^2+|x|^2-\delta^2$ and $sp=x+u_S$,
\begin{equation}\label{eq:sh-sec}
 |x'-x|^2+(s(x')-s(x))^2
 \le 2s(x)\big[s(x)-s(x')-p(x)\cdot(x'-x)\big].
\end{equation}
Dividing at the two endpoints and adding proves
\begin{equation}\label{eq:sh-strong}
 (p(x)-p(x'))\cdot(x-x')\ge
 \tfrac12\big(s(x)^{-1}+s(x')^{-1}\big)|x-x'|^2 .
\end{equation}
Thus the inverse of $p$ extends to a Lipschitz map $T$ on $\R^n$
with uniformly bounded Lipschitz constant, for instance by extending
each coordinate by the infimum formula for Lipschitz functions. Write
$X=T\circ q$ on $E$. Since $q_\#\mu_E=p_\#\mu_S\ll\dd x$, a.e.\ on
the graph $T$ is differentiable at $p(x)$ and
$DT(p(x))G(x)=\Id$. This follows by differentiating $T\circ p$
on the open interior. In particular $DT(q)U=N$ at paired points.
For any fixed compact $A\subset\inter K$, all sufficiently late
sources contain a fixed neighbourhood of $A$. Taking $x'$ a fixed
distance from $x\in A$ in the direction of $p(x)$ in
\eqref{eq:sh-sec} bounds $|p(x)|$ uniformly on $A$.

Some matrix bounds will also be used in the boundary argument.
Put $B_z=DZ(z)=\ell(z)(\Id-Z(z)\otimes Z(z))$, so
$\ell^3\Id\le B_z\le\ell\Id$. By the trace estimate of
Section~\ref{sec:positive-comparison} for the concave function
$\lambda_K-\widetilde g$ the source satisfies
\begin{equation}\label{eq:sh-tr}
 0\le\tr(B_p G)\le
 (sW(p))^{-1}+\lambda_K-\widetilde g(x)
       +r_0^{-3}\Lip(u_S)\delta^2\le M_1 .
\end{equation}
Indeed the difference of the two normal-direction terms in that
estimate is bounded by $\Lip(u_S)\delta^2/(R(x)^2+\delta^2)$
before multiplication by $(sW)^{-1}$. The displayed bound uses
$\diam(S)/2\ge r_0$. The constant $M_1$
is independent of the source. In particular
\begin{equation}\label{eq:sh-metric}
 G\ge s^{-1}(\Id+p\otimes p)\ge M^{-1}\Id,\qquad
 G^{1/2}B_pG^{1/2}\le M_1\Id .
\end{equation}
The first inequality follows by differentiating $sp=x+u_S$ with
$\nabla s=-p$ and $Du_S\ge0$, the second by positivity and the trace.
Thus $G$ is uniformly bounded wherever $|p|$ is bounded. This also
gives local equicontinuity of the slopes on $\inter K$. On each ball
compactly contained there, $p$ is Lipschitz for each fixed source.
Mollifying inside that ball transfers the a.e.\ derivative bound to
a uniform Lipschitz bound on smaller balls.

At paired points define the symmetric positive matrix
\[
 \mathbf{Q}=G^{-1/2}UG^{-1/2}=G^{1/2}NG^{-1/2}.
\]
It has determinant one and $\tr \mathbf{Q}-n\le MJ$. If $\lambda$ is one of
its eigenvalues, then
$\lambda-1-\log\lambda\le\sum_i(\lambda_i-1-\log\lambda_i)=\tr \mathbf{Q}-n$.
Integrating $1-1/t$ between $1$ and $\lambda$ shows that the left
side is at least $(\lambda-1)^2/(2\max(1,\lambda))$.
Separating $\lambda\le2$ from $\lambda>2$ yields
\begin{equation}\label{eq:sh-rel}
 \|\mathbf{Q}-\Id\|\le C(\sqrt J+J),\qquad
 I(Y)=\tr(G^{1/2}B_pG^{1/2}\mathbf{Q})\le M_1(n+MJ).
\end{equation}
Here and below the matrix norm is the operator norm. In particular
$\|N-\Id\|\le C_A(\sqrt J+J)$ on each compact $A\subset\inter K$
by the uniform bounds there on $G,G^{-1}$. No commutation of the
two Hessians is needed.

\proofstep{A two-sided perimeter test.}
We detail a passage to the limit that will be used twice.
Suppose a $C^1$ vector field $\Xi(y,z)$ satisfies, for all $y,z$
and every symmetric $Q\ge0$,
\begin{align*}
 |\Xi(y,z)|&\le b(1-|Z(z)|),\\
 \big|\mathcal L_\Xi(y,z,Q)\big|
 &\le b\tr(B_zQ)+b',\\
 \mathcal L_\Xi(y,z,Q)&:=\Div_y \Xi(y,z)+\tr(D_z\Xi(y,z)Q).
\end{align*}
Here $b>0$, $b'\ge0$ are constants. We claim
\begin{equation}\label{eq:sh-comp}
 \left|\int_E\mathcal L_\Xi(y,q,U)\dd y\right|\le bD_{\rm inv}.
\end{equation}
Smooth the convex inverse potential, writing
$q_i=\nabla\psi_i$, $Q_i=D^2\psi_i$. Both fields
$Z(q_i)\pm \Xi(y,q_i)/b$ have norm at most one. A compactly supported
cutoff equal to one near the bounded target leaves their divergences
unchanged there. Integrating and adding $b'|E|$ gives
\[
 \int_E\left(b\tr(B_{q_i}Q_i)+b'\pm\mathcal L_\Xi(y,q_i,Q_i)\right)
 \dd y\le bP(E)+b'|E|.
\]
The integrands are nonnegative, and the smoothed gradients and
Hessians converge at almost every Alexandrov point as in
Section~\ref{sec:positive-comparison}. Fatou's lemma for the two
signs gives \eqref{eq:sh-comp}. For a sequence of tests with the
same bounds and a.e.\ convergence of the indicated jets at $q(y)$,
repeat this argument with the fixed $I(y)$ in the nonnegative
integrands. The additive constant $b'$ cancels.

\begin{lemma}[Interior displacement]\label{lem:sh-interior}
For $\Psi_0\in C^1_c(\inter K;\R^n)$ and any bounded Lipschitz scalar
function $\varphi$ one has, eventually,
\[
 \left|\int_S \varphi(Y(x)-x)\Div \Psi_0(x)\dd x\right|
 \le C_{\Psi_0}(\|\varphi\|_\infty+\Lip(\varphi))(\sqrt{\D}+\D).
\]
The same bound holds with $\varphi(\cdot-t)$ for any $t\in\R^n$.
\end{lemma}

\begin{proof}
First normalize $\|\varphi\|_\infty+\Lip(\varphi)\le1$ and take $\varphi$ smooth.
Choose a smooth compactly supported cutoff $\chi$ equal to one
on a neighbourhood of the common slope range over $\supp \Psi_0$.
Apply \eqref{eq:sh-comp} to
\[
 \Xi(y,z)=\chi(z)\Psi_0(T(z))\,\varphi(y-T(z)).
\]
To justify this use, first replace $T$ by its convolutions. On
$\supp\chi$, $1-|Z|$ has a positive lower bound and
$B_z\ge c\Id$. For the smoothed tests the $y$ and $z$ derivatives
are uniformly bounded, so $|\tr(D_z\Xi Q)|\le C\tr Q\le C'\tr(B_zQ)$.
The value and derivative of the smoothed $T$ converge at a.e.\
slope by Lipschitz regularity and differentiation of convolutions.
The absolute continuity of $q_\#\mu_E$ now permits the second
limit in \eqref{eq:sh-comp}.

At a paired point, $\chi=1$ and $D\chi=0$ wherever the factor $\Psi_0$
or its derivative contributes. The chain rule therefore gives
\[
 \mathcal L_\Xi(y,q,U)=
 \varphi(y-x)\tr(D\Psi_0(x)N)+
 D\varphi(y-x)(\Id-N)\Psi_0(x).
\]
The difference from $\varphi(y-x)\Div \Psi_0(x)$ is bounded by
$C_{\Psi_0}(\sqrt J+J)$ on the support and vanishes elsewhere.
Change variables by $Y_\#\mu_S=\mu_E$ and use
$\int_S\sqrt J\le\sqrt{v\D}$, $\int_S J\le \D$ and $D_{\rm inv}\le \D$.
Approximate a Lipschitz $\varphi$ uniformly by smooth convolutions preserving
both bounds. Translations preserve those bounds as well.
\end{proof}

\begin{lemma}[Alignment]\label{lem:sh-align}
Along a subsequence there are translations $t_j$ such that
\begin{equation}\label{eq:sh-align}
 |(E_j-t_j)\sym K|\longrightarrow0,\qquad
 \int_{S_j}\min\{1,|Y_j(x)-x-t_j|^2\}\dd x\longrightarrow0 .
\end{equation}
On compact subsets of $\inter K$ the aligned forward maps converge
essentially uniformly to the identity. All subgradients of $\psi_j$
at $y+t_j$, for $y$ in any such compact set, are uniformly bounded
for sufficiently large $j$.
\end{lemma}

\begin{proof}
\proofstep{Preventing disappearance.}
Choose shifts $b_j$ so that $E_j-b_j$ has uniformly positive mass
in the unit ball. To see they exist, convolve $\ind_{E_j}$ with a
fixed nonnegative smooth probability kernel $\varphi_h$ supported
in $B_h$, $h<1$. The translation inequality for functions of bounded
variation gives
$\|\varphi_h*\ind_{E_j}-\ind_{E_j}\|_1\le hP(E_j)$.
Take $h$ so small that the right side is below $v/2$. Some
$b_j\in E_j$ then has convolution value at least $1/2$, hence
$|E_j\cap B_h(b_j)|\ge1/(2\|\varphi_h\|_\infty)$.
By local compactness in $BV$, a subsequence of the translated
indicators converges in $L^1_{\rm loc}$ to $\ind_D$ with $|D|>0$.
Here the limit is an indicator by almost everywhere convergence
along a further subsequence.

\proofstep{The limiting displacement law.}
Set $a_j(x)=Y_j(x)-x-b_j$ and take a vague subsequential limit
$\gamma$ of the positive measures
$(\Id,a_j)_\#\mu_{S_j}$ of mass $v$. More explicitly, put the
second coordinate in the one-point compactification of $\R^n$.
The first coordinate stays in a common closed ball, so weak compactness
on the compact product applies. Restrict the limit to finite
displacements to define $\gamma$. The original first marginals tend to
$\mu_K$ by \eqref{eq:sh-collar}. Testing with increasing cutoffs in
the second variable shows that the first marginal of $\gamma$ is
bounded by $\mu_K$. In particular the boundary carries no mass.
For each smooth compactly supported scalar function $\varphi$ of
the displacement, the signed marginal
$\int\varphi(a)\gamma(\dd x,\dd a)$ has vanishing distributional
derivatives on $\inter K$ by Lemma~\ref{lem:sh-interior}, applied
with the translate $\varphi(\cdot-b_j)$. It is a constant multiple
of Lebesgue measure there. Indeed its mollifications have zero
gradient on every smaller ball and these constants agree on overlaps.
The interior is connected. The constant is the integral of $\varphi$
against the second marginal divided by $v$. Calling this measure
$\xi$, we obtain
\[
 \gamma=\mu_K\otimes\xi,\qquad \xi(\R^n)\le1
\]
by testing on products. We have allowed mass to escape in the
second variable.

For a compactly supported continuous $\chi$, the function
$\chi(x+a)$ becomes a compactly supported test after multiplication
by a cutoff equal to one on the common outer ball in $x$. Its
integrals converge also by the local limit of the targets. Thus
\[
 \ind_D(y)=\int\ind_K(y-a)\dd\xi(a)
 \quad\text{for a.e. }y.
\]
Since $|D|>0$ the mass of $\xi$ must be one. Integrating the
absolute difference $|\ind_D(y)-\ind_K(y-a)|$ first in $a$ now
gives zero for almost every $y$, as the average on the right takes
only the values zero and one. By Fubini, $D$ agrees modulo null
sets with $K+a$ for $\xi$-almost every $a$. Two such shifts coincide
by taking barycentres. Thus $\xi$ is a point mass, say at $a_0$.
The compactified limit gives zero mass to infinity. For any bounded
continuous test insert a continuous cutoff in the displacement, equal
to one on a large ball and zero outside twice that ball. The error
is bounded by the supremum norm times the integral of one minus the
cutoff. This integral converges for each cutoff and its limiting value
tends to zero as the ball grows. Thus the joint measures converge
against bounded continuous functions as well. Apply this to
$\min(1,|a-a_0|^2)$ and take $t_j=b_j+a_0$. The local convergence
of target indicators is global since $D$ has mass $v$ and is
essentially bounded. This proves \eqref{eq:sh-align}.

\proofstep{From integral control to a uniform statement on the core.}
By \eqref{eq:sh-tr} and local equicontinuity pass to a subsequence
on which $p_j$ converges locally uniformly in $\inter K$ to
$p_\infty$. This field is strictly monotone by \eqref{eq:sh-strong}.
Use a full source measure set of pairs
$(x,\widehat y)$, $\widehat y=Y_j(x)-t_j$, with
$p_j(x)\in\partial\psi_j(\widehat y+t_j)$. For each fixed
$w\in\inter K$ one can choose such pairs $(w_j,\widehat z_j)$
tending to $(w,w)$ by \eqref{eq:sh-align}. In fact any ball about
$w$ eventually has a fixed positive source mass, and the mass there
with displacement larger than a prescribed positive number tends to
zero. Use successively smaller balls and thresholds.

Suppose a sequence of good pairs has $x_j\to x\in\inter K$ and
$|\widehat y_j-x_j|\ge\epsilon>0$. Pass to a subsequence on which
the directions of these differences tend to $e$ and their reciprocal
lengths tend to $b\ge0$. Compare with the pairs approaching $(w,w)$
using monotonicity of the inverse subgradient. After division by
$|\widehat y_j-x_j|$ the limit gives
\[
 (p_\infty(x)-p_\infty(w))\cdot(e+b(x-w))\ge0 .
\]
Setting $w=x+\lambda e$ for small $\lambda>0$ with $b\lambda<1$
contradicts strict monotonicity. This proves the asserted essential
uniform convergence by compactness. For the inverse assertion,
if $y_j\to y\in\inter K$ and
$z_j\in\partial\psi_j(y_j+t_j)$ had $|z_j|\to\infty$, take a limit
$e$ of $z_j/|z_j|$. The same comparison, divided now by $|z_j|$,
would give $(y-w)\cdot e\ge0$ for all interior $w$, a contradiction
at $w=y+\lambda e$.
\end{proof}

\proofstep{Reduction to the small-asymmetry regime.}
The translation balance $\int_K\nabla g=0$ follows by differentiating
$\int_K g(x+a)\dd x$ at its minimum $a=0$, using the local Lipschitz
bound and almost everywhere differentiability. Thus the product
coupling divided by $v$ has zero correlation, and
\[
 P(E)\le \Gamma(E)+P(K)+R_g(K,K).
\]
The gap is nonnegative by bounded comparison and
Lemma~\ref{lem:sh-transfer}. If a sequence had $\Gamma(E_j)\to0$
and $\alpha_K(E_j)\ge\epsilon>0$, take the replacements in the
proof of that lemma with gap increase and symmetric difference at
most $1/j$. The bounded replacements have uniformly bounded
perimeters. Select graphs with losses below their gaps plus $1/j$
and $\zeta_0\le1/j$. Lemma~\ref{lem:sh-align} contradicts the
lower bound on the asymmetry. Consequently the infimum of the gap
is positive on every nonempty class $\alpha_K\ge\epsilon>0$.
Since $\alpha_K\le2v$, on each such class this already gives a
positive quadratic coefficient.

If \eqref{eq:sh-goal} fails, it fails on bounded targets by
Lemma~\ref{lem:sh-transfer}. For $\epsilon_j=1/(j+1)$ choose
bounded finite-perimeter targets and graphs with
\begin{equation}\label{eq:sh-bad}
 0<\alpha_j=\alpha_K(E_j)<\epsilon_j,\qquad
 \eta_j=\epsilon_j\alpha_j^2,\quad
 \Gamma(E_j)<\eta_j,\quad 0\le \D_j<\eta_j,\quad
 \zeta_{0,j}\le\eta_j .
\end{equation}
Indeed for each $j$ choose the ratio $\Gamma/\alpha_K^2$ smaller
than $\epsilon_j$ and than the positive bound on
$\alpha_K\ge\epsilon_j$ just proved. Apply Lemma~\ref{lem:sh-align}
again to these actual graphs. All subsequent constants are uniform
on this subsequence. We may discard any finite initial segment and
often suppress $j$.

\subsection{Truncated displacement}

\proofstep{A weak derivative estimate on the target.}
Use the aligned target $\widehat E=E-t$, writing
$\widehat X(y)=T(q(y+t))$ there. Let $K_0=\{d_K\le-\omega\}$
for a small fixed $\omega>0$ to be chosen below. Take open bounded
convex sets
\[
 K_0\subset \Omega_0\Subset \Omega_1\Subset \Omega_2\Subset\inter K,
\]
for example the strict inner levels at depths
$\omega/2,\omega/4,\omega/8$. Choose $\omega$ smaller than an
inradius of $K$. For all sufficiently large indices $K_0\subset S$
and $Y(x)-t\in \Omega_0$ a.e.\ on $K_0$ by Lemma~\ref{lem:sh-align}.
On $\overline \Omega_2$ all inverse subgradients at $y+t$ are bounded
uniformly. Consequently $1-|Z(q(y+t))|$ has a positive lower bound
there. The other required uniform estimate follows from
\eqref{eq:sh-rel}. In the aligned variables, writing
$\widehat J(y)=J(\widehat X(y))$ on $\widehat E$, we have
\begin{equation}\label{eq:sh-j}
 I(y+t)\le C(1+\widehat J(y)),\qquad
 \int_{\widehat E}\widehat J\dd y=\int_S J\dd x\le \D.
\end{equation}
Here $J$ denotes a measurable representative. Both the target margin
and the source trace bound are essential. The former controls a
boundary term, the latter controls the part of the inverse Hessian
which is absolutely continuous.

Consider the zero extension
$\mathcal{X}_0(y)=\ind_{\widehat E}(y)(y-\widehat X(y))$.
We claim that, for $f\in C^1_c(\Omega_1)$, $|f|\le1$, and unit vectors
$e,w$,
\begin{equation}\label{eq:sh-weak}
 \left|\int_{\R^n}\partial_e f\,(\mathcal{X}_0\cdot w)\dd y\right|
 \le C\D+\tfrac12\int_{\R^n} f^2\dd y .
\end{equation}
Cover $\overline \Omega_1$ by finitely many of the smaller balls in
Lemma~\ref{lem:weak-inverse} with the larger balls in $\Omega_2$.
On each patch use the lemma in the original coordinates $y+t$
with the vector parameter there equal to $t$, and translate the test
by $t$ as well. The vector being paired is then
$\widehat X(y)-y$. The radius parameter $R'$ in that lemma need
only bound $|y|$ on the patch, so it is independent of the shift.
The term involving $D_{\rm inv}$ accounts for the boundary across
which we extend by zero.

For a test supported in a single patch, \eqref{eq:weak-local} and
\eqref{eq:sh-j} bound the absolute pairing by
\[
 C\|f\|_\infty D_{\rm inv}
 + C\int_{\widehat E}|f|(\sqrt{\widehat J}+\sqrt{\widehat J I(y+t)})\dd y
 \le C\D+C\int_{\widehat E}|f|\sqrt{\widehat J}\dd y .
\]
Use $C|f|\sqrt{\widehat J}\le f^2/2+C^2\widehat J/2$. Sum the result for the tests
$f\chi_k$ of a fixed nonnegative smooth partition of unity
subordinate to the patches. Their derivatives sum to $\partial_e f$
and $\sum_k\chi_k^2\le1$ on the support. This proves
\eqref{eq:sh-weak} including across $\partial\widehat E$.

\begin{lemma}[Mixed Poincar\'e estimate]\label{lem:sh-mixed}
Let $\Omega\subset B_R$ be a convex open set of positive volume, and
$\mathcal{X}$ a smooth vector field bounded by $b$ there. For
$m(s)=\min(s^2,s)$, $s\ge0$, there exists $a$, $|a|\le b$, with
\begin{equation}\label{eq:sh-mixed}
 \int_\Omega |\mathcal{X}-a|^2\dd y
 \le 4\cdot 2^n(R^2+4bR)\int_\Omega m(\|D\mathcal{X}\|)\dd y .
\end{equation}
\end{lemma}

\begin{proof}
Take $x,y\in \Omega$, $z_t=(1-t/2)x+(t/2)y$ for $0\le t\le1$.
With $l=|\mathcal{X}(x)-\mathcal{X}(z_1)|\le2b$, integration along this half
segment gives $l\le R\int_0^1\|D\mathcal{X}(z_t)\|\dd t$.
For $s\le1$ use $2lRs\le l^2+R^2s^2$, and for $s>1$ use
$2lRs\le4bRs$. Multiplying the integrated inequality by $2l$
and subtracting $l^2$ gives
\[
 l^2\le(R^2+4bR)\int_0^1m(\|D\mathcal{X}(z_t)\|)\dd t.
\]
At each $t$ the affine map $x\mapsto z_t$ has Jacobian at least
$2^{-n}$ and maps $\Omega$ into $\Omega$. Integrate in $x,y$, obtaining an
upper bound $2^n(R^2+4bR)|\Omega|\int_\Omega m(\|D\mathcal{X}\|)$ for the integral
of $l^2$. The other half segment has the same bound. The square
of the full difference is at most twice the sum of the two squares.
Some $y\in \Omega$ has $\int_\Omega|\mathcal{X}(x)-\mathcal{X}(y)|^2\dd x$ at most its average
over $y$ and $a=\mathcal{X}(y)$ works.
\end{proof}

\proofstep{Recovering a single centre.}
The weak estimate gives only a linear cost for large gradients. To
use it without differentiating a nonsmooth map, take a smooth
nonnegative probability kernel of small radius $\epsilon$ and set
$\mathcal{X}_\epsilon=\mathcal{X}_0*\varphi_\epsilon$. Its values on a fixed neighbourhood
of $\overline \Omega_0$ are uniformly bounded since $\mathcal{X}_0$ is bounded on
$\Omega_1$. Fix $0\le\chi\le1$ smooth with compact support in $\Omega_1$,
equal to one near $\overline \Omega_0$. For $\epsilon$ below the distance
from this support to $\Omega_1^c$, \eqref{eq:sh-weak} continues to hold
with $\mathcal{X}_\epsilon$ in place of $\mathcal{X}_0$ for tests supported in
$\supp\chi$. This follows by integrating the same inequality for
translated tests against the mollifier. For
$h=\partial_e \mathcal{X}_\epsilon\cdot w$ use
$f=\chi h/\sqrt{1+h^2}$. Integration by parts in the whole space
gives
\[
 \int fh\le C\D+\tfrac12\int f^2,\qquad
 f^2\le fh,\quad m(|h|)\le2fh\text{ on }\Omega_0.
\]
Since $fh\ge0$ everywhere, $\int_{\Omega_0}m(|h|)\le4C\D$.
The operator norm is bounded by $n$ times the largest absolute
matrix entry, and $m(ns)\le n^2m(s)$. Summing the entry estimates
gives $\int_{\Omega_0}m(\|D\mathcal{X}_\epsilon\|)\le C'\D$.

Apply Lemma~\ref{lem:sh-mixed} on $\Omega_0$ and extract a convergent
subsequence of its bounded centres as $\epsilon\downarrow0$ for
this fixed graph. Almost everywhere convergence of $\mathcal{X}_\epsilon$
to $\mathcal{X}_0$ and Fatou's lemma give a single $a$ with
$\int_{\Omega_0}|\mathcal{X}_0-a|^2\le C\D$. Restricting to the target we have
proved
\begin{equation}\label{eq:sh-Q}
 Q_0=\int_{\Omega_0\cap\widehat E}|y-\widehat X(y)-a|^2\dd y\le C\D.
\end{equation}
The vector $a$ is constant throughout the core.

\proofstep{A field with positive divergence in the collar.}
Consider on slope space the field
\[
 \mathcal{V}(z)=-z/W(z)^3=-\ell(z)^2Z(z),\qquad
 D_0(x)=\Div_x \mathcal{V}(p(x)).
\]
The field tends to zero at large slope. Its derivative has a
positive radial term, which will dominate near the boundary.
In fact
\[
 D\mathcal{V}(z)=\ell^3(3Z\otimes Z-\Id),\qquad
 D_0=2\ell^3 Z\cdot GZ-\ell^2\tr(B_pG)
\]
with $Z,\ell$ on the right evaluated at $p$.
Since $\ell^3\tr G\le\tr(B_pG)\le M_1$, $|D_0|\le4M_1$.
Also \eqref{eq:sh-metric} gives
\[
 \ell^3 Z\cdot GZ\ge
 \frac{\ell^3}{s}\big(|Z|^2+(p\cdot Z)^2\big)
 =\frac{|Z|^2}{sW(p)}\ge\frac{1-\ell^2}{M}.
\]
Consequently $D_0\ge1/M$ as soon as $(2+MM_1)\ell^2\le1$.

To obtain this condition outside $K_0$, take $x\in S$ with
$d_K(x)>-\omega$, and let $e$ maximize the signed support
formula at $x$ for $K$. For all $z\in S$ one has
$e\cdot(z-x)\le\omega+\zeta$. Write $x=\sum\theta_i z_i$ in an
optimal representation for the envelope of $S$, with all $z_i$
on $\partial S$. Then
\[
 s^2-\delta^2=\sum_i\theta_i |z_i-x|^2.
\]
Choose $z_*\in\partial S$ supporting $S$ in direction $e$. Replacing
$x$ by $z_*$ in the sum of squares can only increase it. By
\eqref{eq:sh-chord}, the resulting sum is at most
$\kappa^{-1}e\cdot(z_*-x)\le(\omega+\zeta)/\kappa$.
Thus $\ell^2\le s^2/r_0^2\le(\delta^2+(\omega+\zeta)/\kappa)/r_0^2$.
Choose $\omega$ small enough once and then take sufficiently large
indices. We have shown
\begin{equation}\label{eq:sh-collar-sign}
 |D_0|\le C_{\rm div}=4M_1,\qquad D_0\ge b_0=1/M
 \quad\text{off }K_0
\end{equation}
where the first estimate holds throughout $S$, both estimates being
understood almost everywhere.

\proofstep{Testing the displacement in the collar.}
Write
\[
 w_a(z)=\frac{|z-a|^2}{1+|z-a|^2},\quad
 w(x)=w_a(Y(x)-t-x),\quad A_0=\int_S w\dd x.
\]
We shall prove
\begin{equation}\label{eq:sh-wgt}
 \left|\int_S w D_0\dd x\right|\le C(\D+\sqrt{\D A_0}) .
\end{equation}
The cutoff in slope space used in Lemma~\ref{lem:sh-interior}
would destroy the positive divergence just established. To avoid
it we first construct an inverse whose derivative decays for large
slopes. By \eqref{eq:sh-strong},
$|x-x'|\le2s(x)|p(x)-p(x')|$. Since $W$ is 1-Lipschitz, the map
$p(x)\mapsto W(p(x))x$ has Lipschitz constant at most $2M+R_0$.
Extend it coordinate by coordinate to a map $T_*$ of uniformly
bounded Lipschitz constant. At the centre $x_0$ of the common
inball, $|p(x_0)|$ is bounded, so $|T_*(z)|\le CW(z)$ for all $z$.
Set $T_1=\ell T_*$. It satisfies $T_1(p(x))=x$ and
$\|DT_1(z)\|\le C\ell(z)$ a.e., since $D\ell=-\ell^2Z^\top$.
The same bounds hold with an enlarged common constant when $T_*$
is first mollified at radii at most one. On the graph,
$DT_1(p)=G^{-1}$ a.e.\ by the same differentiation argument as for
$T$.

Use \eqref{eq:sh-comp} with
$\Xi(y,z)=w_a(y-t-T_1(z))\mathcal{V}(z)$.
We check its hypotheses before passing from the smooth
approximations of $T_*$ to $T_*$ itself. One has
$|\mathcal{V}|\le\ell^2\le2(1-|Z|)$,
$\|D\mathcal{V}\|\le 2\ell^3$, and $|Dw_a|\le2\sqrt{w_a}\le2$.
Thus $|\Div_y \Xi|\le2$ and $\|D_z \Xi\|\le C\ell^3$.
For every symmetric $Q\ge0$,
$|\tr(D_z\Xi Q)|\le C\ell^3\tr Q\le C\tr(B_zQ)$.
The constants are independent of $a,t$ and the smoothing radius.
Pass to the limit by absolute continuity of $q_\#\mu_E$ as in the
interior test, then change variables to $S$. We obtain
\[
 \left|\int_S
 \big\{w\tr(D\mathcal{V}(p)U)+Dw_a(Y-t-x)(\Id-N)\mathcal{V}(p)\big\}\dd x
 \right|\le C D_{\rm inv}.
\]

Let $\rho_Q=\|\mathbf{Q}-\Id\|$ with $\mathbf{Q}$ as in \eqref{eq:sh-rel}. For any vector
$\xi$,
$|\xi\cdot(U-G)\xi|\le \rho_Q\,\xi\cdot G\xi$.
Testing this with $Z$ and with an orthonormal basis gives
\[
 |\tr(D\mathcal{V}(p)(U-G))|
 \le \rho_Q\ell^3(3Z\cdot GZ+\tr G)\le4M_1 \rho_Q.
\]
In addition
\[
 |(\Id-N)\mathcal{V}(p)|\le\sqrt M\,\rho_Q\,|G^{1/2}\mathcal{V}(p)|
 \le\sqrt{M M_1}\,\rho_Q,
\]
because $\ell^4 Z\cdot GZ\le M_1$. This controls the particular
direction needed in the test even if $G$ has large condition
number. Subtracting $wD_0$ in the integrand costs at most
$C\sqrt w(\sqrt J+J)$ pointwise. Cauchy--Schwarz for the square
root and $w\le1$ for the linear term give \eqref{eq:sh-wgt}.

\proofstep{One shift for the whole source.}
The image of $K_0$ lies in the aligned core $\Omega_0$ a.e., so by
\eqref{eq:sh-Q} and the inverse identity $\int_{K_0}w\le Q_0$.
Apply \eqref{eq:sh-collar-sign} on $S\setminus K_0$ to find
\[
 b_0 A_0\le \int_S wD_0+(b_0+C_{\rm div})Q_0
 \le C(\D+\sqrt{\D A_0}) .
\]
Use $C\sqrt{\D A_0}\le b_0 A_0/2+C^2\D/(2b_0)$ and absorb. Since
$\min(1,r^2)\le2r^2/(1+r^2)$, we have proved the bound at the
shift $t+a$. In fact there is $u$ such that
\begin{equation}\label{eq:sh-T}
 \mathcal T(u)=\min_{z\in\R^n}\mathcal T(z)\le C\D,\qquad
 \mathcal T(z)=\int_S\min\{1,|Y(x)-x-z|^2\}\dd x .
\end{equation}
For each fixed graph $\mathcal T$ is continuous by dominated
convergence and equals $v$ outside a sufficiently large ball by
boundedness of the two sets. Thus the minimum is attained. We keep
this same $u$ for all subsequent tests.

\subsection{The exterior first moment}

Put $h(y)=\min(1,\max(0,d_S(y-u)))$. On the graph,
$h(Y(x))\le a_*(x):=\min(1,|Y(x)-x-u|)$ by the Lipschitz bound
on $d_S$ and $d_S(x)\le0$. Therefore $\int_E h^2\le\mathcal T(u)$.
The missing estimate is $\int_E h\le C\eta_j$. We begin by showing
what a failure would imply.

\begin{lemma}[Outer shell and flux]\label{lem:sh-shell}
If $K$ contains a ball of radius $0<r\le1$, then
\begin{equation}\label{eq:sh-shell}
 r\alpha_j^2\le 24nv\left(\int_E h\dd y+v\eta_j\right).
\end{equation}
For any fixed $L>0$ and sufficiently large $j$ there exists a
$C^1$ field $\Psi_h$ with $|\Psi_h|\le h^2$ and
$\int_E\Div \Psi_h\dd y>L\eta_j$.
\end{lemma}

\begin{proof}
Let $m_0=|E\setminus(K+u)|$. Then $\alpha_j\le2m_0$. We have
$m_0>0$ by \eqref{eq:sh-bad}. For $\theta=m_0/(3nv)$ the outer $\theta r$
neighbourhood of $K$ lies in its dilation of factor $1+\theta$
about the inball centre. Indeed $K+\theta\overline B_r$ is contained
in this dilation by convexity. The excess volume is bounded by
\[
 ((1+\theta)^n-1)v\le \frac{n\theta}{1-n\theta}v\le m_0/2 ,
\]
using the binomial series bound and $n\theta\le1/3$. Hence on a
subset of $E$ of volume at least $m_0/2$, the truncated positive
part of $d_K(y-u)$ is at least $\theta r$. Its integral is
at least $m_0^2r/(6nv)$. By the outer inclusion in
\eqref{eq:sh-collar}, $h_S(e)\le h_K(e)+\eta_j$ for every support
direction $e$, so that the same truncated height relative to $K$
is at most $h+\eta_j$. This proves \eqref{eq:sh-shell}.

Now suppose all fields as in the lemma have flux at most $b$.
We show that $\int_E h\le Cb+\int_E h^2$ with a uniform constant.
Let $F_\epsilon$ be a smooth convex 1-Lipschitz minorant of
$d_S$, within $2\epsilon$ uniformly, obtained by convolution at
radius $\epsilon$ and subtraction of $\epsilon$. Choose a nondecreasing
$C^1$ function $\theta_0$ with
\[
 0\le\theta_0(s)\le\min(1,(s_+)^2),\qquad
 \theta_0'(s)\ge c s\quad(0<s<1).
\]
For example take $\theta_0(s)=(s_+)^2/(1+(s_+)^2)$ with $c=1/2$.
Take $0<a<1/3$, set $\epsilon=a/2$ and let $\chi_a$ be a
nondecreasing smooth cutoff that is zero up to $a$ and one from
$2a$ onwards. For $\theta=\chi_a\theta_0$ use
\[
 \Psi_h(y)=\theta(F_\epsilon(y-u))\nabla F_\epsilon(y-u).
\]
The bound $|\Psi_h|\le h^2$ follows from the minorant property, and
\[
 \Div \Psi_h=\theta'(F_\epsilon)|\nabla F_\epsilon|^2+
                 \theta(F_\epsilon)\Delta F_\epsilon .
\]
Both summands are nonnegative. Where $0<F_\epsilon(z)<1$,
$|z|\le R_0+1+2\epsilon$. Convexity and
$F_\epsilon(x_0)\le-r_0$ imply
$\nabla F_\epsilon(z)\cdot(z-x_0)\ge r_0$, a uniform gradient
lower bound for $\epsilon\le1$. On the strip $3a<h<1$ we have
$h\ge F_\epsilon(y-u)\ge h-a>2a$, so $\theta'=\theta_0'$ there
and $\Div \Psi_h\ge c' h$ with $c'>0$ independent of $a$. The part
where $h\le3a$ costs at most $3av$, and on $h=1$ we have $h=h^2$.
Thus
\[
 \int_E h\dd y\le 3av+(c')^{-1}b+\int_E h^2\dd y .
\]
Let $a$ decrease to zero. Taking $b=L\eta_j$ would contradict
\eqref{eq:sh-shell}, since $\int_Eh^2\le C\D_j$ and
$\eta_j/\alpha_j^2\to0$.
\end{proof}

\subsection{Extending a signed height to slope space}

We seek a bound on the flux of every $\Psi_h$ in Lemma~\ref{lem:sh-shell}.
The available perimeter test $Z(q)$ is already close to unit length
when $|q|$ is large. We can make room for $\Psi_h$ by decreasing its
coefficient. The decrease should be quadratic in the displacement,
so its derivative also pays a factor of the displacement. To do
this we compare two signed heights, one at $y$ and one at the
source point corresponding to $q(y)$. The second height must be
defined and differentiable in the slope variable for use in
perimeter tests. The construction that follows controls its
derivative even where the inverse matrix is large.

\proofstep{A smooth truncation of signed support.}
Choose a smooth $0\le\chi\le1$ supported in $(-r_*/4,2)$ and equal
to one on $[0,1]$. Set
\[
 \theta(t)=\int_0^t\chi(a)\dd a,\qquad
 \tau(y)=\theta(d_S(y-u)).
\]
Then $h^2\le\tau^2$ and $\tau\le0$ on $S+u$. We claim that
$\tau$ is $C^1$ with
\begin{equation}\label{eq:sh-tau}
 |\tau(y)-\tau(y')|+|D\tau(y)-D\tau(y')|
 \le C\min\{1,|y-y'|\}.
\end{equation}
Indeed, let $t_i=d_S(z_i)\ge-r_*/4$, and let $e_i$ be a
maximizing unit direction. Then $b_i=z_i-t_i e_i$ lies in the
support face with normal $e_i$. For $t_i\le0$ use
$\overline B_{-t_i}(z_i)\subset S$ and equality in that direction.
For $t_i>0$ the support inequalities give
$z_i\in S+t_i\overline B_1$, and equality in direction $e_i$
forces the ball summand to be $t_i e_i$. The two inner balls
centred at $b_i-r_*e_i$ lie in $S$. Testing each in the other
support direction and adding yields
\[
 (b_1-b_2)\cdot(e_1-e_2)\ge r_*|e_1-e_2|^2.
\]
Putting $z_i=b_i+t_i e_i$ back in gives
\[
 (z_1-z_2)\cdot(e_1-e_2)\ge
 \big(r_*+(t_1+t_2)/2\big)|e_1-e_2|^2 .
\]
This proves uniqueness and a common Lipschitz bound on the normals.
The increment of $d_S$ is bounded between the scalar products
of the increment in position with those two normals. Thus wherever
$d_S>-r_*/4$ its gradient is that maximizing direction.
Multiplication by $\chi(d_S)$ gives the gradient of the
truncation, which extends by zero into the deeper region. Across the
cut use the Lipschitz bound on $\chi\circ d_S$ and the vanishing
of $\chi$ there. Boundedness gives the large-distance part of
\eqref{eq:sh-tau}.

\proofstep{The relevant distance on slopes.}
The map $z\mapsto(Z(z),\ell(z))$ identifies the slope space with
the upper open hemisphere. Measure the distance of two lifted
points by
\[
 d_*(z,z')=|Z(z)-Z(z')|+|\ell(z)-\ell(z')|.
\]
This is a metric because the map is injective. Write
$f(x)=-\tau(x+u)$ for $x\in\inter S$. We show that
\begin{equation}\label{eq:sh-lift}
 0\le f(x)\le C\ell(p)^2,\qquad
 f(x)-f(x')\le C\ell(p)d_*(p,p')
\end{equation}
where $p=p(x)$ and $p'=p(x')$.
Use $s,s'$ similarly, and abbreviate $Z=Z(p)$ and $\ell=\ell(p)$
for the next estimates. Equations \eqref{eq:sh-height} and
\eqref{eq:sh-sec} imply
\[
 |x'-x|^2+(s'-s)^2
 \le 2M\big[Z\cdot(x-x')+\ell(s-s')\big].
\]
The bracket is nonnegative, which justifies using the upper bound
$M$. Interchanging the points and adding, then dividing by the
length of the lifted position difference if nonzero, gives
\begin{equation}\label{eq:sh-lifted-position}
 \sqrt{|x'-x|^2+(s'-s)^2}\le M d_*(p,p').
\end{equation}
The one-sided bound also gives, for every $w\in S$,
\begin{equation}\label{eq:sh-flat}
 Z\cdot(w-x)\le\ell(s-s(w))\le M\ell^2 .
\end{equation}

Let $b=-d_S(x)$ and choose any maximizing support direction $e$
at $x$. The ball of radius $b$ about $x$ lies in $S$. Taking
$w=x+bZ$ in \eqref{eq:sh-flat} gives $b|Z|^2\le M\ell^2$, hence
$b\le(M+2R_0)\ell^2$ since $|Z|^2+\ell^2=1$ and $b\le2R_0$.
This bounds $f(x)$ as well. To estimate the tilt, take instead
\[
 w=x+\tfrac12 r_*(Z-e).
\]
For $b\ge r_*$ the depth ball contains this point. For $b<r_*$
the inner rolling ball at $x+be$ contains it, because
$|w-(x+(b-r_*)e)|\le r_*/2+|r_*/2-b|\le r_*$. Thus
\[
 |e-Z|^2=\ell^2+2Z\cdot(Z-e)\le(1+4M/r_*)\ell^2.
\]
When $d_*(p,p')\le\ell$, the same tilt estimate at $x'$ and
$\ell(p')\le2\ell$ give $|e'-Z|\le C\ell$. Therefore
\[
 d_S(x')-d_S(x)
 \le e'\cdot(x'-x)
 \le \ell(s-s')+C\ell|x'-x|\le C'\ell d_*(p,p')
\]
by \eqref{eq:sh-lifted-position}. Apply the nondecreasing,
1-Lipschitz $\theta$. When $d_*(p,p')\ge\ell$, the upper bound on
$f(x)$ alone suffices. This proves \eqref{eq:sh-lift}.

\begin{lemma}[Extension with directional bounds]\label{lem:sh-cones}
There is a Lipschitz function $\sigma$ on $\R^n$ with
$\sigma(p(x))=\tau(x+u)$ for $x\in\inter S$ and
\begin{equation}\label{eq:sh-sigma}
 |\sigma(z)|\le A\ell(z)^2,\qquad
 |D\sigma(z)w|\le A\ell(z)^2
       \sqrt{|w|^2-(Z(z)\cdot w)^2}
\end{equation}
at every $z$ for the value and almost every $z$ for the derivative,
simultaneously for all $w$. Its smooth mollifications at radii at
most one satisfy the same two bounds with a common $A$.
\end{lemma}

\begin{proof}
Fix the common constant $C$ in \eqref{eq:sh-lift}. Define
\[
 -\sigma(z)=\sup_{x\in\inter S}
 \big(f(x)-2C\ell(p(x))d_*(p(x),z)\big)_+ .
\]
At $z=p(x')$ the term with $x=x'$ equals $f(x')$ and no term
exceeds it by \eqref{eq:sh-lift}. The cone from $p=p(x)$ is
positive at $z$ only if $d_*(p,z)<\ell(p)/2$, which implies
$\ell(p)\le2\ell(z)$. Thus its value is at most $4C\ell(z)^2$.
Also its decrease in moving to $z'$ is at most
$4C\ell(z)d_*(z,z')$ by the triangle inequality. Taking suprema
and interchanging $z,z'$ gives
\[
 |\sigma(z)-\sigma(z')|\le
 4C\max\{\ell(z),\ell(z')\}d_*(z,z').
\]
The differential of the lift has squared Euclidean length
\[
 |DZ(z)w|^2+|D\ell(z)w|^2
 =\ell(z)^2\big(|w|^2-(Z(z)\cdot w)^2\big),
\]
as is seen by inserting $D\ell(z)w=-\ell(z)^2 Z(z)\cdot w$.
This proves Euclidean Lipschitz continuity and, at differentiability
points, \eqref{eq:sh-sigma} with a fixed enlargement of the constant.

To check the directional estimate after convolution, the square
of its weight on $w$ is
\[
 \ell(z)^6\big(|w|^2+|z\wedge w|^2\big),\qquad
 |z\wedge w|^2=|z|^2|w|^2-(z\cdot w)^2 .
\]
For $|z-z'|\le1$ we have $\ell(z')\le2\ell(z)$ and
$|z'\wedge w|\le|z\wedge w|+|w|$. Thus the unsquared weight
increases by at most a factor $16$. The gradient of a mollification
is the average of the weak gradient, so the same directional bound
holds with this enlargement. The value bound is preserved within
a factor four. At almost every slope the values and gradients
converge to those of $\sigma$ as the radius tends to zero.
\end{proof}

\subsection{The perimeter test and cancellation on the graph}

Enlarge $A\ge1$ in Lemma~\ref{lem:sh-cones} so that
$|\tau|,|D\tau|\le A$. We first record the matrix consequence
of the directional bound. At each differentiability point and for
every positive semidefinite symmetric $Q$,
\begin{equation}\label{eq:sh-weight}
 |D\sigma(z)QZ(z)|\le A\tr(B_z Q).
\end{equation}
Indeed, by spectral decomposition and the triangle inequality it
suffices to take $Q=w\otimes w$. Writing $Z=Z(z)$, $\ell=\ell(z)$,
the left side is bounded by
\[
 A\ell^2 |w\cdot Z|\sqrt{|w|^2-(w\cdot Z)^2}
 \le A\ell\big(|w|^2-(w\cdot Z)^2\big).
\]
The last inequality uses $\ell^2|w\cdot Z|^2\le
\ell^2|w|^2\le |w|^2-(w\cdot Z)^2$. This argument applies also
to all the mollifications of $\sigma$.

\proofstep{Admissibility.}
Fix any $C^1$ field $\Psi_h$ with $|\Psi_h|\le h^2$. For a trial slope $z$
let $\Delta_\tau=\tau(y)-\sigma(z)$ and use the vector
\begin{equation}\label{eq:sh-test}
 \frac{\Psi_h(y)+(8A^2-\Delta_\tau^2)Z(z)}{8A^2}.
\end{equation}
The choice of the constant can be checked directly. Write
$r=|Z(z)|$. We have $\Delta_\tau^2\le4A^2$ and $|\sigma(z)|\le A(1-r^2)$.
Since $|\Psi_h|\le\tau^2$,
\begin{align*}
 |\Psi_h|-r\Delta_\tau^2
 &\le (1-r)\tau^2+2r|\tau\sigma|-r\sigma^2\\
 &\le A^2(1-r)+2r A^2(1-r^2)\le5A^2(1-r).
\end{align*}
Consequently $|\Psi_h|+(8A^2-\Delta_\tau^2)r\le8A^2$ and the test has norm at
most one. In particular the quadratic decay of the extended
height supplies just the factor needed as $r$ approaches one.

\proofstep{Differentiation and passage to the limit.}
Initially replace $\sigma$ by a smooth mollification, and use
$z=q_i(y)$, the gradient of the smoothed inverse potential.
The same norm computation applies. Multiply the field by a
compactly supported smooth cutoff in $[0,1]$ equal to one on a
neighbourhood of the bounded target. With $Q=Dq_i(y)$ and
$I_Q=\tr(B_z Q)$, the divergence of the numerator on $E$ is
\[
 \Div \Psi_h+8A^2 I_Q-L_\tau(y,z,Q),\qquad
 L_\tau(y,z,Q)=\Delta_\tau^2 I_Q+
  2\Delta_\tau\big(D\tau(y)Z(z)-D\sigma(z)QZ(z)\big).
\]
Here the term in parentheses is the derivative of $\Delta_\tau$ in the
direction $Z(z)$, with the slope evaluated along $q_i$.
Equation \eqref{eq:sh-weight} gives
\[
 |L_\tau(y,z,Q)|\le4A^2 I_Q+4A^2(1+I_Q).
\]
Thus the perimeter bound can be written with a nonnegative
integrand on the left,
\[
 \int_E \big(8A^2 I_Q+4A^2-L_\tau(y,z,Q)\big)\dd y
 \le 8A^2P(E)+4A^2 v-\int_E\Div \Psi_h\dd y .
\]
With the slope mollification fixed, Fatou's lemma permits passage
to $z=q(y)$ and $Q=U(y)$ at Alexandrov points of $\psi$.
A second application removes the smoothing of $\sigma$, since
$q_\#\mu_E$ is absolutely continuous and the value and gradient
converge at almost every slope. Now $I_Q=I\in L^1(E)$, and the
bound on $L_\tau$ proves its integrability as well. Subtracting the
finite common terms yields
\begin{equation}\label{eq:sh-flux}
 \int_E\Div \Psi_h\dd y
 \le 8A^2 D_{\rm inv}+\int_E L_\tau(y,q(y),U(y))\dd y .
\end{equation}
The argument has only used pointwise convergence of the smoothed
Hessians at almost every point. An assertion of convergence of their
integrals would require additional justification.

\proofstep{The cancellation.}
At paired points $y=Y(x)$, $z=p(x)$, we have
\[
 \Delta_\tau=\tau(y)-\tau(x+u),\qquad D\sigma(p)G=D\tau(x+u).
\]
For the derivative identity, differentiate
$\sigma(p(x))=\tau(x+u)$ on the open interior, using
$p_\#\mu_S\ll\dd x$ for the differentiability of $\sigma$ at $p$.
Thus $|\Delta_\tau|\le Ca_*(x)$ by \eqref{eq:sh-tau}, and
\[
 D\tau(y)Z-D\sigma(p)UZ
  =\big(D\tau(y)-D\tau(x+u)\big)Z-D\sigma(p)(U-G)Z .
\]
The first term is bounded by $Ca_*(x)$. For the second we must
avoid estimating $U-G$ in the unweighted operator norm near the
boundary. Put $\rho_Q=\|\mathbf{Q}-\Id\|$ with $\mathbf{Q}=G^{-1/2}UG^{-1/2}$ as
in \eqref{eq:sh-rel}. Both matrices
$Q_\pm=\rho_Q G\pm(U-G)$ are positive semidefinite by conjugation.
Use \eqref{eq:sh-weight} on each and take the half difference to get
\begin{align*}
 |D\sigma(p)(U-G)Z|
 &\le \tfrac A2\tr\big(B_p(Q_++Q_-)\big)\\
 &=A\rho_Q\tr(B_pG)\le C(\sqrt J+J)
\end{align*}
by \eqref{eq:sh-tr} and \eqref{eq:sh-rel}. Since the latter also
bounds $I(Y)$ by $C(1+J)$,
\begin{align*}
 |L_\tau(Y,p,U(Y))|
 &\le C\left(a_*^2(1+J)+a_*(a_*+\sqrt J+J)\right)\\
 &\le C'(a_*^2+J),
\end{align*}
using $a_*\le1$ and $2a_*\sqrt J\le a_*^2+J$.
Change variables in \eqref{eq:sh-flux} and apply
\eqref{eq:sh-defect} and \eqref{eq:sh-T}. This gives
\[
 \int_E\Div \Psi_h\dd y\le C\big(\D+\mathcal T(u)\big)\le C'\eta_j .
\]
The constant is independent of $\Psi_h$ and $j$. Lemma~\ref{lem:sh-shell}
with any fixed $L>C'$ contradicts this for large $j$.
This rules out \eqref{eq:sh-bad}, proving \eqref{eq:sh-goal}
first on bounded competitors and then by Lemma~\ref{lem:sh-transfer}
on all targets with finite perimeter and first moment.
Equation \eqref{eq:sh-energy} gives the asserted additive energy
bound with the same coefficient.

\subsection{Why a smaller power fails}

Fix two orthogonal unit vectors $e,f$ and write
\[
 A_t x=x+t(f\cdot x)e,\qquad K_t=A_tK .
\]
The shear has determinant one and inverse $A_{-t}$. In particular
$K_t$ is a convex body of volume $v$. Choose
$\overline B_r(x_0)\subset K\subset B_R$. For $|t|R<r$ put
$\lambda=|t|R/r$. Every point $x$ of
$(1-\lambda)K+\lambda x_0$ has its closed ball of radius
$\lambda r$ in $K$ by convexity. Since $|A_{-t}x-x|\le |t|R$,
that inner copy lies in $K\cap K_t$. Thus
\[
 |K_t\sym K|\le 2v(1-(1-\lambda)^n)\le 2nv\lambda .
\]

A lower bound must survive every choice of translation. To remove
the translation before estimating, consider
\[
 M_b(F)=\int_F\int_F b(x-y)\dd x\dd y .
\]
Here $b(z)$ is $(e\cdot z)(f\cdot z)$ clipped to
$[-16R^2,16R^2]$. This leaves all differences from $K_t$,
$|t|\le1$, unchanged because $K_t\subset B_{2R}$.
The expression $M_b$ is translation invariant. For two sets $F,F'$
of mass $v$, replace the first factor of $\ind_F(x)\ind_F(y)$
by $\ind_{F'}(x)$ and then the second by $\ind_{F'}(y)$. Each replacement
costs at most $v\|b\|_\infty|F\sym F'|$. On the other hand
\[
 M_b(K_t)-M_b(K)=t\int_K\int_K(f\cdot(x-y))^2\dd x\dd y ,
\]
since the shear preserves the $f$-component and adds $t$ times it
to the $e$-component. The integral is strictly positive since $K$
contains a ball. Taking $F'=K+a$ and infimizing over $a$ yields
\begin{equation}\label{eq:sh-shear}
 c_{\rm sh}|t|\le\alpha_K(K_t)\le |K_t\sym K|\le C|t|
\end{equation}
for small $|t|$, with $c_{\rm sh}>0$.

We next bound the energy by pairing the two opposite shears.
Let $\Psi_\pm$ be independent admissible perimeter fields for
$K_{\pm t}$. Their pullbacks
$A_{\pm t}^{-1}\Psi_\pm(A_{\pm t}x)$ have divergences
$(\Div \Psi_\pm)(A_{\pm t}x)$ by invariance of trace under conjugation.
For any unit vector $w$ their sum paired with $w$ is at most
\[
 |A_t^{-T}w|+|A_{-t}^{-T}w|
 \le2\sqrt{1+t^2(e\cdot w)^2}\le2+t^2 .
\]
Indeed $A_{\pm t}^{-T}w=w\mp t(e\cdot w)f$, so the cross terms
cancel in the sum of squares. Divide the sum of the pullbacks by
$2+t^2$ to obtain an admissible field on $K$. Integration and
the two independent suprema give
\[
 P(K_t)+P(K_{-t})\le(2+t^2)P(K).
\]

The potential also has a paired second-order bound, even where it
has no classical second derivative. Put $F_t(x)=g(A_t x)-g(x)$.
Changing variables in the second integral on the right gives
\[
 \int_{K_t}g+\int_{K_{-t}}g-2\int_Kg
   =\int_K F_t-\int_{K_{-t}}F_t .
\]
On $K\cup K_{-t}$ we have $|F_t|\le C|t|$ by the Lipschitz bound
on a fixed ball. The difference is supported on a symmetric
difference of volume $O(|t|)$ by \eqref{eq:sh-shear}, so its
absolute value is at most $Ct^2$. Adding the perimeter bound and
using minimality against $K_{-t}$ proves
\[
 \Gamma(K_t)\le\F_g(K_t)-\F_g(K)\le Ct^2 ,
\]
where the first inequality uses \eqref{eq:sh-energy} and
$\B_g\ge0$. For $0<p<2$ and $b,\varepsilon>0$ choose $t>0$ so
small that $Ct^2<b(c_{\rm sh}t)^p$ and
$|K_t\sym K|<\varepsilon$. By \eqref{eq:sh-shear} this body has
finite energy, $0<\alpha_K(K_t)\le |K_t\sym K|<\varepsilon$ and
$\Gamma(K_t)<b\alpha_K(K_t)^p$. This completes the proof of
Theorem~\ref{thm:shape}.

\section{An invertible map for the stationary problem}\label{sec:stationary-map}

We return to a smooth positively curved $K$ and a $C^2$ convex $g$
satisfying \eqref{eq:pressure}. They need not have been obtained by
minimization. We use $v=|K|$ and write $\Gamma_g(E)=\Gamma_{K,g}(E)$.
The construction has two steps. First we bound a supremum over plans.
Then we perturb the objective so that one plan with a sufficiently
large value is a graph in \emph{both} directions.

\subsection{Attainment under a first moment assumption}

\begin{lemma}\label{lem:maxlinear}
For any convex body $K$, finite convex $g$ and equal-volume target
$E$ of finite perimeter and first moment, the supremum in
\eqref{eq:gamma} is a maximum. Its value is
$P(E)-P(K)+R_g(K,E)-R_g(K,K)$, where
$R_g(K,E)=\sup_\pi\int\nabla g(x)\cdot y\dd\pi$.
\end{lemma}
\begin{proof}
The supporting inequality integrated against a self-coupling gives
$R_g(K,K)=\int_K\nabla g(x)\cdot x\dd x$, with equality for the
diagonal. The latter integral is fixed by the source marginal of
every plan to $E$. This proves the formula. Here the possible
discontinuity of the gradient requires some care.

Let $L$ bound the gradient on $K$ and choose $a_k$ continuous on
$K$ with $|a_k|\le L$ and $a_k\to\nabla g$ in $L^1(\mu_K)$.
For example take gradients of mollifications on a fixed larger ball,
using its Lipschitz constant for $L$. Let $b_M$ be radial projection
onto $\overline B_M$. For all couplings we have
\begin{align*}
 \left|\int \nabla g(x)\cdot y\dd\pi
           -\int a_k(x)\cdot b_M(y)\dd\pi\right|
 &\le L\int_{E\setminus B_M}|y|\dd y\\
 &\quad+M\int_K|\nabla g-a_k|\dd x .
\end{align*}
Choose $M$ first, then $k$. This proves continuity of the functional
as a uniform limit on the plan space of bounded continuous test
integrals. Compactness of the couplings gives attainment. Equivalently
one minimizes the nonnegative cost $L|y|-\nabla g(x)\cdot y$,
whose first term has a fixed finite integral.
\end{proof}

\subsection{Completing the potential away from the source}

For our stationary source the bounded comparison \eqref{eq:sa-qual}
gives $\Gamma_g(F)\ge0$ on every bounded target of volume $v$ and
finite perimeter. To spell out the reduction when $g$ is not
coercive, use the perimeter and volume part of Lemma~\ref{lem:tail}.
Retain the plan over the common part of $E,F$, and couple the freed
first marginal to the discarded tail $T$ by the normalized product.
The term involving only $x$ cancels. Since the added patch lies closer
to the origin than $T$, the change in linear work in absolute value is
at most $2L\int_T |y|\dd y$. Taking the supremum gives
\[
 0\le\Gamma_g(F)\le\Gamma_g(E)+\varepsilon+2L\int_T|y|\dd y .
\]
Letting the cut tend to infinity and the perimeter error tend to
zero proves $\Gamma_g(E)\ge0$ for the full first-moment class.
We did not integrate $g$ on an unbounded target.

Choose $A_0>\max_{x\in K}(|x|-g(x))$ and set
$h(x)=\max(g(x),|x|-A_0)$. This is a finite convex coercive function.
The strict inequality holds on an open neighbourhood of $K$ by
continuity. Thus $h=g$ there and $\Gamma_h(E)=\Gamma_g(E)$ for all
the targets under consideration. For every convex body $F$ of mass
$v$ the marginal calculation of \eqref{eq:sh-energy} is applicable
before minimality is known. It gives
\[
 \F_h(F)-\F_h(K)=\B_h(K,F)+\Gamma_h(F)\ge0 .
\]
Consequently $K$ is a convex-class minimizer for $h$. By
Section~\ref{sec:globaldrops} it minimizes globally. Theorem~\ref{thm:shape}
therefore gives $C>0$ such that for all targets in our class
\begin{equation}\label{eq:last-shape}
 \Gamma_g(E)=\Gamma_h(E)\ge C\alpha_K(E)^2 .
\end{equation}
Only the potential in the auxiliary minimization problem was changed.
In particular the constant is independent of the target.

\subsection{Realization with the same map in both bounds}

Fix $c=C/2$ with $C$ as in \eqref{eq:last-shape}. In the zero case
$\Gamma_g(E)=0$ we have $\alpha_K(E)=0$. Choose translates $K+a_j$
whose symmetric differences with $E$ tend to zero in measure.
If $|a_j|\to\infty$ along a subsequence then $|E\cap(K+a_j)|\to0$
by integrability of $\ind_E$, so the differences would have volume
tending to $2v$. Thus we can take a convergent subsequence,
$a_j\to a$. Continuity of translation in $L^1$ shows that $E=K+a$
modulo null sets.

For any coupling to $K+a$, the supporting inequality on $K$ gives
\[
 \int\nabla g(x)\cdot(y-a-x)\dd\pi
 \le\int(g(y-a)-g(x))\dd\pi=0.
\]
Translation attains equality. Since the two perimeters agree,
$\Gamma_g(K+a)=\int_K\nabla g\cdot a\dd x$. Reversing $a$ reverses
the sign, and the comparison \eqref{eq:sa-qual} gives nonnegativity
for both translates. Translation and its inverse thus work with
$D(Y)=0$.

Assume now that $\Gamma=\Gamma_g(E)>0$ and put $\theta_E=c\alpha_K(E)^2$.
We have $\theta_E\le\Gamma/2<\Gamma$. Set
\[
 C_{\rm mom}=1+\max_{x\in K}|x|\int_E|y|\dd y,\qquad
 \epsilon=\frac{\Gamma-\theta_E}{4C_{\rm mom}},\qquad
 p_\epsilon(x)=\nabla g(x)+\epsilon x.
\]
There exists a maximizer $\pi$ of $\int p_\epsilon(x)\cdot y\dd\pi$ by
the truncation argument of Lemma~\ref{lem:maxlinear}. Write $\pi_0$
for the corresponding unperturbed maximizer. Each correlation changes
by at most $\epsilon C_{\rm mom}$ when the score changes. Therefore
\begin{align*}
 \int\nabla g(x)\cdot y\dd\pi
 &\ge\int p_\epsilon(x)\cdot y\dd\pi-\epsilon C_{\rm mom}\\
 &\ge\int p_\epsilon(x)\cdot y\dd\pi_0-\epsilon C_{\rm mom}\\
 &\ge\int\nabla g(x)\cdot y\dd\pi_0-2\epsilon C_{\rm mom}.
\end{align*}
Adding the fixed perimeter and source terms bounds the original
remainder of $\pi$ from below by $(\Gamma+\theta_E)/2>\theta_E$. It is bounded
above by $\Gamma$ by definition.

\proofstep{Why the maximizer has an inverse.}
Convexity gives
\[
 (p_\epsilon(x)-p_\epsilon(x'))\cdot(x-x')\ge\epsilon |x-x'|^2 .
\]
By Cauchy--Schwarz the continuous map $p_\epsilon$ has an
$\epsilon^{-1}$-Lipschitz inverse $q_\epsilon$ on the compact set $p_\epsilon(K)$.
In particular $(p_\epsilon)_\#\mu_K$ is absolutely continuous. Indeed, $q_\epsilon$
maps Lebesgue null subsets of $p_\epsilon(K)$ to null sets by the Lipschitz
covering estimate. The lifted plan
$\eta=(p_\epsilon,\Id)_\#\pi$ maximizes $\int z\cdot y\dd\eta$ among couplings
of $(p_\epsilon)_\#\mu_K$ with $\mu_E$, since any improvement pulls back under
$(q_\epsilon,\Id)$.

Restrict $\eta$ to $\{|z|\le j,\ |y|\le j\}$ and call the result
$\eta_j$. This plan is optimal for its own marginals. A better plan
could replace $\eta_j$ in $\eta$ without affecting either full
marginal. Both restricted marginals are absolutely continuous by
domination. On this box the two squared norms in
$|z-y|^2=|z|^2+|y|^2-2z\cdot y$ have fixed finite integrals.
Bounded quadratic transport applied in each direction yields Borel
maps $F_j,G_j$ with $y=F_j(z)$ and $z=G_j(y)$ for $\eta_j$-almost
every pair. For zero mass take arbitrary maps, and extend the maps
off their domains by a constant.

Remove from the full product the union of the exceptional sets
inside their respective boxes. It is $\eta$-null. Every remaining
pair lies in all sufficiently large boxes, so both sequences of map
values are eventually constant at that pair. Let $F,G$ be the
pointwise limits on the respective convergence sets and constants
elsewhere. These sets are Borel by the Cauchy criterion. We obtain
$y=F(z)$ and $z=G(y)$ simultaneously $\eta$-almost everywhere.
Exhaustion in this order never uses a second moment of the full
target.

In the positive case take $Y=F\circ p_\epsilon$ and $S=q_\epsilon\circ G$, setting
$q_\epsilon$ equal to a fixed point of $K$ off $p_\epsilon(K)$ to keep it Borel. In the zero case use the translations
already constructed. In either case $y=Y(x)$ and $x=S(y)$ hold on
a common set of full plan measure. On Borel representatives one can
reset values outside the prescribed ranges to fixed points of those
ranges. For a Lebesgue representative one may first choose a Borel
subset of full measure and use that subset as range. These changes
are null for the corresponding marginals. Projecting the two graph
identities gives the two pushforwards. Substitution gives
$S(Y(x))=x$ and $Y(S(y))=y$ almost everywhere for the respective
marginals. Finally the graph integral is exactly $D(Y)$, hence
\[
 c\alpha_K(E)^2\le D(Y)\le\Gamma_{K,g}(E).
\]
This proves Theorem~\ref{thm:stationary} with one map for both
inequalities.

\section{Further questions}\label{sec:further}

\proofstep{Which other surface tensions admit the comparison?}
For a smooth set, replace $P(E)$ by
$\int_{\partial E}\phi(\nu_E)\,\ds$, with $\phi$ positive on the
unit sphere, convex and positively one-homogeneous. For which smooth
elliptic tensions does the comparison \eqref{eq:qual} hold at every
positive volume? Even the proof of convexity in this paper uses
isotropy twice. Completing the square in \eqref{eq:geo-sphere}
turns a supporting plane into a Euclidean enclosing ball. In
Lemma~\ref{lem:geo-trace} the orthogonal reflections $O_i$ then
identify the tangent planes at different contacts while preserving
the trace. An anisotropic argument would have to relate the
curvature weights at these contacts. Replacing the ball by a Wulff
shape alone does not supply that step.

\proofstep{Can the stability constant be estimated from the data?}
The sharpness in Theorem~\ref{thm:shape} concerns the exponent.
The argument gives no explicit lower bound for $c(K,g)$.
Lemma~\ref{lem:sh-align} selects translations along a subsequence
and uses compactness to establish alignment before the quantitative
estimates begin. Can one bound the loss needed for this alignment
in terms of the dimension, volume, inner and outer radii, curvature
bounds and a Lipschitz bound for $g$ near $K$? Such an estimate would
allow one to track how the threshold for the small-asymmetry
argument depends on the problem.

\proofstep{The crossing-path question.}
For the independent problem in Section~\ref{sec:origin}, the case
$C_5=D_4$ asks whether counting four kinds of coordinate deletions
recovers the limiting coefficient for a path of five edges.
The comparison for Euclidean drops leaves this question open.

\section*{Formal proof and authorship}

\proofstep{Specification audit.}
The indexed edition and its electronic companion pair the text with
the Lean statements and their sources. The starting points for
Theorems~\ref{thm:drops}--\ref{thm:stationary} are unchanged in
\texttt{PaperIV4}. The file \texttt{PaperIV5} expands the mass,
perimeter, profile, coupling, moment and cost conventions.
In particular the profile ranges over all Lebesgue measurable sets
of the prescribed volume. Both marginals have mass $v$. The same
positive constant occurs in both estimates in
Theorem~\ref{thm:shape}. For Theorem~\ref{thm:modulus} the equality
test uses the flat segments of the centred residual potential, and
optimality is checked separately for each $n,v,m$.

The file \texttt{PaperIV51} expands the geometric predicates. Fix a
uniform interior rolling radius $r>0$ as in the regularity statement.
For each $p\in\partial K$ choose a supporting unit normal $u$.
The depth in tangent coordinates is
\[
 U(z)=\inf\{t:p+z-tu\in K\},\qquad z\in u^\perp,\quad |z|<r/4 .
\]
The image of $z\mapsto p+z-U(z)u$ lies in $\partial K$ and
contains $\partial K\cap B(p,r/4)$. The check retains the H\"older bounds for the Hessian on
smaller balls for every $0<\beta<1$, the positive lower bound for
the Hessian and the equation with curvature
$\Div_{u^\perp}(\nabla U/\sqrt{1+|\nabla U|^2})$.
The pressure is the surface average of $\Div(\nabla d_K)+g$, with
$d_K$ the signed support offset. The level-set description has its
own uniform constants and the same pressure. For a stationary
source the local defining function is nonpositive inside and the
derivative of its outward unit normal is positive on nonzero tangent
vectors. The pressure is prescribed, with no coercivity condition.
The forward and inverse maps satisfy both composition identities
almost everywhere for the respective marginals. One constant works
for all the targets, and one forward map realizes both bounds for
each target.

The geometric equivalences are checked by unfolding the definitions.
The expanded conclusions are then derived from the earlier statements.
The separate file \texttt{OrderedProjection} checks the finite
calculation in the introduction, with entries numbered from zero.
The companion \texttt{CrossingQuestion} states the conjecture as a
proposition without assuming or proving it. Both modules are
independent of the four drop proofs. The supplied replay uses
Lean 4.34.0 and the Mathlib revision in the manifest. Kernel checking
applies to formal terms. The correspondence with the prose and the
originality of the results require separate judgment.

AI systems generated the mathematical development, the Lean proofs
and the manuscript with direction from the named author. The author
has not independently checked the arguments and does not claim
personal understanding of the proofs.

\end{document}